\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,microtype,xcolor,fancyhdr}
\usepackage[textwidth=157mm,textheight=241mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{tikz-cd,enumitem,booktabs,tabularx}
\usepackage[explicit]{titlesec}
\definecolor{ink}{RGB}{16,24,34}
\definecolor{accent}{RGB}{22,67,103}
\usepackage[colorlinks=true,allcolors=accent,pdftitle={Proof of Clausen's modified Hodge conjecture for complex manifolds},pdfauthor={Yingdi Qin},pdfkeywords={analytic K-theory, Deligne cohomology, liquid vector spaces, continuous K-theory}]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.75em}{#1}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{#1}
\titlespacing*{\section}{0pt}{17pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{11pt plus 2pt minus 2pt}{3pt}
\setlist{leftmargin=1.7em,itemsep=3pt,topsep=2pt,parsep=1pt}
\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathrm{HH}}\newcommand{\HC}{\mathrm{HC}}\newcommand{\HP}{\mathrm{HP}}
\newcommand{\KU}{\mathrm{KU}}
\newcommand{\Kc}{K^{\mathrm{cont}}}

\newcommand{\Liq}{\mathcal V}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Loc}{\operatorname{Loc}}\newcommand{\GL}{\mathrm{GL}}
\newcommand{\id}{\mathrm{id}}\newcommand{\otL}{\otimes^{\mathbf L}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ksh}{\mathbf K}
\newcommand{\tsh}{\mathbf T}
\newcommand{\nsh}{\mathbf{HN}}
\newcommand{\psh}{\mathbf{HP}}
\newcommand{\dsh}{\mathbf D}
\newcommand{\bsh}{\mathbf B}
\newcommand{\esh}{\mathcal E}
\newcommand{\vsh}{\mathcal V}
\newcommand{\osh}{\mathcal O^{\rm sc}}
\newcommand{\wsh}{\mathcal W}
\newcommand{\dcat}{\mathcal D_I}
\newcommand{\rcat}{\mathcal R_I}
\newcommand{\ppl}{\mathbb P^1}
\newcommand{\cz}{\mathbb C^\times}
\newcommand{\cT}{\mathrm{THH}^{\rm cont}}
\newcommand{\TT}{\mathrm{THH}}

\numberwithin{equation}{section}
\newcommand{\an}{\mathrm{an}}
\newcommand{\Dan}{D(\C^{\an})}
\newcommand{\Kan}{K^{\an}}
\newcommand{\Kansh}{\mathbf K^{\an}}
\newcommand{\Kdelsh}{\mathbf K^{\mathrm{Del}}}
\newcommand{\QCoh}{\operatorname{QCoh}}
\newcommand{\Mod}{\operatorname{Mod}}
\newcommand{\Liqp}{\operatorname{Liq}_p}
\newcommand{\Odag}{\mathcal O^\dagger}
\newcommand{\Dmod}{\mathcal D_J}
\newcommand{\anchar}{\operatorname{ch}_{\an}}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{coefficientinput}[theorem]{Coefficient input}
\theoremstyle{remark}

\theoremstyle{plain}
\title{Proof of Clausen's Modified Hodge Conjecture for Complex Manifolds}
\author{Yingdi Qin}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Proof of Clausen's modified Hodge conjecture\\[3pt] for complex manifolds\par}
\medskip
{\large Yingdi Qin\par}
\smallskip
{\small
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS)\\
Shanghai 200433, China\par
\smallskip
Research Institute of Intelligent Complex Systems, Fudan University\\
Shanghai 200433, China\par}
\end{center}
\begin{abstract}
We study Clausen's modified Hodge conjecture for complex manifolds
using quasi-coherent sheaves with coefficients in the rigidification
of liquid complex vector spaces. We take the rapid-decay presentation
of this coefficient category as an input. We prove an integral comparison
between the local analytic $K$-theory spectrum and the Deligne
pullback of periodic complex $K$-theory and negative cyclic homology.
For the continuous $K$-theory of the global category the comparison
has compact supports. The proof computes absolute Hochschild homology
of a holomorphic operator ideal. A residue formula on the projective
line then turns a possible failure of the comparison into a class in a
simplicial family of germs. The rational infinitesimal Chern character
forces this class to vanish. Appendices A--D give a separate proof for gaseous nuclear coefficients.
\end{abstract}
{\small\noindent\emph{2020 Mathematics Subject Classification.}
Primary 19E20. Secondary 19D55, 32C35, 14F43.\par}

\clearpage
\begingroup
\small\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum\c@tocdepth>\z@
  \addpenalty{-\@highpenalty}\vskip .33em \@plus .05em
  \setlength{\@tempdima}{1.9em}%
  \begingroup\parindent\z@\rightskip\@pnumwidth
  \parfillskip-\@pnumwidth\leavevmode\bfseries
  \advance\leftskip\@tempdima\hskip-\leftskip
  #1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss#2}\par
  \endgroup\fi}
\makeatother\setlength{\parskip}{0pt}
\hypersetup{bookmarksdepth=2}
\renewcommand{\contentsname}{Contents}
\tableofcontents
\endgroup
\setcounter{tocdepth}{2}\bookmarksetup{depth=2}

\medskip
\noindent\textit{Conventions.} We use $H_i$ for homological degrees
of complexes and $\pi_i$ for homotopy groups. The symbol $[j]$
shifts a degree-zero complex to homological degree $j$. The
weight complexes in Deligne cohomology use cohomological grading.
When applied to spectra, $\operatorname{Map}$ denotes a mapping
spectrum unless we explicitly take its underlying space.
A sheaf on a compact subset of a manifold always uses the ambient
germs. An open neighborhood can be shrunk whenever a statement
is made about germs.
\clearpage
\section{Introduction}\label{sec:intro}
For a smooth projective variety over $\C$, the Chern character of an
algebraic vector bundle has a refinement in Deligne cohomology. Clausen
asked what happens if one enlarges the source by allowing analytic
coefficients and uses Efimov's continuous $K$-theory \cite{MO,Cl}.
The resulting conjecture compares analytic $K$-theory with Deligne
$K$-theory in every degree. It makes sense on a complex manifold $X$
without a projective embedding or a K\"ahler metric. When $X$ is
noncompact, the order in which we apply continuous $K$-theory and
descent matters. The local comparison gives ordinary derived sections
of the Deligne $K$-theory sheaf on $X$. The comparison for the global
category gives derived sections of the same sheaf with compact support.

\subsection{The sheaf and the global category}
All manifolds are Hausdorff and second countable. Fix $0<p\leq1$ and
put $\Dan=D(\Liqp(\C))^{\mathrm{rig}}$. We use the derived dg category
$\QCoh(X)$ of quasi-coherent sheaves in the sense of Clausen--Scholze,
replacing the coefficients $D(\Liqp(\C))$ of \cite{CS} by $\Dan$ on
the local module categories before descent. Section~\ref{sec:foundations}
specifies this construction and the coefficient equivalence we assume.

We use boldface for the sheaf $\Kansh$. On a closed coordinate
polydisc $D$ it is given by
\[
   \Kansh(D)\simeq\Kc\bigl(\Mod_{\Odag(D)}(\Dan)\bigr),
\]
where $\Odag(D)$ is the algebra of holomorphic germs along $D$.
On an open set $U\subseteq X$ we distinguish
\[
 \begin{aligned}
   \Kansh(U)&=R\Gamma(U;\Kansh)
      &&\text{(sections of the sheaf)},\\
   \Kan(U)&=\Kc\bigl(\QCoh(U)\bigr)
      &&\text{(invariant of the global category)}.
 \end{aligned}
\]
In the first line descent takes place in spectra after applying
$\Kc$ on compact germs. In the second it takes place in categories
before applying $\Kc$.

The same distinction enters the cyclic terms of the comparison.
Let $\tsh$ be the sheaf obtained on compact germs by using
$\cT$ in place of $\Kc$, with its circle action. In sheaves we
compute negative and periodic cyclic homology as
\[
 \begin{aligned}
  \nsh=\tsh^{hS^1}&\simeq(\Omega^\bullet_{\mathrm{hol}}[[u]],u d),\\
  \psh=\tsh^{tS^1}&\simeq(\Omega^\bullet_{\mathrm{hol}}((u)),u d).
 \end{aligned}
\]
Here a holomorphic $q$-form has homological degree $q$, $|u|=-2$,
and complexes denote their Eilenberg--Mac Lane spectra. On the
global category we instead form the circle spectrum
$T_X=\cT(\QCoh(X))$ and write
\[
   \HC^-(\QCoh(X)):=T_X^{hS^1},\qquad
   \HP(\QCoh(X)):=T_X^{tS^1}.
\]

Let $\underline{\KU}$ be the Betti sheaf of periodic complex
$K$-theory. Define the Deligne $K$-theory sheaf by the homotopy pullback
\begin{equation}\label{eq:introdel}
 \Kdelsh = \underline{\KU}\times^h_{\psh}\nsh .
\end{equation}
The map $\nsh\to\psh$ inverts $u$. The periodic Chern character
$\underline{\KU}\to\psh$ sends the Bott generator to $(2\pi i)u^{-1}$,
with the orientation of Lemma~\ref{lem:period}.

\begin{maintheorem}[Modified Hodge comparison]\label{main:comparison}
Assume Coefficient input~\ref{input:rapid}.

\textup{(i) Sheaves.} The continuous Dennis trace and homotopification
give a natural equivalence of sheaves of commutative ring spectra
on complex manifolds
\begin{equation}\label{eq:introlocal}
                    \anchar:\Kansh\xrightarrow{\ \sim\ }\Kdelsh .
\end{equation}
In particular, $\Kansh(X)\simeq R\Gamma(X;\Kdelsh)$ for every $X$.

\textup{(ii) Global categories.} For every complex manifold $X$,
$\QCoh(X)$ is dualizable and there are equivalences of spectra
\begin{equation}\label{eq:introglobal}
     \Kan(X)\simeq R\Gamma_c(X;\Kansh)
                 \xrightarrow{\ \sim\ }R\Gamma_c(X;\Kdelsh).
\end{equation}
The equivalence $T_X\simeq R\Gamma_c(X;\tsh)$ respects the circle action.

\textup{(iii) Cyclic homology.} If $X$ has bounded complex dimension,
then
\begin{equation}\label{eq:introcyclic}
\begin{aligned}
 \HC^-(\QCoh(X))&\simeq R\Gamma_c(X;\nsh)
    \simeq R\Gamma_c\bigl(X;(\Omega^\bullet_{\mathrm{hol}}[[u]],u d)\bigr),\\
 \HP(\QCoh(X))&\simeq R\Gamma_c(X;\psh)
    \simeq R\Gamma_c\bigl(X;(\Omega^\bullet_{\mathrm{hol}}((u)),u d)\bigr).
\end{aligned}
\end{equation}
Under these identifications, applying $R\Gamma_c(X;-)$ to the
pullback in \eqref{eq:introdel} gives the cartesian square of spectra
\[
\begin{tikzcd}[column sep=3em,row sep=1.8em]
 \Kan(X)\ar[r,"\mathrm{tr}"]\ar[d] & \HC^-(\QCoh(X))\ar[d]\\
 R\Gamma_c(X;\underline{\KU})\ar[r] & \HP(\QCoh(X))
\end{tikzcd}
\,.
\]
The upper arrow is the continuous Dennis trace. For compact $X$,
ordinary derived sections compute all the supported terms.
\end{maintheorem}

For $\Lambda=\Z,\Q$ write $\Lambda(j)=(2\pi i)^j\Lambda$ and use
the analytic Deligne complex in cohomological grading
\[
 \Lambda(j)_{\mathcal D}=
 \underline{\Lambda(j)}\times^h_{\Omega^\bullet_{\rm hol}}
 \Omega^{\geq j}_{\rm hol}.
\]
The integral
comparison gives a complete multiplicative filtration of $\Kansh$
with graded pieces $\Z(j)_{\mathcal D}[2j]$. Rationally it splits.
Thus for $X$ of finite dimension and $i\in\Z$,
\begin{equation}\label{eq:introcoh}
  K_i^{\an}(X)\otimes\Q
   \ \cong\ \bigoplus_{j\in\Z}
                  H^{2j-i}_{\mathcal D,c}(X,\Q(j)).
\end{equation}
For compact $X$ this is the ordinary Deligne cohomology formula.
Section~\ref{sec:hodgeclasses} describes the resulting surjection
onto rational Hodge classes when $X$ is compact K\"ahler.

\begin{maintheorem}[Local calculation]\label{main:germ}
With the same coefficient input, let $x$ be a pointed complex manifold germ. Evaluation at its
center splits by constants and
\[
 \ker\!\left(\pi_i\Kansh(x)\longrightarrow K_i^{\an}(*)\right)
 \ \cong\
 \begin{cases}
 \Omega^i_{{\rm hol},x,{\rm closed}} & i>0,\\
 0&i\leq0 .
 \end{cases}
\]
The identification is by the underlying Hochschild trace.
At the zero-dimensional point one has
\[
 K_i^{\an}(*)\cong
 \begin{cases}
    \Z & i\leq0\text{ even},\\
    \C/(2\pi i)^j\Z & i=2j-1,\quad j\ge1,\\
    0 &\text{otherwise}.
 \end{cases}
\]
\end{maintheorem}

A pointed germ remembers its ambient variables. On a surface,
for instance, the product of the two units $\exp z_1,\exp z_2$
has trace $dz_1\wedge dz_2$. The class vanishes upon evaluation
at every individual point since $K_2^{\an}(*)=0$. Thus the
calculation at a point alone cannot yield the sheaf comparison
by descent.

\subsection{Idea of the proof}
The proof treats all dimensions at once. In the operator model the
absolute Hochschild homology of a germ is the complex of holomorphic
forms with zero Hochschild differential and Connes operator $d$.
The word \emph{absolute} is important. For example, algebraic
$\HH_1(\C/\Q)$ is nonzero. One has to explain why these algebraic
differentials disappear in the operator ideal, while the differentials
of the analytic coordinates survive.

Write $\ksh$ for the local operator $K$-theory and $\tsh$ for its
Hochschild sheaf. The projective line supplies a lift $a$ of inverse
Bott in degree $-2$. Reduction by $a$ carries the Deligne pullback
to $\tsh$. The two-cell presentation of $\ksh(*)/a$ makes it possible
to prove its rationality directly. We are left with a connective,
rational obstruction
\[
                   \wsh=\fib(\ksh/a\longrightarrow\tsh).
\]
Suppose $V=\pi_r\wsh$ is the first nonzero homotopy sheaf. On the
equator of the projective line the scalar unit $w-z$ represents the
boundary class of the graph $w=z$. If $p$ denotes passage to the
Bott cofiber and $\rho$ the reduced boundary for the two discs,
the formula is
\[
                   \rho\bigl(p[w-z]\,v(w)\bigr)=v(z).
\]
The trivialization on the equator is essential. Forgetting it
would leave the zero class of a two-term complex of trivial
lines on a disc. Together with the connecting homomorphism for $a$,
this proves exactness of
\[
 0\longrightarrow V(x[1])\xrightarrow{\ z\ }V(x[1])
                      \xrightarrow{\ z=0\ }V(x)\longrightarrow0 ,
\]
where $x[m]$ denotes $x$ with $m$ new variables at the origin.

Make $x[m]$ simplicial on functions by setting the two end variables
to zero and identifying neighboring variables at the interior faces.
If $\widetilde\wsh_m$ denotes the fiber of evaluation at zero in
these variables, normalized chains give
\[
 \pi_{r+1}|\widetilde\wsh_\bullet|
     \cong zV(x[1])/z^2V(x[1])\cong V(x).
\]
The same realization can be calculated by infinitesimal
$K$-theory. Let $A_m=\Q\oplus J_{x[m]}$ be the unitization of
the ideal of holomorphic operator germs of Section~\ref{sec:foundations}.
For $A=|HA_\bullet|$, the two degree-one faces agree, so
$\pi_0 A=A_0$. The augmentation is precisely $A\to H\pi_0 A$.
Goodwillie's rational infinitesimal theorem, in the form used by
Land and Tamme \cite{Goo,LT}, identifies the relative $K$-theory
of this map after rationalization with its relative negative
cyclic homology.

To use this theorem we must compare realization of the relative
trace with the relative trace of the realization. On the $K$-theory
side a matrix that specializes to the identity is invertible
after shrinking the germ. This gives the required comparison on
general linear groups. On the cyclic side the reduced periodic
term vanishes, by the Poincar\'e lemma in each degree and by
truncation invariance for $A$. The norm sequence thus replaces
reduced negative cyclic homology by suspended Hochschild homotopy
orbits, which commute with realization. Reducing the realized
trace modulo $a$ now gives $|\widetilde\wsh_\bullet|=0$ by
rationality. This contradicts the calculation above whenever
$V(x)\ne0$. Boundedness below of the cofiber of the original
comparison then gives the integral result.

\subsection{Relation to earlier work and organization}
The rapid Hilbert space formulation comes from Clausen \cite{MO}.
His Copenhagen notes \cite[Theorems 4.4 and 4.10, Conjecture 4.5]{Cl}
describe the Deligne square and its homotopification in a gaseous
coefficient category. Appendices~\ref{sec:gasloc}--\ref{sec:bridge} prove the comparison in that formulation separately. In particular we distinguish the two coefficient categories even though their local $K$-theory sheaves agree.
Our proof uses Efimov's extension of localizing invariants
\cite{E}, the theory of operator ideals in the comparison of
algebraic and topological $K$-theory \cite{CT}, and the rational
infinitesimal Chern character. The calculation with holomorphic
operators and the moving-graph argument are the steps connecting
these results.

Proposition~\ref{prop:inputs} lists the inputs needed for the proof
in Sections~\ref{sec:betti}--\ref{sec:kill}. We establish the
operator and geometric inputs in
Sections~\ref{sec:factors}--\ref{sec:det}, and the absolute
Hochschild calculation in
Sections~\ref{sec:hkr}--\ref{sec:diagonal}. The relative trace
and its multiplicative structure are treated in
Sections~\ref{sec:rel} and~\ref{sec:wedge}.
Section~\ref{sec:conclusion} assembles the comparison for
$\QCoh(X)$.

\section{Analytic coefficients and continuous \texorpdfstring{$K$}{K}-theory}
\label{sec:foundations}

We recall the definitions needed to pass from a category of
analytic sheaves to an operator calculation. We work with
presentable stable categories and colimit-preserving functors.
For a derived dg category we use its associated stable
$\infty$-category, retaining derived tensor products and mapping
spectra. All limits, colimits, kernels and tensor products of
categories below are derived.

\subsection{Liquid vector spaces and rigidification}
We use the ordinary condensed convention of \cite[\S\S2--3]{CS}.
A condensed set is a sheaf on profinite sets for the topology of
finite jointly surjective families, with the usual size convention.
A topological vector space $E$ gives such a sheaf by sending a
profinite set $S$ to the continuous maps $S\to E$. A condensed
complex vector space is a module over the resulting condensed field
$\C$.

Write $S=\lim_\alpha S_\alpha$ over the finite quotients of $S$.
For $0<q<p\le1$ consider the real measures
\[
 \mathcal M_q(S)=
 \colim_{c>0}\lim_\alpha
     \left\{(a_s)\in\R^{S_\alpha}:
                   \sum_{s\in S_\alpha}|a_s|^q\le c\right\},
 \qquad
 \mathcal M_{<p}(S)=\colim_{0<q<p}\mathcal M_q(S).
\]
The transition maps sum coefficients over the fibers of a finite
quotient. The inequality $|a+b|^q\le |a|^q+|b|^q$ makes these
maps compatible with the indicated bounds. Dirac measures give
a map $S\to\mathcal M_{<p}(S)$.

\begin{definition}[{\cite[Definition 2.13]{CS}}]
A condensed complex vector space $V$ is $p$-liquid if every
map $S\to V$ of condensed sets extends uniquely along the Dirac
map to an additive map $\mathcal M_{<p}(S)\to V$ of condensed
abelian groups, for every profinite $S$. We write $\Liqp(\C)$
for this category.
\end{definition}

The extension is integration against the measures just described.
For Banach spaces the operation is familiar. The liquid theory
also allows the free objects needed for homological algebra.
In particular, after extension of scalars to $\C$, the measure
objects on extremally disconnected profinite sets give compact
projective generators \cite[Theorem 3.11]{CS}. The derived tensor
product is the liquid tensor product. We write
$\Liq_p=D(\Liqp(\C))$.

Recall that a presentable stable symmetric monoidal category is
rigid if its unit is compact, its underlying category is dualizable
and its multiplication admits a colimit-preserving bimodule right
adjoint. The rigidification of $\Liq_p$ comes with a colimit-preserving
symmetric monoidal functor to $\Liq_p$, universal for such functors
from rigid categories \cite[Definition 4.64]{Ram}.
We use $\Dan=\Liq_p^{\mathrm{rig}}$. Rigidification here concerns
the monoidal category. The objects of $\Dan$ need not themselves
be dualizable.

\subsection{The rapid-decay presentation}
Use $\N=\{1,2,\ldots\}$ and $\N_0=\N\cup\{0\}$.
Let $H=\ell^2(\N;\C)$, $B=B(H)$, and write $s_n(T)$ for the
singular values of a compact operator, in decreasing order. Set
\[
  J=\left\{T\in\mathcal K(H):
       \sup_{n\ge1}n^m s_n(T)<\infty\ \text{for every }m\ge1\right\}
    =\bigcap_{q>0}\mathcal S_q(H).
\]
Here $\mathcal K(H)$ denotes the compact operators and
$\mathcal S_q(H)$ the Schatten ideal. The equality follows from
$n s_n(T)^q\le\sum_i s_i(T)^q$ in one direction and summation
of a sufficiently large inverse power in the other.

Regard $B$ and $B/J$ as discrete rings. For a separable Hilbert
space $E$ write $P_E=B(H,E)$, a projective right $B$-module.
The tensor $\otimes_{\rm H}$ on $D(B)$ extends
$P_E\otimes_{\rm H}P_F=P_{E\widehat\otimes_2 F}$ by colimits.
Its unit is the rank-one summand $P_\C$. The following
presentation is used throughout.

\begin{coefficientinput}[Rapid-decay model]\label{input:rapid}
We use without proof the symmetric monoidal equivalence
\begin{equation}\label{eq:rapidmodel}
  \Dan\simeq \Dmod:=
     \ker\!\left(D(B)\xrightarrow{-\otL_B B/J}D(B/J)\right)
\end{equation}
with the indicated Hilbert tensor. In the liquid realization the
category is generated under stable colimits by the telescopes
$\colim_n E_n$ of separable Hilbert spaces with injective compact
transition maps of rapid singular-value decay. The correspondence
takes these telescopes to $\colim_n P_{E_n}$, compatibly with
maps of systems, exterior products and the scalar line.
\end{coefficientinput}

Clausen describes the generating systems in \cite{MO}. The kernel
presentation is recorded in \cite[Example 6.24]{Cn}. We have
specified the tensor and the realization on the generators to
make explicit the version of the input used here. In particular,
a single infinite-dimensional Hilbert stage need not itself be
an object of $\Dmod$. The operator comparison below can also be
read intrinsically with $\Dmod$ as the coefficient category.
Section~\ref{sec:model} proves its structural properties directly.

\subsection{Quasi-coherent sheaves}
Let $D$ be the closed polydisc of polyradius $a$ about the origin
in $\C^d$. Its algebra $\Odag(D)$ of overconvergent holomorphic
functions in $\Dan$ is represented by
\begin{equation}\label{eq:dagger}
 \Odag(D)=\colim_{r\downarrow a} E_r,\qquad
 E_r=\left\{\sum_{\nu\in\N_0^d} c_\nu z^\nu:
                  \sum_\nu |c_\nu|^2 r^{2\nu}<\infty\right\}.
\end{equation}
Here $r_i>a_i$ for every coordinate, and one may take a cofinal
sequence of decreasing radii. In normalized monomial bases the
transition from $r$ to $r'<r$ has entries $(r'/r)^\nu$, bounded
by $\exp(-c|\nu|)$ for some $c>0$. Since the number of monomials
of degree at most $m$ grows polynomially, the transition is rapid.
The Hilbert and absolutely summable coefficient spaces map into
one another after a shrink of radius, by Cauchy--Schwarz. This
identifies the algebra with the overconvergent algebra in the
local construction of \cite[Theorem 6.1]{CS}. The products and
holomorphic substitutions are described in
Section~\ref{sec:model}.

\begin{definition}\label{def:qcoh}
On an open coordinate polydisc $U$ set
\begin{equation}\label{eq:qcohlimit}
 \QCoh(U)=
    \lim_{D\Subset U}\Mod_{\Odag(D)}(\Dan),
\end{equation}
where $D$ runs through closed polydiscs in $U$ and restriction to a
smaller polydisc is extension of scalars. We write $\QCoh(X)$ for
the category obtained by open descent from this prescription.
\end{definition}

This is the local construction of derived quasi-coherent sheaves
in \cite[Theorem 6.1, Remark 6.2 and the discussion after
Proposition 12.3]{CS}, with the coefficient change described
above. In particular, \eqref{eq:qcohlimit} uses a compatible
system of modules over compact polydiscs. A single module over
the algebra of all functions on $U$ would be a different
prescription. We will prove that the displayed system satisfies
descent by identifying it with a category of sheaves of modules
in Proposition~\ref{prop:qcohmodel}. This argument makes no
assumption about commuting rigidification with limits of categories.

\subsection{Efimov's continuous \texorpdfstring{$K$}{K}-theory}
A presentable stable category $\mathcal C$ is dualizable for the
tensor product of presentable stable categories precisely when
it is a retract of a compactly generated one. The morphisms used
for continuous invariants are the \emph{strongly continuous}
functors, namely colimit-preserving functors whose right adjoints
also preserve colimits. Between compactly generated categories
this is equivalent to preserving compact objects in addition to
colimits.

Efimov's extension theorem \cite[Theorems 8.10 and 8.16]{E}
extends a finitary localizing invariant $F$ of small idempotent-complete
stable categories to an invariant $F^{\rm cont}$ of dualizable
categories. It is characterized in this class by
\[
             F^{\rm cont}(\operatorname{Ind}\mathcal C_0)
                     \simeq F(\mathcal C_0).
\]
In particular $\Kc$ is obtained from nonconnective algebraic
$K$-theory. The extension preserves localization sequences and
filtered colimits along strongly continuous maps. It also extends
natural transformations, so we can use the continuous version
of the circle-equivariant Dennis trace.

Here is the computation that makes this extension useful.
If $\mathcal C\to D(R)\to D(S)$ is a localization sequence in
dualizable categories with strongly continuous arrows, then
\[
             \Kc(\mathcal C)
                 \simeq\fib\!\left(K(R)\to K(S)\right).
\]
Indeed the two ambient categories are compactly generated by their
free modules, with compact objects the perfect complexes.
For $R=B$ and $S=B/J$ this gives
$\Kan(*)\simeq K(B,J)$ once the localization is checked.
For the family version we will use the same calculation on
holomorphic operator algebras.

\subsection{Local and global invariants}
We distinguish two uses of continuous $K$-theory. By definition
\[
              K^{\an}(X)=K^{\rm cont}(\QCoh(X)).
\]
For the local invariant one first takes continuous $K$-theory on
compact germs and then forms the associated sheaf on open sets.
More precisely, if $L\subset X$ is compact, let $\QCoh_X(L)$
denote modules in the sheaf model of
Proposition~\ref{prop:qcohmodel} restricted to $L$, with the
inverse image of the structure sheaf. The resulting assignment
\[
      L\longmapsto \Kc(\QCoh_X(L))
\]
satisfies finite closed excision and continuity under shrinking
compact neighborhoods, by Proposition~\ref{prop:compactdescent}.
These are the compact-set data for a sheaf of spectra
$\Kansh$ on $X$. Concretely,
$\Kansh(U)=\lim_{L\subset U,\ L\ {\rm compact}}\Kc(\QCoh_X(L))$,
using restriction to smaller compact sets. On a closed polydisc
this recovers the value used in the introduction. In particular
$\Kansh(x)$ means the stalk in the ambient chart, whereas
$\Kan(*)$ uses the manifold of dimension zero.

Efimov's theorem on sheaves of categories
\cite[Theorem 10.10 and Propositions 10.11--10.12]{E} enters in
Section~\ref{sec:global}. We apply it to two systems of compactly
generated categories and pass to their kernel. This yields the
compact supports in Theorem~\ref{main:comparison}. It also explains
why the trace square is first formed locally, where the required
pullbacks are strongly continuous.

\subsection{Operator notation}
The following argument works with either of two ideals $I\subset B$.
The main application uses $I=J$. For the gaseous formulation in
Appendices~\ref{sec:gasloc}--\ref{sec:bridge} we also use
\[
 G=\{T\in\mathcal K(H): s_n(T)=O(e^{-c n^\epsilon})
                         \text{ for some }c,\epsilon>0\}.
\]
We have $G\subsetneq J$. A positive diagonal operator with entries
$\exp(-\log^2(n+1))$ belongs to $J\setminus G$.
Let $\dcat=\ker(D(B)\to D(B/I))$ with the Hilbert tensor.

For an open complex manifold $U$ set
\[
   B(U)=\operatorname{Hol}(U;B),\qquad I(U)=B(U)I B(U).
\]
Holomorphy is in operator norm and the ideal consists of finite
sums of products through \emph{constant} operators in $I$. All
ring invariants are computed on discrete rings. Use the notation
$K(B(U),I(U))=\fib(K(B(U))\to K(B(U)/I(U)))$ and put
\begin{equation}\label{eq:operatorsheaf}
           \ksh_I=\left(U\longmapsto K(B(U),I(U))\right)^\# ,
\end{equation}
where $\#$ denotes sheafification. On a germ $x$ write
$B_x=\colim_{U\ni x}B(U)$, $I_x=B_x I B_x$ and
$K(I_x)=K(B_x,I_x)$. We similarly write $K(I)=K(B,I)$.
Excision in Section~\ref{sec:factors} justifies the intrinsic
ideal notation.

Corollary~\ref{cor:anoper} will identify $\Kansh$ with $\ksh_J$.
The calculation of $\ksh_I$ is independent of
Coefficient input~\ref{input:rapid}. We carry it out first, so
that the analytic content of the comparison is separated from
the presentation of the coefficient category.

\section{Inputs for the comparison}\label{sec:input}
Use the site of Hausdorff second countable complex manifolds
and holomorphic maps, with open covers. Write $*$ for the
zero-dimensional point, $x$ for a pointed germ, and $\osh$ for
the scalar holomorphic functions. We work locally in finite
dimension. The stalk test for equivalences of sheaves of spectra
is valid by the finite covering dimension bound on charts
\cite[\S7.2]{HTT}. It suffices to apply this to the ordinary
open site of each manifold. Homotopy sheaves, connectivity and
truncation refer to the usual sheaf $t$-structure. We use
homological grading, with $\pi_i=H_i$ on complexes. Thus forms
have degree their form degree before adjoining the parameter $u$.

Let $\ksh=\ksh_I$ and define the sheaf with circle action
\[
       \tsh=\big(U\longmapsto\TT(B(U),I(U))\big)^\# .
\]
Here $\#$ means sheafification. For a pair $(A,L)$ the notation
$F(A,L)$ means the fiber of $F(A)\to F(A/L)$. Use nonconnective
$K$-theory and absolute topological Hochschild homology.
A compact set $S\subset X$ is evaluated by colimit over its open
neighborhoods. This gives the sections of the inverse image
sheaf on $S$ \cite[Theorem 7.3.4.9]{HTT}. The same notation for
a ring means the colimit of the rings on those neighborhoods.
In particular $I_x=B_x I B_x$. A \emph{product} in the next
statements means a finite product of points, closed discs and
circles in independent complex coordinates, including $*$.
Take $P=\ppl(\C)$.

\begin{proposition}[Local and geometric inputs]\label{prop:inputs}
For $I=G,J$ we have the following facts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:local}
On products $S$, including germs, the two sheaves agree with
the relative invariants of $(B(S),I(S))$, or equivalently of
the split unitization $\Q\oplus I(S)$ relative to $\Q$.
The identifications respect the trace and holomorphic
pullback. In particular
\[
              \ksh(x)\simeq K(I_x),\qquad
              \tsh(x)\simeq\HH(B_x,I_x;\Q).
\]
\item\label{it:line}
On compact sets $L$ there are natural categories of modules
$\rcat(L)$, linear over $\dcat$, computing these sections by
continuous $K$-theory and $\TT$. They have compact units and
strongly continuous multiplication and pullbacks. Here
\emph{strongly continuous} means colimit preserving with
colimit-preserving right adjoint. On products $S$ one has
$\rcat(S)\simeq\operatorname{Mod}_{\mathcal O(S)}(\dcat)$,
with the holomorphic algebra in the Hilbert model.
For $F=\ksh,\tsh$ we have
\begin{equation}\label{eq:line}
            F(L)\oplus F(L)\xrightarrow{\ \sim\ } F(P\times L)
\end{equation}
by pullback and pullback twisted by $\mathcal O(-1)$.
This is a splitting by functors, compatible with trace and
linear over the base. For a closed polydisc base and a graph
$w=h$ in an additional closed disc with values in its interior,
the graph algebra is the cofiber of multiplication by $w-h$,
as a bimodule.
\item\label{it:low}
Evaluation on germs and closed polydiscs $D$ at their centers
induces isomorphisms on $\pi_i\ksh$ for $i\le0$. Here and below
on a compact set we mean the homotopy of sections.
We have $\pi_0\ksh(*)=\Z$ generated by the rank-one corner
and $\pi_{-1}\ksh(*)=0$. On the same $D$,
\[
           \det:\pi_1\ksh(D)\xrightarrow{\ \sim\ }\osh(D)^\times
\]
has inverse the rank-one corner.
\item\label{it:hkr}
The circle spectrum $\tsh$ is given by the mixed complex
$(\Omega^\bullet_{\rm hol},0,d_{\rm hol})$. On a germ the map
on nonunital Hochschild chains is
\begin{equation}\label{eq:inputtrace}
 a_0\otimes\cdots\otimes a_q\longmapsto
                \frac1{q!}\tr(a_0\,da_1\cdots da_q).
\end{equation}
The trace of a scalar unit $f$ in underlying degree one is
$d\log f$. The multiplication on the homotopy sheaves of
$\tsh$ is the exterior product.
\end{enumerate}
\end{proposition}

The proofs are in Sections~\ref{sec:factors}--\ref{sec:linecalc}
for \ref{it:local}--\ref{it:line}, Sections~\ref{sec:linecalc}
and \ref{sec:det} for \ref{it:low}, and
Sections~\ref{sec:hkr}--\ref{sec:diagonal} for \ref{it:hkr}.
They do not use the comparison proved from them below.
Section~\ref{sec:rel} identifies $\tsh$ with the trace relative
to analytic coefficients. The proof in the operator model uses no identification
of $\Dmod$ with a rigidification. The translation to the two
analytic formulations is made separately.

\subsection{The trace and the rational truncation theorem}
Here are the general facts about the trace used in the deduction.

Use the rationalized topological Dennis trace with its circle
equivariance, or equivalently its adjoint
\[
 d:K\longrightarrow (\mathrm{THH}\otimes\Q)^{hS^1}.
\]
We explain both the multiplicative choice and the excision input.
On small idempotent-complete stable categories, $\mathrm{THH}\otimes\Q$
is a lax symmetric monoidal localizing invariant with circle action,
preserving filtered colimits. The exterior maps can be read on the
cyclic bar by taking tensors degreewise, so the action is through
monoidal natural transformations
\cite[\S6, especially Lemma 6.8 and Corollary 6.9]{BGTm}.
We use the circle-equivariant symmetric monoidal formulation
in \cite[Corollary 6.11 and Remark 6.12]{HSS}. See also
Section~\ref{sec:circlecheck} for a separate check on
diagrams of rational rings.
By \cite[Corollary 7.2, nonconnective case]{BGTm} the space of
monoidal transformations from $K$ to this functor is contractible.
Taking circle homotopy fixed points of that space still gives a
contractible space. This provides $d$ as a lax symmetric monoidal
transformation. Here and below the operation of taking homotopy
fixed points uses its usual lax symmetric monoidal structure.

Here are the precise truncation inputs used in
Section~\ref{sec:real}. For small stable categories write
\[
     HN_\Q=(\TT\otimes\Q)^{hS^1}.
\]
This is negative cyclic homology after extending scalars to
$H\Q$, as in \cite[before Corollary 3.9]{LT}. Indeed rational
smashing localization commutes with the cyclic bar, and the
tensor of rational spectra is their tensor over $H\Q$.
Use Morita invariance for the passage to perfect modules.
The mixed complex identification, including the maps in the
norm triangle, is \cite[Theorems 2.1 and 2.3]{Hoy}. Let
$d_\Q:K_\Q\to HN_\Q$ be induced by $d$, using rationality
of its target. For connective $H\Q$-algebras, both
\begin{equation}\label{eq:trunc-input}
         \fib(d_\Q:K_\Q\to HN_\Q),\qquad \HP(-/\Q)
\end{equation}
are invariant under passage to the ring of components.

For the first assertion we verify that the particular arrow
in our construction is eligible for the rational theorem.
Land and Tamme use a natural Goodwillie--Jones transformation
$K_\Q\to HN_\Q$ on small idempotent-complete stable categories
and give the truncating property of its fiber in
\cite[proof of Corollary 3.9 and Remark 3.10]{LT}.
By nonconnective corepresentability
\cite[Theorems 1.1 and 9.8 and \S10]{BGT} we have
\[
 \operatorname{Nat}(K,\TT\otimes\Q)
             \simeq\TT(\mathbb S)\otimes\Q\simeq H\Q
\]
as mapping spectra with circle action, by evaluation on
the unit. Indeed both functors before taking fixed points
are finitary localizing, so we can apply spectral Yoneda in
localizing motives. Mapping into a limit commutes with that
limit even if the limit functor is no longer finitary. Thus
\[
 \operatorname{Nat}(K_\Q,HN_\Q)
 \simeq\operatorname{Nat}(K,HN_\Q)
 \simeq (H\Q)^{hS^1}.
\]
This circle action is trivial up to equivalence because
the space of automorphisms of $H\Q$ is discrete and
$BS^1$ is simply connected. The space of transformations
is discrete with components $\Q$, and $d_\Q$ represents $1$
by unitality.

The Goodwillie--Jones transformation represents a nonzero
scalar. This even follows without a normalization convention.
Otherwise its fiber would have $K_\Q$ as a retract, so
$K_\Q$ would be nilinvariant by \cite[Corollary 3.5]{LT}
applied to that truncating fiber. But the units $1+t\Q$ for
$\Q[t]/(t^2)$ survive in rational $K_1$ by determinant.
Multiplication by a nonzero rational on $HN_\Q$ is invertible.
This proves the assertion for $d_\Q$. For the second input
of \eqref{eq:trunc-input} use
\cite[proof of Corollary 3.11]{LT} with ground field $\Q$.
Our application concerns the realization of a simplicial
$\Q$-algebra. Rationalization here is on the source or
\emph{before} circle fixed points on the target. We will use a
cofiber that is already rational, as proved in Lemma~\ref{lem:cof}.

\subsection{Products}
The lax symmetric monoidal structures on $K$, rationalized
$\mathrm{THH}$ with circle action, and their trace transformation
extend to continuous invariants. In detail, the natural operations
from a smash of values of the functors to a value on the tensor
product of categories are determined, as spaces of operations,
on compactly generated categories. Apply \cite[Theorem 8.10
and Remark 8.15]{E} in one variable at a time, since the functors
on both sides are finitary localizing in each variable.
This argument also works with circle action, and for the whole
arrow of functors by taking limits of mapping spaces.
Restriction respects units, permutations and substitution of
operations, so it extends the coherent structures. The values of $\tsh$ are already rational.
This gives sheaves of commutative ring spectra and a trace
$\ksh\to\tsh^{hS^1}$ by \ref{it:line}. More explicitly,
use the ring categories and pullbacks on compact sets, then
take limits over compact subsets on opens. This respects the
natural maps from constants. For the norm triangle use the sectionwise triangle of
spectra and sheafify. Homotopy fixed points of a sheaf
are computed sectionwise, while sheafification computes
the orbit term because it preserves colimits. Exactness
then gives the sheaf Tate construction, with its
multiplicative map from fixed points. Indeed on sections
use \cite[Theorem I.4.1(vi) and the compact Lie group case]{NS},
and sheafification is symmetric monoidal for the sheaf
tensor. No commutation of fixed points with general
sheafification is involved.

We fix the loop convention for a scalar unit once. Label the
edge in the group bar by $f$, with inner faces multiplying
successive entries in the written order. The corresponding
loop $[f]$ of the free line uses the opposite nerve described
in Section~\ref{sec:diagonal}. With this identification of
stable matrices with $K_1$, the determinant takes $[f]$
to $f$ and the trace takes it to $d\log f$. The
multiplicative map from holomorphic lines
under tensor product to $\Omega^\infty\ksh$ can be constructed
by regarding a compact object as a strongly continuous functor
from spectra. Apply continuous $K$-theory and evaluate at the
unit of $K(\mathbb S)$. The lax monoidal structure gives all
coherences. Use this on compact germs for the unit line and
its scalar automorphisms, then sheafify. Local frames give the
ordinary clutching rule. In particular, if a line is trivialized
on both discs covering $P$, its difference from the trivial
line is the boundary of its transition automorphism on the
equator, up to the common sign of the boundary. This follows
directly by representing the difference in the pullback of the
two section spectra by zero on each disc and the loop of the
transition on their intersection.
\section{Homotopification and the comparison map}\label{sec:betti}
The Betti sheaf $\underline E$ is $X\mapsto\operatorname{Map}(\Sigma^\infty_+X,E)$
for a spectrum $E$. Write $L$ for reflection to these sheaves.
We use the compact-simplex description of
\cite[Theorem 4.8]{Cl}, giving details about the commutation needed
here.  The constant presheaf sheafifies to $\underline E$
by local contractibility.

\begin{lemma}\label{lem:reflect}
Let $\mathcal F$ be a sheaf of spectra on complex manifolds and
$Y$ a compact complex manifold. Put
$\mathcal F_Y(X)=\mathcal F(Y\times X)$. Then
\[
 L(\mathcal F_Y)\simeq(L\mathcal F)_Y .
\]
Reflection is exact and takes sheaves which are $m$-connective
on stalks to Betti sheaves of $m$-connective spectra.
\end{lemma}
\begin{proof}
Write $\Delta^n$ for the real standard simplex in the complex
affine hyperplane $\sum z_i=1$. For any compact $C$ in a manifold
give $\mathcal F(C)$ its neighborhood meaning and form
\[
 (A\mathcal F)(C)=
          \left|[n]\longmapsto\mathcal F(C\times\Delta^n)\right|.
\]
This gives a sheaf by the compact description
\cite[Theorem 7.3.4.9]{HTT}. Indeed finite closed excision commutes
with realization in spectra, and product neighborhoods are cofinal
around products of compact sets. Thus continuity on shrinking
compact neighborhoods holds as well. The construction is functorial
on compact germs, hence on manifolds by limits over compact sets.
The projections give $\eta:\mathcal F\to A\mathcal F$.

At a point germ $x$ the result is $A\mathcal F(*)$, by contraction
of centered coordinates by $z\mapsto tz$ with $t$ near $[0,1]$.
To see the homotopy on the realization, for each nondecreasing
$\theta:[n]\to[1]$ substitute
$t=\sum_{\theta(i)=1} z_i'$ in the interval variable, with
$(z_i')$ the simplex coordinates. These substitutions commute
with faces and degeneracies. They are holomorphic near the compact
sets in question and give a simplicial homotopy between the two
end maps. Thus the canonical Betti sheaf of $A\mathcal F(*)$
maps equivalently to $A\mathcal F$ on stalks. If $\mathcal F$ is
Betti, $\eta$ is an equivalence by contractibility of the
simplices, using convex neighborhoods at the point and then the
stalk test.

Also $A\eta_{\mathcal F}$ is an equivalence. At $*$ its target
is the double realization on $\Delta^a\times\Delta^b$, computed
by the diagonal simplicial spectrum. The map is given by the
first projection of the double simplex. Its section is the
diagonal. The other composite is homotopic to the identity by
affine interpolation of the second coordinate with the first,
using the same formula for $t$. The interpolation is polynomial
and commutes with simplex maps. Both source and target are Betti,
so the test at $*$ suffices. These facts prove the universal
property. Indeed for Betti $\mathcal E$ apply $A$ to maps into
$\mathcal E$ and use $\eta_{\mathcal E}^{-1}$. This gives a
right inverse for restriction along $\eta_{\mathcal F}$. The
other composite is precomposition by the equivalence
$\eta_{A\mathcal F}^{-1} A\eta_{\mathcal F}$, by naturality.
Hence $A=L$.

For compact $Y$, neighborhood cofinality gives
$\mathcal F_Y(C)=\mathcal F(Y\times C)$. The realization formula
immediately proves the claimed commutation. Exactness follows
from that formula. For connectivity, the functor
$E\mapsto\underline E$ sends $(m-1)$-coconnective spectra to
$(m-1)$-coconnective sheaves, since sections are limits of such
spectra. Its left adjoint $\mathcal F\mapsto(L\mathcal F)(*)$
therefore preserves $m$-connectivity.
\end{proof}

This reflection is symmetric
monoidal. In fact the left adjoint to $E\mapsto\underline E$
is given on suspension spectra of representables by
$\Sigma^\infty_+h_X\mapsto\Sigma^\infty_+ X^{\rm top}$, extending
by colimits and shifts. It descends through sheafification by
the adjunction with Betti sheaves and is monoidal by preservation
of products on representables and separate colimit preservation.
The Betti inclusion is itself symmetric monoidal, as can be
checked by its natural tensor map on stalks. 
\subsection{Periodicity from the projective line}
\begin{lemma}\label{lem:betti}
The map $\ksh\to L\ksh$ induces an isomorphism on homotopy
sheaves in degrees $\le0$. There is a multiplicative equivalence
$L\ksh\simeq\underline{\KU}$ identifying the class of
$\mathcal O(1)-1$ on $P$ with the usual reduced class.
\end{lemma}
\begin{proof}
The constants map
$\underline{\tau_{\le0}\ksh(*)}\to\tau_{\le0}\ksh$
is an equivalence by \ref{it:low}. Apply Lemma~\ref{lem:reflect}
to the fiber sequence defining this truncation. The first term
$\tau_{\ge1}\ksh$ stays $1$-connective under $L$ and the third
is already Betti. This proves the first claim.

Write $U=(L\ksh)(*)$, so $\pi_0U=\Z$, $\pi_{-1}U=0$.
By \eqref{eq:line} and compactness of $P$ we have
$\ksh\oplus\ksh\simeq\ksh_P$ as $\ksh$-modules.
One can use $1$ and $\mathcal O(1)-1$ for the basis since
$[\mathcal O(1)]+[\mathcal O(-1)]=2$ by the two homogeneous
coordinates. Reflect and use Lemma~\ref{lem:reflect} to get
\[
 U\oplus U\simeq U^{S^2}.
\]
The first term maps to constants and the second map is
multiplication by the image of the reduced line class.
Indeed these are the images of the two universal sections of
$\ksh_P$ and the commutation in that lemma preserves the unit
of reflection. Removing constants gives an equivalence
$U\simeq\Omega^2U$ of $U$-modules. Thus the class
$b\in\pi_2 U$ of $\mathcal O(1)-1$ is invertible and
$\pi_*U=\Z[b,b^{-1}]$.

The map from lines of Section~\ref{sec:input} induces a ring
map $\Sigma^\infty_+ B\cz\to U$, with the ordinary topology
on $\cz$. Indeed the bar terms of the classifying sheaf are
the representables $(\cz)^a$, and reflection computes the
topological bar by colimits. The universal class on the
two-sphere maps to $b$, with the dual tautological convention.
The ordinary classifying map of the holomorphic line is recovered
by applying realization to its frame torsor, or to its transition
functions on the two charts. Snaith's theorem
\cite[Theorem 6.5.1]{Lur} now gives a map $\KU\to U$ by
localization, an equivalence on homotopy groups.
\end{proof}

\subsection{The right column}
Put
\[
     \nsh=\tsh^{hS^1},\qquad \psh=\tsh^{tS^1}.
\]
Taking these operations in sheaves gives
\begin{equation}\label{eq:np}
 \nsh\simeq(\Omega^\bullet_{\rm hol}[[u]],u d_{\rm hol}),
 \quad
 \psh\simeq(\Omega^\bullet_{\rm hol}((u)),u d_{\rm hol}),
 \qquad |u|=-2.
\end{equation}
Indeed by \ref{it:hkr} we have a bounded mixed complex on
each chart. In dimension $d$ every tail from $u^j$ onward
in the negative construction is in degrees $\le d-2j$.
We detail how to pass from sheaves to the circle spectra
of the discrete ring pairs. Fix a germ $x$ in a chart of
dimension $d$ and put $V=\tsh$ restricted to this chart.
Compare
\[
         (V^{hS^1})_x\longrightarrow (V_x)^{hS^1}.
\]
Approximate $ES^1$ by the unit spheres $S(\C^j)$ with scalar
circle action. Each sphere is a finite free circle complex,
as is seen by lifting the cells of $\mathbb{CP}^{j-1}$
to the principal bundle. Equivariant maps from it to $V$
use finite limits and shifts of $V$ and so commute with
stalks. The fiber of the map from fixed points to this
approximation is
\[
             \operatorname{Map}(S^{\C^j},V)^{hS^1},
\]
where $S^{\C^j}$ is the one-point compactification and the
mapping object uses the based cotensor. After forgetting the
action this cotensor is $\Sigma^{-2j}V$. The fiber thus has
upper homological bound $d-2j$, since limits preserve upper
bounds. The same estimate applies with $V_x$ in place of $V$.
This proves the comparison degree by degree. Stalks commute
with orbits by colimits, hence with the Tate terms by the norm
triangle. The argument uses a fixed $d$ at a time.

By \ref{it:local} and equivariance, \eqref{eq:np} on a germ
therefore also computes negative and periodic cyclic homology
of the discrete ring pair. More precisely, the arrow from
$\ksh(x)$ to these negative cyclic groups is the one induced
by the trace on the pair. This follows from the natural map
of circle spectra before taking fixed points and the above
canonical comparison. These maps commute with substitutions
among germs. We require no corresponding bound on Hochschild
chains of all the unshrunk neighborhood rings.

We have $L\nsh=\psh$. Indeed the constants map
$\underline{\psh(*)}\to\psh$ is an equivalence by the
holomorphic Poincar\'e lemma, grouping terms by $q-j$ for
a $q$-form multiplied by $u^j$. The cofiber of $\nsh\to\psh$
is the filtered union of $u^{-a}\nsh/\nsh$ for $a>0$.
Successive subquotients are shifts of the graded sheaf of
holomorphic forms with zero differential. They reflect to
zero. In fact on a sheaf of modules over $\osh$, multiplication
by the coordinate interpolates between zero and the identity
over $\C$. Under the monoidal reflection the inclusions
of $0$ and $1$ into this representable agree by contractibility,
giving the assertion.

\subsection{The character and its lattice}
The unit square gives a map of sheaves of ring spectra
\begin{equation}\label{eq:reg}
                 c:\ksh\longrightarrow
          \dsh:=\underline{\KU}\times^h_{\psh}\nsh .
\end{equation}
Denote the lower map by $\chi:\underline{\KU}\to\psh$.
At $*$ the ring $\tsh(*)$ is $H\C$ by \ref{it:hkr}, with
the identity on the scalar corner. Its ring action of the
circle is trivial, since automorphisms of a discrete ring
spectrum form a discrete space. Thus
$\pi_*\psh(*)=\C[u,u^{-1}]$, with ordinary Laurent
multiplication. The class $u$ is the cohomology generator,
acting by shift of columns on \eqref{eq:np}.

\begin{lemma}\label{lem:period}
One has $\chi_*(b)=\lambda u^{-1}$ for
$\lambda=\pm2\pi i$. The sign depends on the convention for
identifying the reduced sphere class and the mixed complex.
In particular $\chi$ is the periodic character with this period.
\end{lemma}
\begin{proof}
On the equator $C=\{|w|=1\}$ of $P$, take the scalar unit
$w$. Its class maps to a generator of $\pi_1 U^{C}=\Z$.
Indeed the boundary on the two discs gives the reduced line
class up to sign, and on Betti sections the reduced boundary
is an isomorphism by the suspension description of $S^2$.
The trace of $w$ on the one-dimensional annulus is $dw/w$.
In degree one the negative complex has only this form term
on the annulus. The identification on sections follows from
\ref{it:hkr} by restriction to germs and the absence of
higher homology. Equivalently use cofinal Stein annuli.

In the periodic complex the same form represents its ordinary
de Rham class times $u^{-1}$, up to orientation sign.
Explicitly the summand $q-j=1$ is
$u^{-1}\osh\xrightarrow{u d}\Omega^1$ with its initial
term in degree two. The comparison from constants identifies
degree one with $H^1(C;\C)u^{-1}$ by integrating a primitive
around the circle. This gives
$\int_{|w|=1}dw/w=2\pi i$. Since $\chi$ acts on these Betti
sections by its coefficient map, the result follows.
A rational ring map out of $\KU$ is determined up to homotopy
by the image of the Bott generator. Indeed rational $\KU$ is
free commutative on its degree-two generator with that generator
inverted, as is seen on graded groups.
\end{proof}

We use $\lambda$ itself throughout, so no choice of the sign is
needed. Replacing $u$ by $-u$ changes the sign convention, with
the corresponding degree signs on forms. Both choices give
the same lattices $\lambda^p\Z=(2\pi i)^p\Z$.

\subsection{The first degrees of the comparison}
\begin{lemma}\label{lem:lowreg}
The map $c$ is an isomorphism on homotopy groups in degrees
$\le1$ on germs and closed polydiscs. On these sets the map
on the scalar corner in degree one is
\[
       \osh(D)^\times\longrightarrow
       \pi_1\dsh(D)\simeq\osh(D)/\lambda\Z,\qquad
                           f\longmapsto[\log f].
\]
\end{lemma}
\begin{proof}
On any such $D$ use cofinal Stein polydiscs, Cartan's theorem B
for forms, and radial contraction. The negative complex maps
isomorphically on nonpositive homotopy to the periodic one,
and both have zero negative odd groups. The periodic term
also has zero group in degree one. Thus projection to $\KU$
is an isomorphism on $\pi_{\le0}\dsh(D)$. On the $\ksh$ side
use \ref{it:low} and Lemma~\ref{lem:betti}, also for polydiscs
by evaluation at the center.

Model the difference from $\nsh\oplus\underline{\KU}$ to
$\psh$ by negative minus character. On a homological fiber
we use $d(a,h)=(da,f(a)-dh)$. The fiber of
$\nsh(D)\to\psh(D)$ has group $\osh(D)$ in degree one, via
\[
                     g\longmapsto (dg,u^{-1}g).
\]
Indeed projection to the negative term gives the closed
one-forms, every such form has a primitive, and changing it
by a constant gives precisely the copy of $\pi_2\psh(D)$.
The exact sequence for the pullback divides by the image
$\lambda\Z$ and $\KU_1(*)=0$.

Take $e^{zt}$ with $t\in\C$ constant on a disc containing
$[0,1]$. Its negative component is $t\,dz$, so the above
coordinate is $zt$ plus a constant modulo $\lambda\Z$.
Subtract endpoint evaluations. The unit at zero is trivial,
so the image of $e^t$ at a point is $[t]$. For a general
unit use its logarithm on a slightly larger disc or polydisc,
the form $d\log f$ and the value at the center. This proves
the formula. It is bijective by the ordinary exponential
sequence and \ref{it:low}.
\end{proof}

\section{Reduction modulo inverse Bott}\label{sec:bott}
Let $R=\ksh(*)$ and let $a\in\pi_{-2}R$ be the unique lift
of $b^{-1}$ by Lemma~\ref{lem:betti}. The trace of $a$ in
$\pi_{-2}\nsh(*)$ is $\lambda^{-1}u$, by the periodic
calculation and injectivity into $\pi_{-2}\psh(*)$. We first
take cofibers of multiplication by $a$ as modules, with
$X/a=\cofib(\Sigma^{-2}X\xrightarrow a X)$. This convention
applies to sheaves by using the constant action.

\begin{lemma}\label{lem:cof}
There is a natural equivalence $\dsh/a\simeq\tsh$. On a
closed polydisc or germ $D$, $\ksh(D)/a\to\tsh(D)$ induces
an isomorphism in degree zero with target $\osh(D)$.
Moreover $R/a$ is rational.
\end{lemma}
\begin{proof}
The two Betti terms of \eqref{eq:reg} have $a$ invertible.
Exactness thus identifies $\dsh/a$ with $\nsh/a$. We give
a check of the map from this cofiber that uses no multiplicative
identification of the complex of holomorphic forms.

The point circle ring is $H\C$ with trivial action. Dualize
the equivariant cofiber sequence
$S^1_+\to S^0\to S^{\C}$ over $H\C$, using the standard
complex representation. This gives a triangle of modules
with circle action
\[
    \Sigma^{-2}H\C\xrightarrow{e}H\C
           \longrightarrow \operatorname{Map}(S^1_+,H\C).
\]
Here and below the action is the ordinary homotopy coherent
one. A shift of a one-dimensional $H\C$-module has discrete
automorphism space, so the first term admits the indicated
trivialization since $BS^1$ is simply connected. After taking
fixed points the third term is $H\C$. In degree $-2$ the
first arrow on fixed points is therefore an isomorphism.
In particular $e$ represents a nonzero element of
$\pi_{-2}((H\C)^{hS^1})$, a one-dimensional complex vector
space. Change the trivialization by a nonzero scalar so that
the class is the image $\lambda^{-1}u$ of $a$.

Tensor the triangle over $H\C$ with $\tsh$, using its equivariant
module structure from the point, and take circle fixed points.
The last term is $\tsh$ with the forgetful map. Indeed tensor
commutes with the finite cotensor in that term, and equivariant
functions on the free orbit are evaluated at the identity.
The first map is the action of $a$ on $\nsh$. One can see
this by computing fixed points as maps from the equivariant
unit, on which an endomorphism acts equivalently by
precomposition or by tensoring it with the target.
Thus $\nsh/a\simeq\tsh$.

The nullhomotopy of the image of $a$ used here comes from
forgetting the action at the point. Choose it there and
extend by the module action throughout. Any two choices
are homotopic relative to their endpoints since
$\pi_{-1}H\C=0$. This identifies the comparison with the
map from the cofiber induced by the forgetful trace and
the same scalar nullhomotopy. In the column description the
forgetful map is projection to exponent zero.

At the point we have $\pi_2\dsh(*)=0$, since the coefficient
character is injective in degree two and $\pi_3\psh(*)=0$.
It follows by evaluation that
$a:\pi_2\dsh(D)\to\pi_0\dsh(D)=\Z$ vanishes. The same
holds for $\ksh$ by Lemma~\ref{lem:lowreg}. The cofiber
exact sequences for the two theories therefore compare
extensions of $\osh(D)^\times$ by $\Z$, isomorphically on
both ends. This proves the second assertion, with $1$ mapping
to the constant function $1$ by the trace of the unit.

The module $D_0=R/a$ is connective. Indeed
$a:\pi_i R\to\pi_{i-2}R$ is an isomorphism for $i\le0$
and $\pi_{-1}R=0$. These facts give the assertion directly
from the cofiber sequence, including degree $-1$.
Applying $[-,D_0]_R$ to that sequence gives
\[
         [D_0,D_0]_R\xrightarrow{\ \sim\ }\pi_0D_0=\C ,
\]
since the adjacent terms are $\pi_{-1}D_0$ and $\pi_{-2}D_0$.
For each $n>0$ write $\id_{D_0}=n f$ in this group. Then
$f$ is a two-sided inverse to $n\id_{D_0}$. This proves
rationality without requiring a multiplication on $D_0$.
\end{proof}

\subsection{Multiplication on the cofiber}
Write
\[
       \bsh=\ksh/a,\qquad
       \wsh=\fib(\bsh\longrightarrow\tsh),\qquad
       \esh=\cofib(c:\ksh\longrightarrow\dsh).
\]
We check the multiplicative structure, including the linearity
used later for a class with support. Over $\Q$ let
$H\Q[t]$ be free commutative on a class of degree $-2$.
It is polynomial on homotopy groups. Put
\begin{equation}\label{eq:ra}
 Q_a=R_\Q\otimes_{H\Q[t]}H\Q,\qquad t\mapsto a,\quad t\mapsto0 ,
\end{equation}
using the derived pushout of commutative ring spectra. Its underlying
$R$-module is $R/a$. Indeed the two-term free resolution of
the augmentation gives $(R/a)_\Q$, and Lemma~\ref{lem:cof}
applies. Thus we may write
\[
        \bsh=\ksh\otimes_R Q_a,\qquad
        \dsh/a=\dsh\otimes_R Q_a .
\]
The nullhomotopy at the point in Lemma~\ref{lem:cof} gives
a map of algebras $Q_a\to\tsh(*)$ over $R$, by freeness.
Hence the forgetful map $\dsh/a\to\tsh$ and the composite
$\bsh\to\tsh$ are ring maps. The latter is the adjoint
extension of the underlying trace using this fixed map at
the point. This last description makes sense for any
$\dcat$-linear functor in our diagrams. In the module
notation for sheaves a tensor over $R$ means the action of
the constant ring. On arbitrary sections, taking the cofiber
of $a$ commutes with sections by exactness, and the natural
extension of scalars using $Q_a$ computes it by the same
two-term resolution. This includes sections on compact sets.

\begin{proposition}\label{prop:first}
The map $\bsh\to\tsh$ is surjective on every homotopy sheaf and
an isomorphism in degree zero. Its fiber $\wsh$ is $1$-connective
and rational. On germs we have natural identifications
\[
 \pi_i\wsh=\ker(\pi_i\bsh\to\pi_i\tsh)
\]
as $\osh$-modules. The comparison $c$ is an equivalence if
$\wsh=0$.
\end{proposition}
\begin{proof}
As for $D_0$, the nonpositive calculation gives connectivity
of $\bsh$ on all germs. It is rational by scalar extension.
Degree zero follows from Lemma~\ref{lem:cof}. The functions
and the images of the classes $[\exp z_i]$ generate the
graded algebra of holomorphic forms on every germ, by
\ref{it:hkr}. Thus the maps on homotopy are onto.
Exactness gives the assertion about the kernel, including
the module structure via $\pi_0\bsh=\osh$.

Finally $\esh/a\simeq\Sigma\wsh$ by the cofiber square.
If $\wsh=0$ then $a$ acts invertibly on $\esh$, which is bounded
below by Lemma~\ref{lem:lowreg}. A bounded below periodic
spectrum vanishes, as one sees by iterating toward negative
degrees on each stalk.
\end{proof}

\subsection{The connecting operation}
Write $p$ and $\delta$ for the following arrows on sections.
\[
 \pi_i\ksh\xrightarrow{p}\pi_i\bsh\xrightarrow{\delta}
       \pi_{i+1}\ksh\xrightarrow{a}\pi_{i-1}\ksh .
\]
On $\pi_*\bsh$ put $\partial=p\delta$, of degree $+1$.
For a unit $f$ we write $[f]$ for its class in $\pi_1\ksh$.
\begin{lemma}\label{lem:operation}
On a closed polydisc or germ $D$,
$\delta:\osh(D)\to\osh(D)^\times$ has the form
$\delta g=\exp(\kappa g)$ for one
$\kappa\in\{2\pi i,-2\pi i\}$. On any section ring
$\partial$ is a square-zero graded derivation over $\Q$.
\end{lemma}
\begin{proof}
The cofiber sequence and Lemma~\ref{lem:cof} identify the
kernel of $\delta$ with the integer functions, and its image
with all units. At $*$ it is an additive-to-multiplicative
homomorphism $\C\to\cz$. Apply $\delta$ to the coordinate
on discs of every radius. The resulting units are holomorphic,
and give the point homomorphism at every value by naturality.
Hence that homomorphism is entire. Differentiating its group
law and using its kernel gives the asserted exponential.
On a closed polydisc of positive radii, evaluation on
its interior gives the formula by the identity theorem on
a slightly larger polydisc. For a germ, represent the function
on such a closed polydisc and pull the formula back. A single
value at the center would not determine a germ.

Clearly $\partial^2=0$. We may rationalize the section ring
of $\ksh$ in checking the derivation property, since the
cofiber is already rational. In rational commutative differential
graded algebras \cite[Proposition 7.1.4.11]{HA}
the derived quotient \eqref{eq:ra} is modeled
by adjoining an exterior letter $e$ of homological degree
$-1$ with $de=a$ for a cycle representing $a$. With $e$
on the left, taking its coefficient gives the connecting map
up to the sign convention. Its composite with inclusion
is the odd derivation $\partial/\partial e$ up to that sign.
\end{proof}

On the compact sets we use there is a natural action of
$\osh(S)$ via $\pi_0\bsh(S)$. Indeed pull back the coordinate
from a closed disc containing the image in its interior.
This does not depend on the disc by enlargement. Sums and
products agree by using two input discs and a disc large
enough for the resulting function of their coordinates.
This uses Lemma~\ref{lem:cof} on the product and agrees with
its identification on every polydisc. In particular a
nowhere vanishing holomorphic function acts invertibly.
\section{A residue formula and division by a coordinate}\label{sec:divide}
For $x$ a germ, write $x\times0$ for the germ with one extra
variable $z$. Write $\vsh(x)$ for the value of a homotopy
sheaf on the germ, i.e.\ its stalk. The next result is needed
only in the first possible nonvanishing degree.

\begin{theorem}\label{thm:divide}
Suppose $\pi_i\wsh=0$ for $i<r$, and put $\vsh=\pi_r\wsh$.
Then the following sequence is exact on every pointed germ.
\[
 0\longrightarrow\vsh(x\times0)
    \xrightarrow{\ z\ }\vsh(x\times0)
    \xrightarrow{\ \mathrm{ev}_0\ }\vsh(x)
                 \longrightarrow0 .
\]
The last arrow is split by pullback.
\end{theorem}

We use a supported operation on $\bsh$ alone. The
surjectivity in Proposition~\ref{prop:first} lets us work with
an ordinary kernel on germs. This avoids constructing a
supported operation on the fiber of the trace.

\subsection{Residue on the Bott cofiber}
Let $D$ be the closed disc $|w|\le R_0$ in $P$, $D'$ its
closed exterior and $C=\partial D$. Take a closed polydisc $S$
in the other variables. Write $T=\bsh$, $T_q=\pi_qT$.
The splitting \eqref{eq:line} passes to $T$ by taking the
cofiber of $a$. It is linear over $T(S)$ by the projection
formula and extension along $R\to Q_a$. The same two
basis classes give the splitting for $\tsh$ by their trace,
so the map from $T$ to $\tsh$ commutes with the two projections.
The boundary for the two closed discs times $S$, followed by
projection to the reduced summand with basis
$\mathcal O(1)-1$, gives
\[
             \rho:T_q(C\times S)\longrightarrow T_{q-1}(S).
\]
Fix the sign so that $\rho(p[w])=1$ on $\bsh$, possible by
the clutching calculation in Section~\ref{sec:input}. Use
the same sign on all modules. A class extending to either
disc has zero residue. Base coefficients on the right pass
through $\rho$ unchanged, those on the left of degree $j$
acquire the sign $(-1)^j$.

\begin{lemma}\label{lem:residue}
If $h$ is holomorphic near $S$ with $|h|<R_0$ on $S$, then
for $v\in T_q(D\times S)$ we have
\begin{equation}\label{eq:residue}
       \rho\bigl(p[w-h]\,v|_{C\times S}\bigr)=v(h)
                          \quad\text{in }T_q(S).
\end{equation}
The right side is pullback to the graph.
\end{lemma}
\begin{proof}
We keep the trivialization of the two-term complex on the
equator throughout. Forgetting this trivialization would
give only its zero class on the disc.

\emph{The supported scalar class.}
Put $X=D\times S$, $Y=C\times S$, $A=\osh(X)$,
$A'=\osh(Y)$ and $f=w-h$. Consider
\[
        K_{\rm s}=\fib(K(A)\to K(A')),\qquad
        T_{\rm s}=\fib(T(X)\to T(Y)).
\]
The two-term perfect complex $L_f=[A\xrightarrow{f} A]$
in homological degrees $1,0$ has a specified equivalence
to zero on $Y$. It determines an element $\xi_f\in\pi_0K_{\rm s}$,
with
\begin{equation}\label{eq:scalar-boundary}
         \xi_f=\pm\partial_{\rm s}[f],\qquad
                  [f]\in K_1(A').
\end{equation}
Here $\partial_{\rm s}$ is the boundary for the indicated fiber.
To verify this with its path information, the cofiber sequence
$A\to A\to L_f$ gives the natural path
$[A]+[L_f]\sim[A]$ in the $K$-space. Concretely it is the
two-simplex for that sequence in the $S$-construction, with
the direct sum path used to write the concatenation as addition.
This description works in connective $K$-theory and maps to
nonconnective $K$-theory. Compare to the identity sequence
$A\xrightarrow{1} A\to0$, using the same cancellation on both.
This trivializes $[L_f]$ on $X$. On $Y$ the two sequences are
isomorphic by $(f,1,0)$, with the last component the specified
equivalence to zero. Naturality of the two-simplex shows that
the difference of the two trivializations is the loop of $f$
on the first copy of $A'$. The middle component contributes
a constant path. This is \eqref{eq:scalar-boundary} by the path
description of a homotopy fiber. Only the same boundary sign
for all inputs is involved.

\emph{The action on the Bott cofiber.}
A perfect complex over $A$ acts on $\rcat(X)$ via the
free line with its $A$-action. Extension from $D(A)$ is
strongly continuous by compactness of that line, and
multiplication is strongly continuous by \ref{it:line}.
The action commutes with restriction and is $\dcat$-linear
in the module variable. The external continuous $K$-product,
extended along $R\to Q_a$ in that variable, therefore gives
\[
 \begin{tikzcd}
 K(A)\wedge T(X)\ar[r]\ar[d]&T(X)\ar[d]\\
 K(A')\wedge T(X)\ar[r]&T(Y).
 \end{tikzcd}
\]
The lower map first restricts the second input. These
actions are multiplication by the corresponding scalar classes
in $T$, by the unit and associativity of the product.

On taking vertical fibers we get
$K_{\rm s}\wedge T(X)\to T_{\rm s}$. In particular the image
of $\xi_f$ paired with $v$ is, up to the boundary sign, the
boundary of $p[f]\,v|_Y$. This follows by naturality of
boundaries with $v$ in the right factor, using exactness of
smash with a fixed spectrum.

\emph{Factorization before forgetting support.}
For a perfect complex $L$ the operation of its class in this
pairing is the map on $T$ of tensor with the corresponding
object. Indeed the class is the image of the unit of
$K(\mathbb S)$ under the compact-object functor
$\mathrm{Sp}\to D(A)$ specified by $L$. Compose that functor
in the first variable with the action and use the unit axiom
for the product. This holds for families of equivalences
of perfect complexes as well, by functoriality on mapping
spaces. Thus for $\xi_f$ the map to $T_{\rm s}$ is given by
\[
           M\longmapsto L_f\otimes_A M
                 \simeq\cofib(f:M\to M),
\]
equipped with the zero restriction induced by the specified
equivalence on $Y$. A zero functor here induces the pointed
zero map, with the comparison through the zero category.

Let $i:S\to X$ be the graph. By the bimodule resolution
of \ref{it:line}, the last functor is $i_*i^*$. Extension of
scalars $i^*$ is strongly continuous. Restriction of scalars
$i_*$ has continuous right adjoint because the graph algebra
has a two-term resolution by finite free modules over
$\mathcal O(X)$. Its composite with restriction to $Y$ is
already zero. Indeed on free graph modules this follows
from invertibility of $f$ after restriction, and free
modules generate under colimits by the bar resolution.
The two equivalences to zero agree up to contractible
choice in the functor category since their target is zero.
Applying continuous $K$-theory and extending scalars exhibits
the map to $T_{\rm s}$ as
\[
             T(X)\xrightarrow{i^*} T(S)
                       \xrightarrow{(i_*,\,0)} T_{\rm s}.
\]
In particular the factorization includes the path over $Y$.

Finally closed excision identifies $T_{\rm s}$ with
$\fib(T(P\times S)\to T(D'\times S))$. Its map to the
projective line theory takes equator boundaries to the
two-disc boundary, up to the fixed sign. Thus the left
side of \eqref{eq:residue} depends only on $i^*v$. Replace $v$
by the pullback of $v(h)$ from $S$. Since
$[w-h]=[w]+[1-h/w]$ and the second term extends to $D'$,
the normalization and right linearity give the formula
with sign $+1$.
\end{proof}

\subsection{Division by one coordinate}
\begin{proof}[Proof of Theorem~\ref{thm:divide}]
Represent $v$ by a class of $\pi_r\bsh$ on a small closed
$w$-disc $D$ times a closed polydisc of base variables.
Its trace vanishes as a germ. Shrink the product once more
so that its trace vanishes on this compact product itself.
This is possible by the filtered-colimit description of
germs. Adjoin a variable $z$ to the base with $|z|<R_0$.
Apply Lemma~\ref{lem:residue} with $h=z$ and $h=0$.

First, if $w v(w)=0$ as germs we may shrink so this equality
holds on the whole product of closed discs. The function $w$
is invertible on the equator in the degree-zero ring. In fact
$w$ and $1/w$ are obtained by pullback from closed discs of
values, and their product is one by the same assertion for
multiplication of two disc coordinates and restriction.
Hence $v$ restricts to zero there. Equation~\eqref{eq:residue}
now gives $v(z)=0$, proving injectivity.

For exactness in the middle use only a first order calculation.
On a small disc about zero set
\[
              g(t)=\frac{\log(1-t)}{\kappa t},\qquad g(0)=-\kappa^{-1} .
\]
On the equator product use $t=z/w$, shrinking the $z$-disc
so that this substitution lands in the small disc. In the ring
of the Bott cofiber on the equator product we have
\begin{align}
 p[1-z/w]
  &=\partial\bigl(tg(t)\bigr) \notag\\
  &= z\,\partial\bigl(w^{-1}g(z/w)\bigr)
       +(\partial z) w^{-1}g(z/w).
                                           \label{eq:firstorder}
\end{align}
The first equality pulls back the exponential formula in
Lemma~\ref{lem:operation}. The second uses the derivation rule.
The factor $\kappa^{-1}$ stays inside the argument of
$\partial$. The rule is only required over $\Q$. We neither
differentiate the power series term by term nor assume
$\partial\kappa=0$.

Subtract the two graph evaluations, using the product formula
$[w-z]-[w]=[1-z/w]$ in $K_1$. By \eqref{eq:firstorder},
\[
 v(z)-v(0)=
 z\,\rho\bigl(\partial(w^{-1}g(z/w))\,v(w)\bigr)
 -(\partial z)\,\rho\bigl(w^{-1}g(z/w)\,v(w)\bigr).
\]
Both residues on the right map to zero in $\tsh$ by
naturality of the two-disc boundary and the reduced
projection, since the image of $v(w)$ is zero on the
chosen product. On passing to the base germ including $z$,
the second residue belongs to $\pi_{r-1}\wsh=0$ and the
first to $\pi_r\wsh=\vsh$, by Proposition~\ref{prop:first}.
This proves exactness since evaluation splits. The argument
uses no surjectivity assertion on the equator.
\end{proof}

\section{Realization on a simplicial family of germs}\label{sec:real}

Here we use a property peculiar to germs. Adjoining variables
gives a simplicial diagram for which the positive part of
algebraic $K$-theory commutes with realization. We first give
a criterion for this statement.

\begin{lemma}\label{lem:real}
Let $R_\bullet$ be a simplicial unital ring, $R=|HR_\bullet|$
its realization as a connective ring spectrum, and $R_0'$ its
ring of components $\pi_0R$. Assume in each degree $n$ and
for every $h\ge1$ that a matrix over $R_n$ is invertible
whenever its image in $M_h(R_0')$ is invertible. Then the
canonical map
\[
        \big|\tau_{\ge1}K(R_\bullet)\big|
                    \longrightarrow \tau_{\ge1}K(R)
\]
is an equivalence. It is compatible with augmentations and
sections between such diagrams.
\end{lemma}
\begin{proof}
The underlying additive space of $R$ is the realization of
the underlying sets of $R_n$. This follows from the simplicial
abelian group description of connective $H\Z$-modules, or
from preservation of sifted colimits by the underlying space
on connective spectra. Realization of these ring objects and
passage to fixed size matrices are computed on underlying
objects, since the relevant tensor products preserve colimits
in each variable and finite products commute with realization.

The components of the matrix space are indexed by $M_h(R_0')$.
It splits over this discrete set before realization, since
every simplex lies over a single element. Our assumption
identifies the simplicial subspace of invertibles with the
whole inverse image of $\GL_h(R_0')$. Thus
\[
              |\GL_h(R_\bullet)|\simeq\GL_h(R).
\]
The comparison respects multiplication. Taking classifying
spaces commutes with this realization by applying the same
finite product argument to the group bar, and stabilization
commutes with realization by colimits. We get
$|B\GL(R_\bullet)|\simeq B\GL(R)$.

For a connective ring spectrum $L$ the natural map
\[
 B\GL(L)\longrightarrow \Omega^\infty\tau_{\ge1}K(L)
\]
is an integral homology equivalence by the plus construction
\cite[Remark 9.33 and Lemma 9.39]{BGT}. We use just the
zero component as in \cite[proof of Lemma 2.4]{LT}. The map uses automorphisms of free
modules translated to the zero component. These maps are
natural under extension of scalars, including the stabilization
by one free summand. Realization preserves homology equivalences
of simplicial spaces, by the skeletal spectral sequence. Thus
\[
 |\Omega^\infty\tau_{\ge1}K(R_\bullet)|
              \longrightarrow\Omega^\infty\tau_{\ge1}K(R)
\]
is also an integral homology equivalence. The source is the
underlying space of the realized positive spectrum. Both
spaces are connected grouplike commutative spaces. For a
direct way to finish, take one delooping by the internal bar
for addition. Each bar level still gives a homology equivalence
by the product theorem. The resulting map of simply connected
spaces is an equivalence by homology Whitehead. Looping and
using connectivity proves the lemma.
\end{proof}

\subsection{The simplicial system}
For a germ $x$ let $x[p]$ denote $x$ with $p$ additional
variables $z_1,\ldots,z_p$ at zero. Applied to rings of functions,
the following faces go from degree $p$ to degree $p-1$.
\begin{itemize}
\item $d_0$ puts the first variable equal to zero and $d_p$
puts the last equal to zero.
\item For $0<i<p$, $d_i$ puts the $i$th and $(i+1)$st
variables equal to the same variable.
\end{itemize}
Degeneracies skip an input variable, making functions independent
of it. These are the faces and degeneracies of the pointed
simplicial circle $\Delta^1/\partial\Delta^1$ on the labels
of the variables. They give a simplicial diagram on applying
the contravariant germ functors, with augmentation evaluating
all new variables at zero and section by constants in them.
In particular $d_0=d_1$ in degree one. Define
\[
   A_p=\Q\oplus I_{x[p]},\qquad A=|HA_\bullet|,\qquad
             A_0=\Q\oplus I_x .
\]
The first summand denotes the scalar unitization. All rings
in the simplicial diagram are discrete. We have $\pi_0 A=A_0$
since the faces in degree one agree. The map $A\to HA_0$
is the truncation map.

For a spectrum-valued functor on the germs write
\[
        \widetilde F_p=\fib(F(x[p])\to F(x)).
\]
For a functor on the rings $A_p$ use the analogous notation
with $A_0$ in the target. All these fibers are split
summands. We will prove
\begin{equation}\label{eq:realzero}
             \boxed{\displaystyle |\widetilde\wsh_\bullet|=0 .}
\end{equation}
There is no formal commutation of circle fixed points with
geometric realization in this assertion.

\begin{lemma}\label{lem:realK}
The natural map
\[
          |\widetilde\ksh_\bullet|
                     \longrightarrow\fib(K(A)\to K(HA_0))
\]
is an equivalence.
\end{lemma}
\begin{proof}
In each degree identify $\widetilde\ksh_p$ with
$\fib(K(A_p)\to K(A_0))$ using \ref{it:local} and cancellation
of the common scalar term. The fibers are $1$-connective
by \ref{it:low}, since the two evaluations to $*$ agree
and the maps split.

The matrix condition of Lemma~\ref{lem:real} is satisfied.
An invertible matrix at $A_0$ lifts with its inverse by the
constant section. After dividing out this lift the given
matrix is $1+T$ where $T$ is in the matrix ideal and
vanishes on setting the extra variables equal to zero.
In particular its value at the origin is zero. Shrink the
germ to have norm less than $1/2$. The inverse is holomorphic
in bounded operators and differs from one by an element
of the same ideal, since
$(1+T)^{-1}-1=-(1+T)^{-1}T$.
Thus Lemma~\ref{lem:real} applies. Take the split fibers
from the respective positive covers to the one at $A_0$,
using exactness of realization.

Here the fiber for the realized ring is also $1$-connective.
Indeed $A\to HA_0=H\pi_0A$ is split and induces an isomorphism
on nonpositive $K$-groups by \cite[Theorem 9.53]{BGT}.
For split maps the fiber is a summand. Taking a positive
cover therefore keeps it whenever it is $1$-connective.
This proves the equivalence on the full fibers without
invoking any trace comparison.

\end{proof}

\begin{lemma}\label{lem:realN}
The natural map
\[
  |\widetilde\nsh_\bullet|\longrightarrow
           \fib(\HC^-(A/\Q)\to\HC^-(A_0/\Q))
\]
is an equivalence.
\end{lemma}
\begin{proof}
We use the ring-level description verified after
\eqref{eq:np}, again cancelling the scalar terms. In each
degree $\HP(A_p/\Q)\to\HP(A_0/\Q)$ is an equivalence.
Indeed its relative term after splitting off $\Q$ is
the map of periodic complexes of holomorphic germs, an
equivalence by the Poincar\'e lemma. The corresponding map
for $A\to HA_0$ is also an equivalence, this time by the
truncation theorem.

For any circle spectrum $V$ use the natural norm sequence
\[
               \Sigma V_{hS^1}\longrightarrow V^{hS^1}
                                     \longrightarrow V^{tS^1}.
\]
The suspension is the adjoint representation shift for the
circle. Apply this first to the split relative Hochschild
spectra in each degree and then to the one for $A$. In both
cases the last term is zero, by the two assertions just
proved. Absolute rational Hochschild homology commutes with
realization, even with its circle action, by the cyclic bar
formula. Each finite tensor power does so by the diagonal
property of sifted colimits. Split fibers commute by exactness
and homotopy orbits by colimits. Hence the comparison on
the first terms is an equivalence, proving the assertion
on the middle terms.
\end{proof}

\begin{proposition}\label{prop:realzero}
Equation~\eqref{eq:realzero} holds for every $x$.
\end{proposition}
\begin{proof}
To fix the comparison maps, set
$K_{\rm rel}=\fib(K(A)\to K(HA_0))$ and
$N_{\rm rel}=\fib(\HC^-(A/\Q)\to\HC^-(A_0/\Q))$.
Naturality gives the square
\[
 \begin{tikzcd}
 \lvert\widetilde\ksh_\bullet\rvert\ar[r]\ar[d] &
             \lvert\widetilde\nsh_\bullet\rvert\ar[d]\\
 K_{\rm rel}\ar[r,"d"] & N_{\rm rel}.
 \end{tikzcd}
\]
Indeed cancellation of the common scalars on the top row
takes place on the whole trace diagram. The two vertical
arrows are the maps from the cocone $HA_p\to A$.
Lemmas~\ref{lem:realK} and~\ref{lem:realN} prove that these
very maps are invertible. By the first truncation input in
\eqref{eq:trunc-input}, applied to $A\to H\pi_0A$, the
bottom map is an equivalence after rationalizing the source.
This follows by taking the two successive fibers of the
truncation square in the opposite order. Consequently the
upper horizontal map is an equivalence after rationalization.

Now use the action of $a$ on the \emph{upper} row.
This row comes from the trace on germs and is $R$-linear.
Exactness of realization and of reduction, together with
$\nsh/a\simeq\tsh$, identifies its cofiber modulo $a$ with
$\Sigma|\widetilde\wsh_\bullet|$. It vanishes rationally, and
$\wsh$ itself is rational by Proposition~\ref{prop:first}.
This proves \eqref{eq:realzero}. The realized ring needs
no extra $R$-module structure.
\end{proof}

\section{Vanishing of the obstruction and the Deligne filtration}\label{sec:kill}
Write $x[p]$ as in Section~\ref{sec:real}. We record exactly
what the first two simplicial degrees detect.

\begin{lemma}\label{lem:linearbar}
Let $V$ be a contravariant module over holomorphic functions
on pointed germs satisfying the exact sequence of
Theorem~\ref{thm:divide}. Then
\[
   H_1(\widetilde V_\bullet)\simeq V(x),\qquad
                                [zv]\longleftrightarrow v.
\]
\end{lemma}
\begin{proof}
Use normalized chains modulo degeneracies. In degree one these
are $zV(x[1])$, and all are cycles. In degree two subtract
$F(s,0)+F(0,t)-F(0,0)$ from $F(s,t)$ to get the unique
representative vanishing on both axes. Such representatives
are precisely $st V(x[2])$. Indeed divide first by $t$ and
use injectivity of $t$ on the other axis to divide the quotient
by $s$. The boundary is minus restriction to the diagonal,
with image $z^2 V(x[1])$ since diagonal restriction splits.
Cancel $z$ and evaluate at zero. Removing the constant
simplicial summand leaves positive homology unchanged.
\end{proof}

\begin{theorem}\label{thm:kill}
Given Proposition~\ref{prop:inputs}, the comparison $c$ of
\eqref{eq:reg} is an equivalence on all complex manifolds,
including the germs.
\end{theorem}
\begin{proof}
If $\wsh\ne0$, choose the least $r$ over the whole site
with $\vsh=\pi_r\wsh\ne0$, using Proposition~\ref{prop:first}
and the stalk test. Choose a germ $x$ with $\vsh(x)\ne0$.
Set $Y_p=\widetilde\wsh_p$. The evaluations split, so each
$Y_p$ is $r$-connective and $Y_0=0$. We have
\[
    \pi_{r+1}|Y_\bullet|\simeq H_1(\pi_rY_\bullet)
                       \simeq \vsh(x).
\]
Indeed the realization of the levelwise $(r+1)$-connective
cover is $(r+2)$-connective. Its zeroth skeleton vanishes,
and layer $p\ge1$ is the $p$-fold suspension of a summand
of the $p$th term. The remaining truncation is the simplicial
Eilenberg--Mac Lane spectrum of $\pi_rY_\bullet$ shifted
by $r$. This gives the first isomorphism. The second follows
from Theorem~\ref{thm:divide} and Lemma~\ref{lem:linearbar}.
But Proposition~\ref{prop:realzero} gives $|Y_\bullet|=0$.
Thus $\wsh=0$, and Proposition~\ref{prop:first} proves the
comparison. Equivalence is detected on underlying spectra.
\end{proof}

A failure at the point would already be detected in simplicial
degrees one and two. The connectivity estimate for the remaining
layers still uses the lower bound in all dimensions.

\subsection{The point and the germs}
We record the consequences, pending the proofs of the inputs.
At the point the quotient $\psh(*)/\nsh(*)$ has a copy of
$\C$ in each strictly positive even degree and nothing else.
The period calculation and the homotopy sequence give
\begin{equation}\label{eq:coeff}
 K_i(I)\simeq
 \begin{cases}
 \Z&i\le0\text{ even},\\
 \C/(2\pi i)^p\Z&i=2p-1,\quad p\ge1,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
The projective-line calculation uses no part of this positive
degree answer.

On germs evaluation splits by constants and induces
equivalences on the two Betti terms. Thus the kernel in the
statement of Theorem~\ref{main:germ} is the homology of the reduced
negative complex. A term $\omega_q u^j$ in degree $i$ has
$q=i+2j$, $j\ge0$. For $j>0$ and $q>0$ every closed term is
a boundary by the Poincar\'e lemma, and for $q=0$ the
constants are removed. For $j=0$ there is no incoming
differential. This gives precisely the positive closed forms,
by projection to underlying Hochschild homology. The same
argument applies to a closed polydisc by Cartan's theorem B
on cofinal neighborhoods and radial contraction. In fact
there is an additive equivalence, natural in pointed germs,
\begin{equation}\label{eq:closedforms}
 \fib\bigl(K(I_x)\to K(I)\bigr)
      \simeq
          \bigoplus_{q=1}^{\dim x}
                 H\bigl(\Omega^q_{{\rm hol},x,{\rm closed}}\bigr)[q].
\end{equation}
Here $H$ denotes the Eilenberg--Mac Lane spectrum. Include
the closed forms in exponent zero of the reduced negative
complex. This is a chain map and the calculation just given
shows it is a quasi-isomorphism. The equivalence with that
complex is projection from the reduced comparison square.

For $i>0$ write a closed form as
$\omega=d(\sum_{|L|=i-1} f_L\,dz_L)$ in centered coordinates,
with each $L$ in increasing order. Its unique lift in the kernel
is
\begin{equation}\label{eq:lifts}
   \sum_L\{e^{f_L-f_L(x)},e^{z_{l_1}},\ldots,e^{z_{l_{i-1}}}\}.
\end{equation}
Braces indicate products of the images of scalar units.
Each term evaluates to zero and gives $df_L\wedge dz_L$
by \ref{it:hkr}. Neither the choice of primitive nor the
choice of coordinates affects the answer. The product in
the kernel is exterior multiplication. A constant of nonzero
degree annihilates it since the underlying trace at $*$
is concentrated in degree zero. On a threefold,
$z_3\,dz_1\wedge dz_2$ is excluded from the kernel because its
differential is nonzero. On a surface every
holomorphic two-form is closed.

\subsection{Descent and the two ideals}
The sheaf equivalence gives the comparison for ordinary
sections and, separately, for compactly supported sections.
Section~\ref{sec:global} explains why the latter compute
$\Kc(\rcat(X))$. A countably infinite discrete manifold
already distinguishes the product given by ordinary sections
from the direct sum with compact supports. Modulo every
$n\ge2$ we obtain $\ksh/n\simeq\underline{\KU/n}$ since
the cyclic terms are rational.

The inclusion $G\subset J$ induces an equivalence
$\ksh_G\to\ksh_J$. Indeed it preserves the scalar lines
and their classes, hence is an equivalence on Betti
reflections by Lemma~\ref{lem:betti}. It acts by the
identity on forms by \eqref{eq:inputtrace}, also before
taking fixed points. Use the naturality of the square.
In particular
\[
                        K(J_x/G_x)=0
\]
with the relative convention. To see the excision involved,
use the unitizations $\Q\oplus J_x$ and $\Q\oplus(J_x/G_x)$.
Excision for $G_x$ identifies the fiber on $K$-theory with
$K(G_x)$, and one can cancel the common split scalar term.
The quotient assertion includes $x=*$.

\subsection{Deligne cohomology}
For $p\in\Z$ and $\Lambda=\Z$ or $\Q$, set
$\Lambda(p)=(2\pi i)^p\Lambda$. In cohomological notation
use the analytic Deligne complex
\[
  \Lambda(p)_{\mathcal D}=
       \underline{\Lambda(p)}\times^h_{\Omega^\bullet_{\rm hol}}
                                  \Omega^{\ge p}_{\rm hol},
\]
with forms beginning in degree zero also for $p\le0$.
Group the complexes in \eqref{eq:np} by $p=q-j$. Their
homological degrees are $2p-q$. Weight $p$ gives all forms
in $\psh$ and exactly $q\ge p$ in $\nsh$. Filter both by
weights at least $p$ and use $\underline{\tau_{\ge2p}\KU}$
in the Betti term. These maps respect the filtration by the
Poincar\'e lemma and truncation of the coefficient character.
Taking pullbacks at each level gives a complete exhaustive
filtration of $\ksh$ with
\[
                   \operatorname{gr}^p\ksh
                          \simeq\Z(p)_{\mathcal D}[2p].
\]
Indeed successive cofibers are exact on these squares and
$b^p$ maps to $\lambda^p$. On a chart of dimension $d$
the retained terms in the forms have degrees $\ge2p-d$,
while excluded terms have degrees $\le 2p-2$. Together with
finite cohomological dimension and the corresponding bounds
on the Betti truncations this gives the convergence claims.

Rationally $\KU$ splits into its even coefficients, taking
$b^p$ to $\lambda^p\in\Q(p)$. Thus
\[
           \ksh_\Q\simeq\bigoplus_{p\in\Z}
                                     \Q(p)_{\mathcal D}[2p].
\]
On a finite-dimensional manifold only finitely many weights
contribute in each degree of derived sections, with or without
compact supports. This follows from the same bounds and the
real covering dimension bound on cohomology. In particular for
compact $X$ we obtain
\begin{equation}\label{eq:globaldel}
       \Kc_i(\rcat(X))\otimes\Q\simeq
           \bigoplus_{p\in\Z}H^{2p-i}_{\mathcal D}(X,\Q(p)).
\end{equation}
Here rationalization commutes with sections on compact spaces
of finite covering dimension, by compactness for filtered
colimits and finite cohomological dimension as in
Section~\ref{sec:compact}. The formula for the category on
a noncompact finite-dimensional manifold has compact supports
on the right. Ordinary sections of the rationalized sheaf give
the ordinary formula.

\section{Decay, common divisors and excision}\label{sec:factors}
We now prove the inputs of Proposition~\ref{prop:inputs}.
Use $H=\ell^2(\N;\C)$ with $\N=\{1,2,\ldots\}$, $B=B(H)$
and $\N_0=\N\cup\{0\}$. We use one convention for decay
throughout the operator calculations.

\subsection{Weights and series}
For a weight $v\ge1$ say a scalar family is \emph{decreasing
of type $I$} if its absolute values obey the indicated estimates.
\begin{align*}
 J&:\quad C_m v^{-m}\quad\text{for every }m\ge1,\\
 G&:\quad C e^{-c v^\epsilon}
                    \quad\text{for some }c,\epsilon>0 .
\end{align*}
The constants may depend on the family. This terminology
imposes bounds only, with no monotonicity requirement. We
always allow a decrease in the exponent for $G$, and we can
take $\epsilon\le1$. For several weights use their sum. The
same conventions apply to norms in a Banach space. On a
set of polynomial growth, meaning that the number of weights
$\le n$ counted with multiplicities is $O(n^b)$ for some
$b$, such families are summable to any positive power. These
bounds are unaffected by multiplication by a polynomial or
a change between weights bounded by polynomials in one
another. Tails past weight $n$ have the same type of bound
in $1+n$. For $G$ one can keep half the exponent coefficient
$c$ for summation and use the other half for the tail. For
$J$ use a sufficiently large additional inverse power.

An operator belongs to $I$ if its singular values satisfy the
corresponding bounds in $j$. This describes a two-sided ideal
by the singular value estimates for products and
$s_{i+j-1}(a+b)\le s_i(a)+s_j(b)$. It is closed under taking
positive powers of positive elements. A tensor product
of two such operators again has this decay because the
pairwise products of singular values have the bounds in
$i+j$, and the number of pairs through a given weight is
polynomial. We use these assertions also for operators
between separable Hilbert spaces.

Fix $d\ge0$, $M=\N_0^d$, $w_\nu=1+|\nu|$ with
$|\nu|=\sum\nu_i$. For $r>0$ let $s_r(V)$ consist of
series $\sum a_\nu z^\nu$ with normalized coefficients
$r^{|\nu|}a_\nu$ decreasing of type $I$ in $w_\nu$.
We suppress $I$ in this notation. Define
\[
       A_r=s_r(\C),\qquad B_r=s_r(B),\qquad I_r=B_r I B_r .
\]
Products use convolution. The sums at each multi-index have
polynomially many terms, and one of the two input degrees
is at least half the output degree. Differentiation also
preserves these estimates. Rescaling gives the calculation
at $r=1$. Restriction between radii keeps the original
coefficients.

\begin{lemma}\label{lem:joint}
A series with normalized coefficients $a_\nu$ belongs to
$I_r$ if and only if $s_j(a_\nu)$ decreases of type $I$
in $j+|\nu|$. Any finite list in $I_r$ has a single constant
orthonormal basis in which the normalized entries decrease
of type $I$ in $i+j+|\nu|$. This entry condition also implies
membership. The list admits common constant positive injective
divisors $g,h\in I$ on the two sides, with factorizations
$g^2 b, b'h^2$ for $b,b'\in B_r$.
\end{lemma}
\begin{proof}
For a product through a constant in $I$, cut that operator
at rank $n$ and the series factors at order $n$. The sum of
norms of normalized error coefficients satisfies the bound
in $1+n$, by summability and the operator-norm bound on the
singular tail. Each retained coefficient has rank bounded
by a polynomial in $n$, and they vanish past order $2n$.
The same holds for finite sums of products. Approximation
numbers on Hilbert spaces equal singular values. Choose $n$
of order $(j+|\nu|)^\eta$ with $\eta>0$ sufficiently small
that the rank polynomial plus $2n$ is $<j+|\nu|$ for large
indices. This gives the claimed singular bound.

Interleave the left and right singular vectors of the list
in order of $j+|\nu|$, with a reference basis. Gram--Schmidt,
omitting dependencies, puts all pairs of weight $\le n$ in
the first $C(1+n)^{d+1}$ positions. The remaining operator
norms have the prescribed decay in $1+n$ uniformly in
$\nu$. Hence the entries decrease in the matrix indices.
Use also the bound with $j=1$ for the Taylor index. Combining
these bounds gives the joint assertion. Conversely a joint
entry bound gives the singular estimate by square truncation
and summing the absolute entries of the error.

For $G$ a diagonal with entries $e^{-i^\delta}$ for a
sufficiently small $\delta>0$ divides the rows or columns
twice leaving the same type of bound. For $J$ use the
following elementary choice, also for later use. For countably
many rapid families with a distinguished index $i$, choose
thresholds $n_m\uparrow\infty$ so that on $i\ge n_m$ the first
$m$ families are bounded by $v^{-4m}$, where $v$ is the total
weight including $i$. Set $d_i=i^{-m}$ on $[n_m,n_{m+1})$
and use $1$ on the initial segment. This positive rapid
sequence divides each family twice with rapidly decreasing
quotient. The finitely many excluded rows for any one
family cause no problem. In either case the resulting
diagonal belongs to $I$ and the quotients are in $B_r$
by summing the remaining entries. This proves both
factorization and the converse ideal inclusion.
\end{proof}

\subsection{From charts to rings of germs}
Use $B(U)$ and $I(U)$ of the introduction. Treat $I(-)$ as
a presheaf. A section of its sheafification can have different
exponents on different open sets in the $G$ case.

\begin{proposition}\label{prop:flat}
For $(A,L)=(B_r,I_r),(B(U),I(U)),(B(S),I(S))$, with $S$
compact and $U$ in bounded complex dimension, we have
\begin{equation}\label{eq:idealflat}
  A\otL_B I\simeq L\simeq I\otL_B A,\qquad
  L^2=L,\qquad(A/L)\otL_A(A/L)\simeq A/L.
\end{equation}
The same assertions hold for rings of sections of the
inverse image of $B(-)$ on relatively open parts of compact
sets, with their ideals generated by $I$. Each $L$ is
H-unital. For a closed coordinate polydisc of radius $a$
or a point germ with $a=0$,
\begin{equation}\label{eq:germcolim}
          (B(S),I(S))=\colim_{r\downarrow a}(B_r,I_r).
\end{equation}
\end{proposition}
\begin{proof}
We justify the common divisors on open sets. For a finite
list of expressions through constants consider every left
factor $b(z)g$, $g\in I$. Use a countable polydisc cover
with twice each radius still in a domain of definition.
For the $k$th chart the normalized Taylor coefficients satisfy
\[
         s_j(a_{k,\nu})\le C_k\,2^{-|\nu|}\,s_j(g).
\]
For sections defined locally along compact sets choose
representatives on such a countable cover. Interleave the
singular vectors as above, now with weight $k+j+|\nu|$.
The count is still polynomial. For $G$ there is a uniform
positive exponent over this finite list of constants.
The factor $e^{c k^\epsilon}$ needed to include $k$ in the
weight can be absorbed in each chart constant. Hence the
entry estimates in the new basis have uniform exponent
and rate, with a varying prefactor. For $J$ each chart
has rapid bounds in this same basis. The diagonal choices
of Lemma~\ref{lem:joint}, with the countable version for
$J$, give a constant positive injective left divisor
dividing twice. Local quotients glue by cancellation.
Multiply by the right factors and sum. Taking adjoints of
coefficients gives the right divisor, using density of the
range for cancellation. No adjoint of a holomorphic
function is used as a holomorphic function.

For \eqref{eq:germcolim} apply Cauchy estimates to the finite
number of factors through constants, and absolute convergence
in the reverse direction. Arbitrary positive polyradii are
handled by rescaling. Compact subsets in general use filtered
colimits of neighborhoods. All these rings are functorial
for holomorphic pullbacks in the neighborhood interpretation.

In each case $L$ is the filtered union of $gA$ over positive
injective $g\in I$ and likewise of $Ah$. Each such module
is free on its indicated side. The corresponding unions
in $B$ extend to these very diagrams by cancellation. This
gives the tensor formulas and flatness on both sides.
The square factorization gives idempotence. Now use
$[L\to A]$ as a flat resolution to deduce the last assertion
of \eqref{eq:idealflat}.

For H-unitality a cycle
in the reduced bar complex has finitely many first factors. Write
these simultaneously as $g c_j$ with $c_j\in L$ by the square
factorization. After replacement of $g c_j$ by $c_j$ the chain is
still a cycle, since left multiplication by $g$ on the first
factor commutes with the bar boundary and is injective. Inserting
$g$ at the front gives the required boundary.
\end{proof}

\subsection{Excision including the comparison map}\label{sec:excision-map}
Here is why these algebraic statements apply to the entire
trace diagram. For $k=\Q$ or $\C$ and $U=k\oplus L$ the square
\[
 \begin{tikzcd}
 U\ar[r]\ar[d] & A\ar[d]\\
 k\ar[r] & A/L
 \end{tikzcd}
\]
is a pullback of ring spectra. On underlying spectra this uses
surjectivity on the right. Moreover
$k\otL_U A\simeq A/L$. For nonempty domains the same square
factorizations give $L=\bigcup_h U h$ as a filtered union of
free left $U$-modules. For a common larger generator one can
take the positive injective common divisor of the constant
generators, with quotients in $I$ by square factorization.
Extending this union on the left gives the union of $A h$,
since $h$ has dense range and hence right multiplication by
$h$ is injective. This proves $A\otL_U L\simeq L$.
Using the left divisors in the right-module argument gives
$L\otL_U A\simeq L$. The desired assertion follows by
tensoring $L\to U\to k$ with $A$. The empty domain is immediate.

By \cite[Corollary 1.4]{LT} the square is therefore cartesian
for any localizing invariant. Apply this to the transformation
from trivial-action $K$ to rationalized $\TT$ with circle
action, computed objectwise in the arrow category. This gives
excision compatibly with pullback, with the trace homotopy and
with the change from one unitization to the other. It also
works for any unital ambient $k$-algebra in which the same $L$
is an ideal. Indeed the augmentation $U\to k$ itself satisfies
$k\otL_U k\simeq k$ by the same free unions and $L^2=L$,
so use \cite[Lemma 2.14]{LT}. Compare the H-unital formulation
in \cite[\S8.1 and Remark 8.2.2]{CT}.

For $k=\Q$ one can see the underlying Hochschild complex
directly. In normalized chains for $(U,k)$ the terms with
first entry in $L$ form the subcomplex
$L\otimes_\Q L^{\otimes_\Q n}$. The quotient is the reduced
bar complex of $L$ up to the differential sign, with zero
term in degree zero. Indeed its terms have first entry $1$,
and both end faces disappear in the quotient. It is acyclic
by the insertion argument. Thus the inclusion of the nonunital
complex computes the relative groups. We use this only for
the underlying differential. The mixed complex map will
be defined on all relative chains. For the rational
rings here $\TT$ is rational Hochschild homology by the cyclic
bar formula, including its action, since rationalization of
spectra is smashing.
\section{The Hilbert coefficient categories}\label{sec:model}
For a discrete ring $A$ use $D(A)$ for the presentable stable
category of unbounded complexes of right modules. Write
$\otimes_{\rm H}$ for the tensor induced on $D(B)$ by Hilbert
tensor product. Indeed $P_V=B(H,V)$ identifies separable
Hilbert spaces and bounded operators with finitely generated
projective right $B$-modules. Finite sums and summands of $H$
exhaust the former category, since a bounded idempotent has
closed image. Extend the additive tensor on projectives to
bounded complexes by totalization and then by colimits.
Its unit is $P_\C$. For a fixed unitary $H\widehat\otimes_2 H
\simeq H$ it is external tensor over $\C$ followed by
extension of scalars along $B\otimes_\C B\to B$. We use the
intrinsic description for the coherence maps.

\begin{proposition}\label{prop:model}
The full subcategory $\dcat=\ker(D(B)\to D(B/I))$ is
dualizable and closed under this tensor with the same unit.
It is generated under stable colimits by telescopes of $B$
along left multiplications by injective elements of $I$.
Its continuous $K$-theory and continuous $\TT$ are the
relative invariants of $(B,I)$.
\end{proposition}
\begin{proof}
By \eqref{eq:idealflat} restriction of scalars from $B/I$
is fully faithful. The colocalization onto the kernel is
$M\mapsto M\otL_B I$ so the kernel is $\Loc(I)$. It
is a retract of $D(B)$, hence dualizable. The inclusion
and the quotient are strongly continuous. The continuous
invariants therefore have the stated values by localization
\cite[Propositions 8.6--8.7 and Theorem 8.10]{E}.

Order the injective $f\in I$ by $f\prec g$ if $f=gh$ with $h\in I$,
adjoining equality. In a strict comparison $h$ is injective. A strict
cycle is impossible since a product of compact operators cannot equal
the identity on $H$. The common upper bound in Proposition~\ref{prop:flat} makes this
poset directed, and the colimit of $fB$ is $I$. Its poset of infinite
strictly increasing sequences ordered pointwise is filtered by recursive
common upper bounds. Evaluation from the product of the latter poset
with $\N$ to the original one is cofinal, since each undercategory is
filtered and nonempty. Thus $I$ is a filtered colimit of telescopes of
copies of $B$ along left multiplication by injective operators in $I$.
Each telescope belongs to the kernel by reduction modulo $I$.

The unit $P_\C$ is the rank-one summand $eB$ for a rank-one
projection $e\in I$, so it belongs to the kernel. It remains
compact since the inclusion preserves colimits. On two
generating telescopes take the diagonal sequence. Its
transitions are injective tensor products in $I$ by the
singular estimates of Section~\ref{sec:factors}. Thus
$\dcat$ is closed under the tensor product.
\end{proof}

\begin{lemma}\label{lem:directrigid}
With this tensor $\dcat$ is rigid.
\end{lemma}
\begin{proof}
Apply colocalization $-\otL_B I$ to each generating telescope.
It fixes the colimit, so inside $\dcat$ this presents
the generator by copies of the object $I$ with the same left
multiplications. We show each multiplication by $a\in I$ is
categorically trace-class. Write
$a h=\sum_n s_n e_n^*(h)f_n$ in singular coordinates. Fix an
orthonormal basis $b_n$ in an auxiliary copy of $H$ and use the
vector and functional
\[
 v=\sum_n s_n^{1/2} f_n\otimes b_n,\qquad
 \ell(b\otimes h)=\sum_n s_n^{1/2} b_n^*(b)e_n^*(h).
\]
Both are Hilbert tensors or their duals since $\sum s_n<\infty$.
The map of the unit given by $v$ factors through
$I\otimes_{\rm H}I$. Indeed use the vector
$\sum s_n^{1/6} b_n\otimes b_n$ and the two operators taking
$b_n$ to $s_n^{1/6} f_n$ and $s_n^{1/6} b_n$ respectively.
Both operators give maps $P_H\to I$ by left multiplication.
Restrict $\ell$ along $I\otimes_{\rm H}I\to
P_H\otimes_{\rm H}P_H$. Inserting $v$ and contracting by
$\ell$ gives left multiplication by $a$ on $I$. This equality
can be checked after $I\hookrightarrow P_H$ since both are
degree-zero modules, and there it is the singular expansion.
By adjunction this is the required factorization through the
predual in \cite[Definition 1.5]{EL}. Symmetry gives both sides.
The telescope criterion \cite[Proposition 1.6]{EL} proves rigidity.
\end{proof}

\subsection{The holomorphic algebra at a germ}
We distinguish the ordinary scalar holomorphic functions
$\mathcal O^{\rm sc}$ from the algebra $\mathcal O$ in the
Hilbert category. For a germ at $0\in\C^d$ let
\[
 E_r=\left\{(c_\nu)_{\nu\in M}:
         \sum_\nu |c_\nu|^2 r^{2|\nu|}<\infty\right\},\qquad
 \mathcal O_0=\colim_{r\downarrow0}P_{E_r}.
\]
For a closed polydisc $K$ of radius $a$ use $r\downarrow a$
instead, obtaining $\mathcal O(K)$. The maps for $r'<r$ are
injective and of both types, with singular values $(r'/r)^{|\nu|}$
including multiplicities. Use a countable cofinal sequence. Series
multiplication extends to bounded maps
$E_r\widehat\otimes_2 E_s\to E_t$ for $t<\min(r,s)$, since the sum
of the squares of the image norms of the normalized monomial basis is
\[
 \sum_{\mu,\nu}(t/r)^{2|\mu|}(t/s)^{2|\nu|}<\infty.
\]
These maps and the constants define the commutative algebra structure.

For any separable Hilbert space $V$ there is an identification
\begin{equation}\label{eq:operatorseries}
 \colim_{r\downarrow a} B(H,E_r\widehat\otimes_2 V)
       \ \simeq\ \operatorname{Hol}(K;B(H,V)).
\end{equation}
At $a=0$ the right side means germs. A bounded operator into the
Hilbert series space has coefficient operator norms bounded by
$C r^{-|\nu|}$, hence gives a norm-holomorphic function on smaller
polydiscs. Conversely Cauchy estimates at a larger radius give
square summability of the weighted coefficient operator norms at a
smaller radius, sufficient to define the bounded operator. The two
constructions are inverse after shrinking. The usual Banach spaces of
functions continuous on a closed polydisc and holomorphic inside
and the $E_r$ map into one another upon shrinking, with identity
composites on further restriction. In particular the multiplication
is ordinary multiplication of functions. Holomorphic substitutions
give compatible maps by the same estimates on nested polydiscs.

\begin{proposition}\label{prop:germcat}
Let $S$ be a point germ or a closed coordinate polydisc with germs
of functions on its neighborhoods. There are natural equivalences
\begin{align*}
 \operatorname{Mod}_{\mathcal O(S)}(\dcat)
    &\simeq\ker\bigl(D(B(S))\to D(B(S)/I(S))\bigr),\\
 \Kc\bigl(\operatorname{Mod}_{\mathcal O(S)}(\dcat)\bigr)
    &\simeq K(B(S),I(S)).
\end{align*}
The corresponding statement holds for continuous $\mathrm{THH}$
with its circle action.
\end{proposition}
\begin{proof}
Work in $D(B)$ first. The free $\mathcal O(S)$-module on $P_H$
is a compact generator because forgetting preserves colimits and
detects zero. Its endomorphism spectrum is the value of
$\mathcal O(S)\otimes_{\rm H}P_H$ at the free generator, so is
discrete and is $B(S)$ by \eqref{eq:operatorseries} with $V=H$.
Multiplication is composition of operators evaluated at the same
point. Indeed composition of the free-module endomorphisms tensors
with the identity on a series space and then multiplies the two series
variables. On coefficients it gives
$(a b)_\nu=\sum_{\mu+\lambda=\nu}a_\mu b_\lambda$.
The free generator thus identifies the ambient module category
with $D(B(S))$, with underlying $B$-module obtained by restriction
along constants. Extension of scalars carries the generator to the
generator and acts on its endomorphisms by pullback of holomorphic
operators.

Since $\dcat$ is a full tensor subcategory containing
$\mathcal O(S)$, the subcategory in question consists of modules
whose underlying $B$-module $W$ satisfies $W\otL_B I\simeq W$
via multiplication. By \eqref{eq:idealflat} this is equivalent to
$W\otL_{B(S)}(B(S)/I(S))=0$. The quotient is a homological
epimorphism. The kernel inclusion has colimit-preserving right
adjoint given by tensoring with $I(S)$, and the quotient functor
has colimit-preserving fully faithful right adjoint given by
restriction. The kernel is a retract and hence dualizable.
Localization gives both assertions about invariants. In particular
the continuous circle-equivariant trace is the map on relative
terms. Apply \cite[Theorem 8.10]{E} to the transformation from
trivial-action $K$ to rationalized $\mathrm{THH}$ before taking
homotopy fixed points. On the two ambient rings the usual
transformation applies, and naturality for the localization sequence
gives its map on fibers.
\end{proof}

The same comparison holds with $S$ replaced by any diagram of
such germs and holomorphic maps. On kernels, extension of scalars
has an underlying description by the ambient extension. Its right
adjoint is restriction, which preserves the kernel condition by
the test on the underlying $B$-module. This gives strong continuity.
The rank-one corner sends $\mathcal O^{\rm sc}(S)$ to
$I(S)$ by $f\mapsto fe$ with $e$ a fixed rank-one projection.
It realizes the free rank-one $\mathcal O(S)$-module, by the
projective summand $P_\C$ of $P_H$.

\begin{lemma}[A graph]\label{lem:graphalg}
Let $S$ be a closed polydisc, $D$ a closed disc with coordinate
$w$, and $h$ a holomorphic function near $S$ with image on $S$
in the interior of $D$. For $i:S\to D\times S$ its graph, put
$A=\mathcal O(D\times S)$, $A'=\mathcal O(S)$. Then
\[
        A\xrightarrow{\,w-h\,}A\xrightarrow{i^*}A'
\]
is a cofiber sequence of $A$-bimodules.
\end{lemma}
\begin{proof}
Evaluation on the graph is a bimodule map with the two
actions on $A'$ given by evaluation. The composite is zero
by the scalar action and substitution. More precisely,
in modules over $A\otimes_{\rm H}A$ the two copies of $A$
act on $A$ through multiplication. Multiplication by $w-h$
comes by restriction of scalars from the map of free
$A$-modules. A nullhomotopy after evaluation is thus
provided by the zero element of $A'$. The cofiber can
be checked after forgetting to $D(B)$. By
\eqref{eq:operatorseries} with $V=\C$ it is the usual
division with $H^\vee=B(H,\C)$ coefficients. Indeed
evaluation is split by constants in $w$, the divisor is
injective, and
\[
 \frac{f(w,z)-f(h(z),z)}{w-h(z)}
       =\int_0^1 \partial_w f(h(z)+t(w-h(z)),z)\,dt
\]
is holomorphic on a common smaller neighborhood still
containing $D\times S$. This also identifies the zero
restriction of the cofiber at the boundary of $D$.
\end{proof}

\section{Module sheaves and compact supports}\label{sec:global}

We now compare the sheaf calculation with a global category. Define
\begin{equation}\label{eq:globalcat}
 \rcat(X)=
 \operatorname{Mod}_{\mathcal O_X}
                 \bigl(\operatorname{Shv}(X;\dcat)\bigr).
\end{equation}
Here $\mathcal O_X$ is the Hilbert sheaf of holomorphic functions
specified below. We use the ordinary topology and all sheaves of
modules in \eqref{eq:globalcat}. On manifolds of unbounded dimension, the assembly
is componentwise, with compact support meeting only finitely
many components.

\begin{theorem}\label{thm:support}
The category $\rcat(X)$ is dualizable and
\begin{equation}\label{eq:support}
 \Kc(\rcat(X))\simeq R\Gamma_c(X;\ksh),\qquad
 \mathrm{THH}^{\rm cont}(\rcat(X))
                         \simeq R\Gamma_c(X;\tsh).
\end{equation}
For compact $X$ these are the ordinary derived sections. The comparison
commutes with the trace before taking circle fixed points.
\end{theorem}

\subsection{Sheaves of Hilbert modules}
The inclusion $i:\dcat\to D(B)$ has a colimit-preserving
right adjoint $\Gamma_I$ with $i\Gamma_I(W)=W\otL_B I$.
Passing to sheaves gives a fully faithful functor with essential
image the sheaves with stalks in $\dcat$. Here is a direct
justification. Applying $i$ to sections and sheafifying is left
adjoint to sectionwise $\Gamma_I$, which preserves limits.
Both functors commute with taking stalks since the coefficient
functors preserve colimits. For the unit, apply
$\Gamma_I$ to the sheafification map of $iF$. The continuous
functor $\Gamma_I$ preserves limits as well, and thus commutes
with sheafification, which is formed by colimits and limits over
covering sieves. The result is sheafification of
$\Gamma_I i F=F$. In the ambient category the usual stalk test
applies to sheaves of $B$-modules. The inclusion is symmetric
monoidal with the sheaf tensor, by its construction and the tensor
comparison in Section~\ref{sec:model}.

The ambient category can equally be written as right
$\underline B$-modules in sheaves of spectra. Indeed a sheaf with
values in $D(B)$ has an underlying sheaf of spectra, and the
constant ring action is just the $B$-action on that diagram.
We regard an ordinary sheaf of modules as a heart object.
Define $\mathcal O_X$ in this ambient category by the ordinary
sheaf
\[
 U\longmapsto \operatorname{Hol}(U;H^\vee),\qquad H^\vee=B(H,\C),
\]
with the right action by precomposition. Its stalks are precisely
the $\mathcal O_x$ of Section~\ref{sec:model}, by
\eqref{eq:operatorseries} for $V=\C$, so it lies in the coefficient
subcategory. Its algebra structure is pointwise multiplication
using the Hilbert tensor. More explicitly, on degree-zero sections
the multiplication sends $f,g$ and a bounded
$T:H\to H\widehat\otimes_2 H$ to
$z\mapsto(f(z)\otimes g(z))T$. This is the balanced formula
for the product on free $B$-modules, extended by right exactness
and sheafified. It agrees with series multiplication on stalks.
The tensor on connective objects is connective, by resolving
by free modules. Maps to the heart from such objects are discrete
and factor through degree zero. Thus the unit, symmetry and
associativity identities on the displayed formula give the
commutative algebra structure. Applying the rank-one idempotent
recovers the ordinary scalar sheaf $\mathcal O_X^{\rm sc}$.

\subsection{The algebra of the free-module monad}
Write $\mathscr B$ and $\mathscr I$ for $B(-)$ and
the sheafification of $I(-)$, and $\mathscr Q=\mathscr B/\mathscr I$ for the
\emph{sheaf} quotient. We claim that
\begin{equation}\label{eq:ew}
 \operatorname{Mod}_{\mathcal O_X}(\operatorname{Shv}(X;D(B)))
        \simeq \operatorname{Mod}_{\mathscr B}(\operatorname{Shv}(X;\mathrm{Sp})).
\end{equation}
Use right modules on the right. The free-module monad on
$\underline B$-modules is $\mathcal O_X\otimes_{\rm H}-$.
It is colimit preserving and linear over sheaves of spectra, so
is tensor over $\underline B$ with the bimodule
$R=\mathcal O_X\otimes_{\rm H}\underline{P_H}$. For a direct
proof, this formula is tautological on free modules
$W\otimes\underline B$ for sheaves of spectra $W$. It is natural
on maps of free modules by the action of $\underline B$ on the
generator. Resolve a general module by its free bar resolution.
Realization gives the formula, and the two applications of the
monad and its unit identify the multiplication and unit on $R$.

The sheaf $R$ is in degree zero by \eqref{eq:operatorseries} with
$V=H$. The pointwise map to $\mathscr B$ is given on elementary
sections by taking the tensor of a functional and a bounded operator
and precomposing with $T$ as above. On stalks it is the isomorphism
\eqref{eq:operatorseries}. On multiplication it gives composition,
by the coefficient formula of Proposition~\ref{prop:germcat}.
This identifies the monad with extension followed by restriction
along $\underline B\to\mathscr B$, proving \eqref{eq:ew}.
In particular this use of a free generator is local over sheaves
of spectra. It requires no global compact generator on $X$.

By \eqref{eq:idealflat} on stalks,
$\mathscr B\otL_{\underline B}\underline I\simeq\mathscr I$ and
$\mathscr Q\otL_{\mathscr B}\mathscr Q\simeq\mathscr Q$.
The former equivalence respects the left $\mathscr B$-action and
the right $\underline B$-action. Thus a $\mathscr B$-module has
underlying sheaf in the coefficient subcategory precisely when extension
to $\mathscr Q$ is zero. This gives a localization sequence
\begin{equation}\label{eq:sheafker}
 \rcat(X)\longrightarrow
 \operatorname{Mod}_{\mathscr B}(\operatorname{Shv}(X;\mathrm{Sp}))
 \longrightarrow
 \operatorname{Mod}_{\mathscr Q}(\operatorname{Shv}(X;\mathrm{Sp})).
\end{equation}
Restriction of scalars on the right is fully faithful. The inclusion
on the left has colimit-preserving right adjoint given by tensor
with $\mathscr I$. Both arrows are strongly continuous.

\subsection{The sheaf obtained from the categories on compact sets}
Work first in bounded dimension. For compact $L\subset X$ write
$\rcat(L)$ for \eqref{eq:globalcat} on $L$ with the inverse
image of $\mathcal O_X$. In particular at a point of $L$
all transverse germ variables are retained. Use the same
inverse image convention for the two sheaves of rings in
\eqref{eq:sheafker}. That sequence remains a localization
sequence on $L$, by the same stalkwise proof. We record which
part of the sheaf theorem for localizing invariants is needed.

\begin{proposition}\label{prop:compactdescent}
For a finitary localizing invariant $E$ the assignment
\[
              L\longmapsto E^{\rm cont}(\rcat(L))
\]
is a $\mathcal K$-sheaf on the compact subsets of $X$. Write
$\mathcal F_E$ for its associated sheaf on opens. Then
\[
              E^{\rm cont}(\rcat(X))
                   \simeq R\Gamma_c(X;\mathcal F_E).
\]
The constructions are natural in $E$.
\end{proposition}
\begin{proof}
Use the two presheaves of unital rings
\[
 R_0(U)=B(U),\qquad R_1(U)=B(U)/I(U).
\]
For $a=0,1$ the categories $D(R_a(U))$ are compactly generated,
and the transitions are extension of scalars with continuous
right adjoints. We need their systems on closed subsets as well.
For $L$ compact and $V\subset L$ relatively open, the category
given by \cite[\S10.2, before Definition 10.4]{E} is
\[
          D\left(\colim_{U\supset V} R_a(U)\right).
\]
Indeed the condition that $V$ be closed in $U$ is cofinal by
intersecting with a fixed open meeting $L$ in $V$. Directed
colimits of such module categories along extensions are modules
over the colimit ring. One proof uses the limit of the right
adjoints. It consists of modules on one spectrum with compatible
actions of the rings, equivalently an action of the colimit.
For this continuous colimit with compact-preserving transitions
one can also take the Ind-category of the colimit of perfect
modules, with idempotents split.

For either system, on $X$ or on $L$, the category of sheaves
in the sense of \cite[\S10.2]{E} is the category of module
sheaves over the sheafified ring. At the presheaf level the
action is sectionwise. Descent is imposed after restriction
of scalars, hence on underlying spectra. For such a sheaf
the action extends uniquely to the sheafified ring, by
monoidal sheafification. The rings obtained on $L$ are
precisely $\mathscr B|_L,\mathscr Q|_L$, by the neighborhood
description of inverse image. This also explains the use
of the presheaf quotient. In general a quotient of sections
need not give all sections of the quotient sheaf.

Now \cite[Propositions 10.11 and 10.12]{E} give dualizability,
the $\mathcal K$-sheaf assertion and the compact-support
formula for the two ambient systems. On closed subsets the
transition is inverse image with the restricted ring. On
varying the ring, extension of scalars is strongly continuous
and commutes with these inverse images. To see explicitly
the naturality for compact supports, use \cite[(10.17)]{E}.
For relatively compact open $V$ the value is the fiber
between the values on $\overline V$ and its boundary, by
the localization sequence for the open complement. The
first functor there is extension by zero. It commutes with
change of rings since the comparison is the identity on
$V$ and both sides are zero off $V$ on stalks. These
comparisons commute with enlarging $V$ and hence with
the colimit over such $V$.

The kernel in \eqref{eq:sheafker}, on $X$ or $L$, is
dualizable as a retract. On compact inclusions the sequences
commute with restriction. In particular the restriction
on kernels has continuous right adjoint obtained from
closed direct image followed by the indicated colocalization.
Taking fibers of the two ambient formulas now proves the
proposition, since finite excision and filtered continuity
are preserved under fibers and $R\Gamma_c$ is exact.
\end{proof}

If dimensions are unbounded, take the disjoint union by
dimension. Both the sheaf category and its module category
are products over these open and closed pieces. This product
is also the sum in presentable stable categories with
colimit-preserving functors, since an object is the coproduct
of its components extended by zero. The same holds in
dualizable categories with strongly continuous functors.
Indeed the right adjoint to a functor out of this sum has
the component right adjoints as its coordinates, and colimits
in the product are componentwise. Finitary localizing invariants
thus give the sum over dimensions, by taking the filtered
colimit of finite subsums. This is exactly the compact-support
formula, as a compact set meets only finitely many pieces.

For $E=K,\TT$ it remains to prove that the resulting sheaves
$\mathcal F_E$ are $\ksh,\tsh$ by the specified natural
map. We do so on coordinate compacta in
Section~\ref{sec:compact}. This will finish
Theorem~\ref{thm:support}.
The construction commutes with the trace transformation before
taking fixed points. For compact $X$, ordinary sections commute
with homotopy fixed points, so the comparison really uses the
continuous trace of $\rcat(X)$ on the top arrow. On a
noncompact manifold the supported comparison is obtained by
applying $R\Gamma_c$ to the square defining \eqref{eq:reg}. This statement
requires no exchange of compact supports with infinite limits.
\section{Functions on compact sets and the diagonal}\label{sec:compact}
We check the description by algebras on compact subsets. This also
gives a direct argument for generation in the projective case.
For a compact subset $L$ of a manifold $X$, restrict the structure
sheaf to $L$ by inverse image and define
\[
 \rcat(L)=\operatorname{Mod}_{\mathcal O_X|_L}
                 (\operatorname{Shv}(L;\dcat)),\qquad
 R_L=R\Gamma(L;\mathcal O_X|_L)\in\operatorname{CAlg}(\dcat).
\]
Thus the functions along $L$ are germs and the section algebra
is allowed to be derived.

For clarity, restriction of a $\mathcal K$-sheaf to the
compact subsets of $L$ implements inverse image. Its
continuity can be checked by two successive filtered
colimits. For $H\subset L$ compact, first range over compact
neighborhoods $J$ of $H$ in $L$ and, for each $J$, over
compact neighborhoods $K$ of $J$ in $X$. Computing the
inner colimit gives the value on $J$ by ambient continuity.
In the combined colimit the projection to $K$ is cofinal
among ambient compact neighborhoods of $H$. Indeed inside
any such neighborhood one can choose a smaller one $K$,
then take $J$ to be the intersection with $L$ of a further
shrink inside $K$. Pairs admit common refinements by the
same construction inside intersections. This proves the
required continuity on $L$. The right adjoint takes a compact set $K$ to the value
on $K\cap L$, by right Kan extension. This preserves
the compact sheaf conditions and corresponds to direct
image on opens, since the compact subsets of $U\cap L$
are already compact subsets of $U$. This proves the
claim by adjunction. In particular $R_L$ can also be
computed by taking a colimit over open neighborhoods.

We recall two facts about compact sections used below. For any
presentable stable coefficient category $\mathcal V$, sections
on a compact Hausdorff space commute with colimits. Moreover if
$F:\mathcal V\to\mathcal W$ preserves colimits, applying $F$ and
sheafifying commutes with taking these sections. In the description
by compact subsets \cite[Theorem 7.3.4.9]{HTT}, the conditions are
finite excision, zero on the empty set and continuity under shrinking
neighborhoods. All are preserved by colimits and by $F$ since it
is exact. For precision let $G$ be right adjoint to $F$ and
let $A,D$ be sheaves in the two coefficient categories, extended
to the union of the open and compact subsets. Use subscripts
$K,U$ for restriction to those two subposets. We have
\[
 \mathrm{Map}(F A_K,D_K)
 \simeq\mathrm{Map}(A_K,G D_K)
 \simeq\mathrm{Map}(A,G D)
 \simeq\mathrm{Map}(A_U,G D_U).
\]
The middle equivalence uses that $G D$ is right Kan extended
from compact sets, since $G$ preserves limits. The last uses
that $A$ is left Kan extended from opens. Thus the functor
on compact descriptions is the one given by $F$ and
sheafification on opens. This gives in particular $\dcat$-linearity
of compact sections.

Write $\mathcal O_L=\mathcal O_X|_L$. On $L\times L$ the natural map
\[
 \mathcal O_L\boxtimes\mathcal O_L
             \longrightarrow\mathcal O_{X\times X}|_{L\times L}
\]
is an equivalence by taking Hilbert series at each pair of points,
since the Hilbert tensor has the product monomial basis. Here
$\boxtimes$ denotes the external product of sheaves in $\dcat$.
For an $\mathcal O_L$-module $M$ define the exact functor on kernels
\begin{equation}\label{eq:kernelfun}
 \Phi_M(Q)=(p_2)_*
 \bigl(p_1^*M\otimes_{\mathcal O_{L\times L}} Q\bigr)
\end{equation}
where $p_i$ are the projections and pullback includes extension
of scalars. Denote the diagonal by $\Delta$. We have
\begin{align}
 \Phi_M(\Delta_*\mathcal O_L)&\simeq M,\label{eq:identitykernel}\\
 \Phi_M(E\boxtimes F)&\simeq
     R\Gamma(L;M\otimes_{\mathcal O_L} E)\otimes_{\rm H} F .
                                                     \label{eq:rankkernel}
\end{align}
In the second formula the object of $\dcat$ acts as a constant sheaf.
For the first, the tensor inside \eqref{eq:kernelfun} maps to
$\Delta_*M$ and is equivalent on stalks. For the second, the
tensor inside is $(M\otimes_{\mathcal O_L}E)\boxtimes F$, by
associativity of tensor product over the two factors. Compute
the pushforward at $y$ by sections on $L\times\{y\}$. Indeed
$L\times U$ for $U$ a neighborhood of $y$ are cofinal among
neighborhoods of the fiber by compactness. The result follows
from linearity of compact sections. More precisely, the projection
map from the right side of \eqref{eq:rankkernel} to the left
is induced by evaluation of sections on the first factor, and
this calculation tests it on all stalks.

\begin{theorem}[Compact subsets of coordinate space]\label{thm:affine}
For every compact $L\subset\C^d$, extension of scalars induces
\begin{equation}\label{eq:affine}
 \operatorname{Mod}_{R_L}(\dcat)\ \simeq\ \rcat(L).
\end{equation}
For a closed polydisc, $R_L$ is the algebra
$\mathcal O(L)$ of Section~\ref{sec:model}.
\end{theorem}
\begin{proof}
Extension of scalars sends an $R_L$-module to the corresponding
constant sheaf tensored over $R_L$ with $\mathcal O_L$. Its right
adjoint is sections with their $R_L$-action. This adjoint is
colimit preserving and $\dcat$-linear by the compact section facts.
The unit is an equivalence on the free modules $R_L\otimes_{\rm H}V$
for all $V\in\dcat$, and hence on all modules by the free bar
resolution. Thus extension is fully faithful.

The Koszul complex on $z_i-w_i$ is a finite free resolution of
$\Delta_*\mathcal O_L$ over $\mathcal O_{L\times L}$. Off the
diagonal some difference is a unit. At a diagonal point use the
division of Lemma~\ref{lem:graphalg} on germs, one difference
at a time, or change to the coordinates $z_i-w_i,w_i$ and
use the Taylor expansion. Apply $\Phi_M$.
By \eqref{eq:identitykernel} and \eqref{eq:rankkernel} every
$M$ belongs to the stable subcategory generated by
$\mathcal O_L\otimes_{\rm H}V$ with $V\in\dcat$. These objects are
in the essential image. This proves \eqref{eq:affine}. The functor
is natural under pullback by its definition.

For the final identification, compute compact sections after the
inclusion in $D(B)$. They are derived sections of the sheaf of
$H^\vee$-valued holomorphic functions along $L$. These have no
higher cohomology for a closed polydisc. Here are details for
Banach coefficients. Resolve by smooth vector-valued $(0,q)$-forms.
The usual local Dolbeault lemma follows by integrating the
one-variable Cauchy--Green operator in one coordinate at a time,
using a cutoff equal to one on a smaller disc. The integrable
kernel gives Bochner integrals, and the identities can be checked
after every continuous linear functional. Differentiation in the
other variables commutes with the operator. For a closed form on a
larger polydisc, first eliminate the terms containing $d\bar z_1$
by subtracting the $\bar\partial$ of the primitive in this variable.
Closedness makes the remaining coefficients holomorphic in $z_1$,
which the subsequent steps preserve. Iterate with a small loss of
radius in each variable, keeping the prescribed closed polydisc.
The smooth resolution is fine by scalar partitions of unity. This
proves the vanishing after taking germs along $L$. In degree zero
\eqref{eq:operatorseries} identifies the sections with the claimed
Hilbert telescope, compatibly with the pointwise multiplication.
\end{proof}

\subsection{Products, pullbacks and tensor operations}
For the products $S$ of Section~\ref{sec:input}, the algebra
$R_S$ is calculated by a Hilbert series telescope also with
circle factors. Normalize circles to radius one by changing
coordinates. Take concentric annuli there and larger open
discs at the other factors. These products form cofinal
neighborhoods. For annuli the preceding Dolbeault proof uses
a cutoff supported between the two boundary circles, equal
to one on a smaller closed annulus, and the same Cauchy--Green
operator. Thus there is no higher cohomology.

Use Hilbert spaces of Laurent--Taylor series. In an annular
variable with radii $\rho_-<1<\rho_+$ use the weights
$\rho_+^n$ for $n\ge0$ and $\rho_-^n$ for $n<0$. In a disc variable
use the outer weights for $n\ge0$, after translation of its center.
Use product weights. Restriction to strictly smaller domains has
diagonal entries bounded by $e^{-c\sum|n_i|}$ in normalized bases,
so the Hilbert telescope belongs to both $\mathcal D_G$ and $\Dmod$. Cauchy's
integrals on the inner and outer circles give exponentially
decreasing normalized coefficients after shrinking. Conversely
square summability gives absolute convergence after shrinking by
Cauchy--Schwarz. The proof of Proposition~\ref{prop:germcat} now applies with
these Laurent series. In particular
\begin{equation}\label{eq:compactprod}
         \Kc(\rcat(S))\simeq K(B(S),I(S)),\qquad
         \cT(\rcat(S))\simeq\TT(B(S),I(S)).
\end{equation}
The coefficients of a product in a Laurent variable use
absolutely convergent convolution after shrinking. The
endomorphism ring of the same free generator is $B(S)$,
and \eqref{eq:idealflat} gives the kernel for $I(S)$.
We relate this calculation to the sheaves in \ref{it:local} below.

For a holomorphic map of compact germs $L\to L'$ the pullback
takes inverse image followed by extension along the map
of structure algebras. The maps of these algebras are given
by substitution on stalks, or by the pointwise sheaf formula.
The right adjoint uses direct image and restriction of
scalars. A stalk of direct image is sections on the
compact fiber by cofinality of inverse images of neighborhoods.
Indeed the image of the closed complement of such a
neighborhood of the fiber is closed and misses the given
point. Thus pullback is strongly continuous. This also holds
in both ambient sheaf categories in \eqref{eq:sheafker}.
Under \eqref{eq:affine} pullback on coordinate compacta
agrees with extension along $R_{L'}\to R_L$ by its formula
on free modules and the bar construction.

\begin{lemma}\label{lem:compact}
For compact $L$, the two formulas of Theorem~\ref{thm:support}
hold on $L$ with $\rcat(L)$ on the left and ordinary
sections of the restricted sheaves on the right. They respect
holomorphic maps of compact germs, and on products they
give \eqref{eq:compactprod}.
\end{lemma}
\begin{proof}
We exhibit the map before sheafification. For each compact
$L$ put $A=B(L)$, $A'=B(L)/I(L)$, defined by colimit over
neighborhoods. Use the commutative diagram
\[
\begin{tikzcd}[column sep=1.4em]
 D(A) \ar[r]\ar[d] &
 D(A')\ar[d]\\
 \operatorname{Mod}_{\mathscr B|_L}(\operatorname{Shv}(L;\mathrm{Sp}))
 \ar[r]&
 \operatorname{Mod}_{\mathscr Q|_L}(\operatorname{Shv}(L;\mathrm{Sp})).
\end{tikzcd}
\]
Vertical functors extend constant modules to the indicated
ring sheaf. They are strongly continuous. The right adjoints
are sections with the scalar action, continuous by compactness.
Horizontal functors are the quotient extensions. The square
commutes by associativity of extension. Moreover the map
on kernels is strongly continuous. Its right adjoint is
computed by including in the ambient target, taking the
ambient right adjoint, and colocalizing to the source kernel.
All three preserve colimits. Applying $E$ and taking fibers
therefore gives
\begin{equation}\label{eq:compactsheafmap}
      E(A,I(L))\longrightarrow E^{\rm cont}(\rcat(L)).
\end{equation}
The construction is functorial for holomorphic maps of
compact germs. Indeed inverse image of the coefficient map
from the constant ring followed by substitution is the
coefficient map after substitution. Extension commutes on
the free generators and therefore on all modules, with the
same coherent comparison by associativity. This also proves
functoriality in the diagram of ideals $G\subset J$. In that
diagram the middle category in \eqref{eq:sheafker} is fixed,
and on the right we extend along the quotient map. On kernels
we have the monoidal inclusion with continuous right adjoint
given by colocalization with the ideal sheaf for $G$.

For a product $S$ the left vertical functor is the free
generator equivalence in the ambient category. In detail,
the proof of \eqref{eq:affine} works also with $D(B)$ as
coefficients. The same section algebra is used, since the
inclusion preserves compact sections. Under \eqref{eq:ew}
the free module $\mathcal O_S\otimes_{\rm H}\underline{P_H}$
is the free $\mathscr B|_S$-module. Its endomorphism ring,
identified in \eqref{eq:operatorseries} and its Laurent
version, is acted on by $B(S)$ by the identity. This follows
directly by evaluating the coefficient map on each operator
function. Hence the vertical map restricts on kernels to
the equivalence used in \eqref{eq:compactprod}, by the
underlying $B$-module test of Proposition~\ref{prop:germcat}.
In particular \eqref{eq:compactsheafmap} is an equivalence
on products, including point germs.

For an open $U$ take all $L\subset U$ compact. Restriction
of functions and \eqref{eq:compactsheafmap} give
\[
 E(B(U),I(U))\longrightarrow
        \lim_{L\subset U} E^{\rm cont}(\rcat(L))=\mathcal F_E(U)
\]
with the limit along restrictions. These maps are natural
for holomorphic $f$ by using the compact image $f(L)$.
For $E=K,\TT$ the map on each stalk is the map for the
point germ. Indeed the source commutes with the filtered
colimit on neighborhoods and for the target use continuity
of the compact description. More generally the induced
map at each compact $L$ after passage from presheaves to
compact sections restricts to \eqref{eq:compactsheafmap}
on the neighborhood colimit. Thus the sheafified maps are
equivalences by the stalk test on manifolds, and on products
the presheaf calculation already gives their values. All
arguments for $\TT$ work in circle spectra. Taking the
transformation in Section~\ref{sec:input} before fixed
points gives compatibility with the trace.
\end{proof}

This proves \ref{it:local} and, by
Proposition~\ref{prop:compactdescent}, finishes
Theorem~\ref{thm:support}.

\begin{lemma}\label{lem:multiplication}
On a compact $L$ the category $\rcat(L)$ has compact unit
and strongly continuous multiplication. The actions induced
by pullback from compact bases are strongly continuous.
\end{lemma}
\begin{proof}
Mapping out of the free line is compact sections in the
coefficients followed by mapping out of $P_\C$. Both
preserve colimits.

Here is a description of the multiplication that also works
for compacta meeting several charts. In presentable stable
categories we have
\begin{align*}
 \operatorname{Shv}(L;\dcat)\otimes\operatorname{Shv}(L;\dcat)
     &\simeq\operatorname{Shv}(L\times L;\dcat\otimes\dcat),\\
 \rcat(L)\otimes\rcat(L)
     &\simeq\operatorname{Mod}_{\mathcal O_L\boxtimes\mathcal O_L}
                   (\operatorname{Shv}(L\times L;\dcat\otimes\dcat)).
\end{align*}
Here the two coefficient factors of the external product
are temporarily kept separate. For the first formula use
the presentation by localization of presheaves. Tensoring
the two presentations imposes descent separately on
rectangles. This suffices for the product topology. First cover
the two opens by relatively compact opens inside them.
On a product of their compact closures any rectangular cover
has a finite subcover and a Lebesgue number for a product
metric. Cover each factor by smaller opens of suitably small
diameter to obtain a product refinement. Thus the covering
sieves are generated by the separate covers. For the second
formula extend the external tensor of free modules by
their bar resolutions. Equivalently, a colimit-preserving
functor on modules amounts to a functor on free objects with
the action of the free-module monad, by the bar resolution.
Applying this in two variables gives commuting actions of the
two monads, precisely the action of their external tensor.

Now pull back along the diagonal, apply multiplication of
$\dcat$ to coefficients, and extend scalars by multiplication
of the structure algebra. These three operations on modules
give the tensor product by their values on free modules.
The first has continuous right adjoint by the closed
embedding property and the last by restriction of scalars.
For the middle one use rigidity, Lemma~\ref{lem:directrigid}.
The right adjoint on coefficients preserves colimits and
also limits. It applies sectionwise to sheaves and commutes
with sheafification, hence with sheaf colimits. Its lax
module structure induces the right adjoint on modules,
as is checked on free modules and the bar. This proves
the claim about multiplication. An action by pullback is
the composite of multiplication with pullback tensored
with identity. Tensoring the adjunction with identity is
valid here since both adjoints preserve colimits.
\end{proof}

\subsection{Identification with quasi-coherent sheaves}
\begin{proposition}\label{prop:qcohmodel}
With the coefficient equivalence \eqref{eq:rapidmodel} there
is a natural symmetric monoidal equivalence
\[
 \QCoh(X)\ \simeq\ \mathcal R_J(X)
   =\Mod_{\mathcal O_X}\!\left(\operatorname{Shv}(X;\Dmod)\right).
\]
It identifies pullback on the local module categories with
inverse image followed by extension of scalars. The corresponding
category along a compact $L\subset X$ is $\mathcal R_J(L)$.
\end{proposition}
\begin{proof}
On a closed coordinate polydisc $D$, the system of
\eqref{eq:dagger} becomes $\colim_r P_{E_r}$. By
\eqref{eq:operatorseries} and the product calculation preceding it,
this is $\mathcal O(D)$ with its multiplication. Given a
holomorphic map of compact polydisc germs $D\to D'$ and a radius
strictly larger in each coordinate than that of $D'$, compactness
allows a slight enlargement of $D$ whose image still lies in the
open target polydisc at that radius. Cauchy estimates after a
further shrink give a bounded substitution map from that target
Hilbert stage to a source stage. Thus the
identification is compatible with the maps of algebras, including
changes of coordinates. Theorem~\ref{thm:affine} identifies
the module category with $\mathcal R_J(D)$ by extension from
constant modules. This is a symmetric monoidal functor. Its
naturality follows from the canonical algebra map of a constant
section to its restriction, so also holds for composable maps.

Now exhaust an open polydisc $U$ by concentric open polydiscs
$U_n$ and closed polydiscs $D_n$ with
$U_n\subset \operatorname{int}(D_n)\subset D_n\subset U_{n+1}$.
Every closed polydisc in $U$ is contained in some $D_n$.
The inverse system on the interleaved sequence is defined by
restriction of sheaves and their structure algebras. The two
subsequences compute the same limit. Open descent for sheaves
of modules therefore gives
\[
 \mathcal R_J(U)
   \simeq\lim_n\mathcal R_J(U_n)
   \simeq\lim_n\mathcal R_J(D_n)
   \simeq\lim_{D\Subset U}\Mod_{\Odag(D)}(\Dan).
\]
The last term is \eqref{eq:qcohlimit}. Every finite collection
of compact subsets of an open polydisc fits in a common member
of an exhaustion. For a holomorphic map, apply this to the images
of source compact subsets. Enlarging target polydiscs gives
filtered systems of choices, also for each finite composable
string. Equivalently, the restriction maps from $\mathcal R_J(U)$
to all the compact categories supply the natural comparison of
these limits. This proves that the local descriptions are
compatible on overlaps. Descent for the right side of
\eqref{eq:globalcat} both proves descent for
Definition~\ref{def:qcoh} and gives the asserted equivalence on $X$.
For $L$ use the inverse image structure algebra as in
Proposition~\ref{prop:compactdescent}.
\end{proof}

\begin{corollary}\label{cor:anoper}
The sheaf $\Kansh$ identifies with the sheaf $\ksh_J$ of
relative $K$-theory, and
\[
              \Kan(X)\simeq R\Gamma_c(X;\ksh_J).
\]
The identification is compatible with the local circle-equivariant
trace.
\end{corollary}
\begin{proof}
Combine Proposition~\ref{prop:qcohmodel},
Lemma~\ref{lem:compact} and Theorem~\ref{thm:support}.
On compact inclusions and holomorphic pullbacks the comparison
is the map \eqref{eq:compactsheafmap}. Its construction uses the
same continuous functors for both invariants. Hence the
compatibility is a compatibility of maps of sheaves.
\end{proof}

\section{The projective line and the nonpositive groups}\label{sec:linecalc}
Let $p:P\times L\to L$ with $P=\ppl(\C)$ and $L$ compact.
We prove the splitting \eqref{eq:line} for continuous
localizing invariants using the two functors
\[
                     p^*,\qquad p^*(-)(-1).
\]
Twists are along the projective line. The structure algebra
on $P\times L$ is the external product by the stalk series
calculation. The right adjoint $p_*$ is computed on underlying
sheaves with the induced module action and preserves colimits
by compact sections on fibers. On each fiber the projection
formula gives
\[
 p_*(p^*M(k))\simeq M\otimes_\C R\Gamma(P;\osh(k)),
                         \qquad k=0,-1,-2 .
\]
For clarity the three complexes are $\C,0,\C[-1]$,
respectively. This calculation also works in $\dcat$ with
the unit in place of $\C$. Check after inclusion in $D(B)$,
using the two closed discs and their equator, with the
cohomology vanishing of Section~\ref{sec:compact}. On the
overlap use Laurent series with $H^\vee$ coefficients.
The two spaces of sections map to exponents $n\ge0$ and
$n\le k$, respectively, by the transition $w^k$.
The positive and negative tails converge on neighborhoods
of their respective discs by the Laurent estimates. The
intersection gives the degree-zero term and missing exponents
give the degree-one term. This proves the projection formula
with the asserted values. Thus the two functors are fully
faithful and strongly continuous, and there are no maps from
the first image to the second.

On $P\times P\times L$ the relative diagonal has the two-term
resolution with terms $\mathcal O(-1,-1)$ and $\mathcal O$ and
map the determinant of the two homogeneous coordinate vectors.
On stalks this is division by a coordinate difference. Applying
the kernel to a module $N$ on $P\times L$ gives a triangle
\[
 p^*p_*(N(-1))(-1)\longrightarrow p^*p_*N\longrightarrow N .
\]
For these formulas restrict the pushforward to a fiber of the
second projection. Both sides use compact sections in the first
$P$ variable, with the second factor acting by extension of scalars
from the stalk on $L$. This extension commutes with those sections
by compact linearity, giving the relative form of the kernel
calculation in \eqref{eq:kernelfun}. The last term is the identity
by restriction to the diagonal. Hence the cofiber of the counit
$p^*p_*N\to N$ lies in the second image, and is the reflection
there by the orthogonality just proved. This gives a split
localization with kernel the first image and quotient the second.
The right adjoint of the quotient is the second embedding and
preserves colimits. Additivity proves \eqref{eq:line}. All maps
defining \eqref{eq:line} commute with change of ideal and
pullbacks on $L$.

In particular we have proved \ref{it:line}.

\subsection{Rank and restriction}
We first calculate $K_0(I(*))$ and $K_0(I(C))$ for the unit
circle $C$ with its ambient complex coordinate. Use
$A_S=\C\oplus I(S)\subset B(S)$ for $S=*$ or $C$, and take
the kernel on $K_0$ of its split augmentation. A matrix
idempotent $p=q+a$ over $A_S$, with constant scalar matrix
part $q$, is conjugate to one equal to $q$ off a finite
constant corner. Indeed compress $a$ entrywise by constant
orthogonal projections $P_n\uparrow1$ of finite rank. This
converges in norm uniformly on $S$, since there is a compact
set of compact operators. Take the Riesz projection about
$1$ of radius $1/2$ for $q+P_naP_n$. The resolvent of $p$
on that contour is uniformly bounded on $S$. Thus for
large $n$ the new projection $p_n$ is holomorphic near $S$
and uniformly close to $p$ there. Its finite corner has
entries in holomorphic scalar functions and its complement
is $q$. The intertwiner
$p_np+(1-p_n)(1-p)$ is near the identity with inverse in
the unitization by the ideal property, after shrinking.

Over $C$ any such finite idempotent is conjugate to a
constant one by a matrix holomorphic near $C$. To see this,
take continuous frames for its image and kernel. Frames
exist on an interval by local triviality and concatenate on
the circle since the complex general linear groups are
connected. Approximate their entries uniformly by Laurent
polynomials, project the columns back by the two complementary
idempotents, and shrink to a neighborhood where the combined
matrix remains invertible. Extend this conjugation by identity
outside the corner. The same conclusion at $*$ is elementary.

In the reduced class $[p]-[q]$ the complementary constant
block thus cancels. What remains is a multiple of the class
of a constant rank-one projection. The trace
$\alpha1+a\mapsto\tr(a)$ on the unitization at $*$ is
cyclic and hence induces a homomorphism on $K_0$, taking that
class to one. Evaluation supplies the same test on $C$.
This proves
\[
                     K_0(I)\simeq K_0(I(C))\simeq\Z .
\]

For every product $S$ as in Section~\ref{sec:input}, adjoining
a closed disc or a point germ factor induces an isomorphism
on $K_0$. Indeed for an idempotent in the corresponding
unitization, use $p(tz,-)$ for $0\le t\le1$ in the extra
centered coordinate. Each such element belongs to the same
ring by pullback. On the compact product the norm varies
uniformly continuously, with a common bound. After finitely
many subdivisions adjacent projections are intertwined by
the preceding invertibles in that ring, using the fixed
scalar part. This is a finite conjugacy argument with
inverse given on the compact set and hence on a neighborhood.
Evaluation at the center is therefore inverse on projective
classes, and on reduced $K_0$.

\subsection{Descending in degree}
Cover $P$ by the two closed unit discs $D_+,D_-$ in reciprocal
coordinates. They meet along $T=S^1$. Use Lemma~\ref{lem:compact}
and finite closed excision for their products with $S$. Equivalently,
restriction to the first closed piece has kernel the category on
its open complement extended by zero, the same for the second
piece restricted to the overlap. By \eqref{eq:line} in the basis
$1,[\mathcal O(-1)]-1$, restriction to the discs kills the second
summand, since the line is trivial on neighborhoods of both
discs separately. The first summand maps injectively on homotopy
groups since a constant section splits pullback. The exact sequence
of the cover and \eqref{eq:compactprod} now identify
\[
 K_{i-1}(I(S))\simeq
 \operatorname{coker}\!\left[
 K_i(I(D_+\times S))\oplus K_i(I(D_-\times S))
       \xrightarrow{\ \mathrm{res}_+-\mathrm{res}_-\ }
 K_i(I(T\times S))\right]
\]
naturally for pullback in $S$. At $i=0$ and $S=*$ the
cokernel is zero by the circle calculation. Thus $K_{-1}(I)=0$.
All three products on the right are of the original type.
Starting at $i=0$ and descending simultaneously for all $S$
proves invariance under adjoining discs or point germs in
every nonpositive degree. In particular we have the
nonpositive claims in \ref{it:low}.
\section{The Fredholm determinant}\label{sec:det}
\begin{theorem}\label{thm:det}
For a pointed germ or a closed polydisc $S$,
$\det: K_1(I(S))\to\osh(S)^\times$ is an isomorphism
with inverse given by the scalar corner.
\end{theorem}
\begin{proof}
Use stable invertibles $1+T$ with entries of $T$ in $I(S)$.
These give all reduced classes of the unitization $\C\oplus I(S)$
since the augmentation is split. Their Fredholm determinants
are nonvanishing holomorphic functions on a neighborhood.
Indeed products through constant elements of $I$ are
holomorphic in trace norm. On the full invertible group of
the unitization first divide by the constant scalar matrix
part, then take the Fredholm determinant. Multiplicativity
and invariance under scalar conjugation give a homomorphism
stable in the matrix size and trivial on commutators. This
defines the determinant on $K_1$ and it inverts the corner
on scalar units.

We use bounded conjugations by constant invertible operators and
constant isometric corners. They preserve the relative $K$-class.
For conjugations this follows by naturality of inner isomorphisms
on the ambient ring pair. For an isometry $V$ use conjugation on
the first corner after stabilization by the unitary
\[
 \begin{pmatrix} V&1-VV^*\\0&V^*\end{pmatrix}.
\]
The argument also applies to a finite direct sum of the Hilbert
space, using matrix stability.

\emph{Diagonal operators.}
For a diagonal perturbation with entries $\lambda_j$ whose
deviations $\lambda_j-1$ decay uniformly of type $I$ on some neighborhood,
divide the first entry by the determinant to get entries $\mu_j$
of product one. The partial products $p_n=\prod_{j\le n}\mu_j$
satisfy
\[
 |p_n-1|\le C\sum_{j>n}|\mu_j-1|
\]
on a smaller neighborhood. Indeed the tail product is uniformly
near one for $n$ large. Thus $p_n-1$ is decreasing of type $I$. The diagonal of these deviations is in $I(S)$, since a
uniform joint estimate on matrix entries gives the Taylor estimates
of Lemma~\ref{lem:joint} by Cauchy after shrinking. The diagonal
of $\mu_j$ is the quotient of $\operatorname{diag}(p_j)$ by its
unilateral shift with initial entry one. Its class is zero by
isometric corner invariance. This proves the assertion for diagonals.

\emph{Reduction to diagonals by a local inverse.}
Let $g=1+T$ be an invertible perturbation on a slightly
larger centered polydisc. For a germ shrink once at the outset.
At the center $g(0)$ has a logarithm $L$ in the ideal. Indeed
the spectrum is countable since $g(0)-1$ is compact. Choose
a ray from zero avoiding the spectrum and $1$, and take the
branch with $\log(1)=0$. Then $L=(g(0)-1)h(g(0))$ by the
holomorphic functional calculus, with $h(z)=\log(z)/(z-1)$.

Use Lemma~\ref{lem:joint} for $T$, $g^{-1}-1$, $L$ and the
first derivatives of $T$ in a common basis, after rescaling
and shrinking. On an open polydisc $U$ still containing the
given compact set, their entries are bounded by $u_i u_j$
for a strictly positive sequence of type $I$. For instance
take square roots of the supremum of the common entry
bounds over all pairs with index sum at least $i$, and
add $e^{-i}$. Use the Banach space $\mathcal M_u$ of
holomorphic matrices on $U$ with norm
\[
             \|Z\|_u=\sup_{i,j,z\in U}
                         |Z_{ij}(z)|/(u_i u_j).
\]
Its elements belong to $I(S)$ by Cauchy estimates and
Lemma~\ref{lem:joint}. Multiplication is continuous with
bound $\|u\|_2^2$. In particular all calculations with
sufficiently small perturbations are valid in its
unitization. The inclusion in bounded operator families
is continuous by the Hilbert--Schmidt estimate.

Put $D=\diag(d_i)$, $d_i=1+1/i$. For $Y\in\mathcal M_u$
with zero diagonal put
\[
      X_{ij}=\frac{Y_{ij}}{d_i/d_j-1}\quad (i\ne j),
               \qquad X_{ii}=0.
\]
The multiplier has absolute value at most $2i(i+1)$.
Thus $X$ belongs to $I(S)$ and depends continuously on $Y$
in uniform operator norm. Although $X$ need not have finite
$\mathcal M_u$ norm, right multiplication by $X$ does act
on $\mathcal M_u$, with operator norm at most
$2\|Y\|_u\sum_k k(k+1)u_k^2$.
For $Y$ and a diagonal $\Delta$ near zero the map
\[
 (Y,\Delta)\longmapsto
       \big(1+Y(1+X)^{-1}\big)(1+\Delta)-1
\]
is therefore analytic into $\mathcal M_u$ by the Neumann
series. Its derivative at zero is the isomorphism
$(Y,\Delta)\mapsto Y+\Delta$. The Banach inverse function
theorem factors every sufficiently small perturbation
into a diagonal one preceded by
\[
       1+Y(1+X)^{-1}=D(1+X)D^{-1}(1+X)^{-1}.
\]
This factor has zero relative class by bounded conjugation
invariance, and hence determinant one. All inverses used
here are in the unitization by the ideal property.

Finally $\exp(L/n)-1$ tends to zero in $\mathcal M_u$,
so $g(0)=\exp(L/n)^n$ is covered by this argument.
The increments $g(tz)g(sz)^{-1}-1$ are $O(|t-s|)$ in
$\mathcal M_u$, uniformly for $0\le s,t\le1$, by the derivative
bound and the bound for $g^{-1}-1$. A finite subdivision
from zero to one proves the result for $g$.
\end{proof}

This finishes \ref{it:low} of Proposition~\ref{prop:inputs}.
\section{The absolute Hochschild comparison}\label{sec:hkr}
For an algebra $A_r$ put $\Omega^q_r=A_r\otimes_\C\bigwedge^q\C^d$,
using the basis $dz_i$ and termwise holomorphic differential $d_{\rm hol}$.
These are the specified spaces of forms. We do not assume an
identification with algebraic K\"ahler differentials.
Use the mixed complex convention in which the Hochschild differential
has degree $-1$ and Connes' operator has degree $+1$.

\begin{theorem}\label{thm:trace}
There is a quasi-isomorphism of mixed complexes
\begin{equation}\label{eq:hkr}
 \HH(B_r,I_r;\Q)\xrightarrow{\ \theta\ }
                    (\Omega^\bullet_r,0,d_{\rm hol}),\qquad
 (a_0,\ldots,a_q)\longmapsto
     \frac{1}{q!}\tr(a_0\,d_{\rm hol}a_1\cdots d_{\rm hol}a_q).
\end{equation}
The same formulas are natural for holomorphic pullback on open sets,
polydisc germs and point germs.
\end{theorem}

Use chains in the kernel of the quotient map. In each degree they
are the sum of the subspaces with an ideal entry in a prescribed
position. Their intersections impose the same formula, as is also
seen by choosing a vector space complement and expanding the tensor
power. For $I_r$ the trace norms of the normalized coefficients
decrease of type $I$ in $1+|\nu|$. Sum the singular value
estimate in Lemma~\ref{lem:joint} over the singular index.
One derivative costs only a polynomial factor and a fixed
radius factor. Convolution of finitely many such series of
operators, with at least one in the trace norm and the rest
in operator norm, obeys the same decay in trace norm. Thus
the formula takes values in the stated $A_r$-module.
On opens, the factorization through constant ideal entries
gives holomorphy in trace norm and the same assertions locally. The Leibniz rule and graded cyclicity of trace
give $\theta b=0$. In Connes' operator, after killing degeneracies
the $q+1$ cyclic terms each give the same trace of the product of
$q+1$ differentials, with the rotation sign canceled by the exterior
sign. Thus $\theta B_{\rm Connes}=d_{\rm hol}\theta$. This proves
the mixed complex assertion about the map.

The proof of equivalence is algebraic. In particular the tensor powers
of discrete rings over $\Q$ will never be silently replaced by completed
tensor powers. The distinction already matters for $\HH_1(\C/\Q)$.
Normalize $r=1$ for this calculation. Sections~\ref{sec:control}
and~\ref{sec:lin} give the two linearization calculations used below.
Section~\ref{sec:graphs} keeps the Taylor coefficients in the first
tensor slot. Section~\ref{sec:diagonal} then treats the full
Hochschild complex by resolving the diagonal in the Taylor variables.

All categories in the calculation are small after taking skeletons.
All category algebras, bar constructions and derived coends are over
$\Q$ unless otherwise specified. A right module on a linear category
is contravariant, and a left module is covariant. A pointwise tensor of
functors on an ordinary category is taken on its maps first and then
extended linearly to its linearization.

\subsection{One basis per chain}
Write $L_{\mathbb F}$ for the algebra of matrices
$a_{i,j,\nu}$ on $\N\times\N\times M$ over $\mathbb F=\R$
or $\C$ decreasing of type $I$ in $i+j+|\nu|$. Use matrix
multiplication and convolution of multi-indices.
By Lemma~\ref{lem:joint}, $L_\C\subset I_1$ and any finite
list in $I_1$ lies in one constant unitary conjugate of
$L_\C$. Here $1$ on $I_1$ refers to the radius.

It suffices to prove the assertion on underlying Hochschild chains
for $L_\R$ with target
\begin{equation}\label{eq:Ltrace}
 A\otimes_\R\bigwedge\nolimits^\bullet\R^d,\qquad
                    A=s_1(\R).
\end{equation}
Indeed $L_\C=L_\R\otimes_\Q\Q(i)$, and the same base change holds
for the specified forms. For H-unital algebras, tensoring with a
finite separable extension tensors Hochschild homology by that
extension, by the Hochschild K\"unneth formula
\cite[Lemma 8.1.5]{CT} and vanishing in positive degree for
the separable factor. In degree zero of that factor this is
external product with a scalar, represented by multiplying
the first tensor slot by that scalar.
H-unitality for $L_{\mathbb F}$ is proved below. The identification
respects the differential formula since $i$ is constant.
By H-unitality for $I_1$, each relative class is represented by a
cycle of its nonunital chains. Such a cycle involves only finitely
many series, and trace is unchanged by constant unitary conjugacy.
Thus every class mapping to zero bounds in its chosen algebra and
every form class lifts in a single corner. This proves the reduction.

\subsection{Polynomially bounded sets and matrices}
A set $X$ with a function $w_X:X\to[1,\infty)$ is called a
\emph{weighted set}. A map is polynomially bounded if
$w_Y(f(x))\le C w_X(x)^a$ for some constants $C,a$.
Let $P$ be the category of weighted sets for which
$\#\{x:w_X(x)\le r\}\le C r^a$ for some $C,a$, with these maps.
Use the sum of the weights on a finite product, or any polynomially
equivalent weight. The one-point set has weight one. Denote
$\Q[P]$ by $\mathscr P$.

For $X\in P$ let $s(X)$ be the real vector space of families
decreasing of type $I$ in $w_X$. A map in $P$ acts by
pushforward. Let $\mathscr D$ be the following category of
real matrices on the same objects, viewed as a $\Q$-linear
category. In both cases we require the
bounds
\begin{equation}\label{eq:tame}
  \forall k\ge0\ \exists m,C_k\qquad
      \sum_y |a_{yx}|w_Y(y)^k\le C_k w_X(x)^m .
\end{equation}
For $J$ this is the whole definition. For $G$ require also
\begin{equation}\label{eq:reach}
 |a_{yx}|\ge 2^{-n}\quad\Longrightarrow\quad
 w_Y(y)\le C(w_X(x)+n)^b\qquad(n\in\N_0).
\end{equation}
This latter condition is equivalent, in the presence of
the unweighted mass bound, to
\[
   |a_{yx}|\le C e^{-c w_Y(y)^\epsilon}
       \qquad\text{if }w_Y(y)>C w_X(x)^b
\]
for some constants. Indeed take $n$ a sufficiently small
multiple of $w_Y(y)^{1/b}$ rounded down in the region above
a sufficiently large power bound on the input. The converse
follows by inverting this estimate. These tail and unweighted
mass bounds themselves imply all of \eqref{eq:tame} for $G$.

Composition is defined by matrix multiplication. The estimates
\eqref{eq:tame} follow successively, applied to absolute
values. For $G$, at output weight $R$ above a sufficiently
high power bound on the input weight, split the intermediate
index at weight $R^\eta$ with $\eta>0$ small. Below this
cutoff the second map has uniform quasi-exponential tail
in $R$, and the first has mass polynomial in the input.
Above it the first has uniform quasi-exponential tail in
the intermediate weight and the second has polynomial mass
there. The two terms therefore have the required bound in
$R$. Finite sums satisfy the estimates as well.

There are two intermediate categories
\begin{equation}\label{eq:two}
 \mathscr P \longrightarrow \mathscr A \longrightarrow \mathscr D,
 \qquad
 \mathscr P \longrightarrow \mathscr G \longrightarrow \mathscr D .
\end{equation}
Both composites send a map $f$ to its pushforward matrix $[f]$.

\begin{itemize}
\item The space $\mathscr A(X,Y)$ is the rationalization of the group of
integer matrices with finite columns satisfying
$\sum_y |a_{yx}|w_Y(y)\le Cw_X(x)^m$. Equivalently it is
$\mathrm{Map}_{\rm pol}(X,\Z[Y])\otimes_\Z\Q$, where the free abelian
group has weight $1+\sum_y|n_y|w_Y(y)$. In particular a matrix in
$\mathscr A$ has a common denominator. Integrality before rationalization
bounds the weight of every output in the support of a column by a
polynomial in the input weight. This proves \eqref{eq:tame} and closure
under composition, as well as \eqref{eq:reach} when required.
\item Put $D_X=\mathrm{Map}_{\rm pol}(X,\R)$ with the weight $1+|t|$ on
$\R$. Form
\[
 \mathscr G(X,Y)=\bigoplus_{f:X\to Y\ \mathrm{in}\ P}[f] D_X,\qquad
 [g]b\,[f]a=[gf](f^*b)a .
\]
In $\mathscr G$ the summands are formal. In $\mathscr D$ the coefficient
$a$ acts by a diagonal matrix before pushforward. The functor need not be
faithful.
\end{itemize}

\subsection{Adding Taylor series to matrices}
Define the category $\mathscr D_A$ on these objects by
\[
 \mathscr D_A(X,Y)=\mathscr D(X,Y\times M)
\]
with convolution in $M$ in the composition. More explicitly, tensor with identity
on one copy of $M$, compose the two ordinary matrices, then
add the two Taylor indices by pushforward. These operations
preserve the estimates. Scalar series $A=s_1(\R)$ act
centrally through convolution. We allow $d=0$, in which
case $M$ is a point.

For $Y\in P$ let $u$ range over positive diagonals
$(u_y)$ decreasing of type $I$ on $Y$, used as constant
matrices. Define
\begin{equation}\label{eq:uniform}
          \mathscr N_A(X,Y)=\bigcup_u u\,\mathscr D_A(X,Y) .
\end{equation}
The unions are directed since $u''=\sqrt{u+u'}$ gives
ratios decreasing of type $I$. The right ideal property
is immediate. For the left one note that
$b u$ for $b\in\mathscr D_A(Y,Z)$ decreases jointly in
the input, output and Taylor index. For $J$ this follows
from \eqref{eq:tame} in every order and the rapid factor
on the input. For $G$ use the input diagonal within
polynomial range of the input, and combine that factor
with the uniform output tail outside it. Every such
jointly decreasing matrix can in turn be divided on
the left by a diagonal of this type while retaining joint
decay, by the choices in Lemma~\ref{lem:joint}. For a
weighted set use the same thresholds with the weight
in place of the row number. Thus \eqref{eq:uniform} is
a two-sided ideal. Entrywise multiplication by any bounded
family preserves the ideal by its definition.

\begin{proposition}\label{prop:reduceL}
There is an identification linear over $A$ on Hochschild homology
\[
 \HH(L_\R/\Q)\simeq\HH(\mathscr D_A;\mathscr N_A).
\]
\end{proposition}
\begin{proof}
Every $X\in P$ is a retract in $\mathscr D$ of $\N$ with its usual
weight, up to a relabeling. To see this for possibly sparse weights,
place each element of weight in $[2^j,2^{j+1})$ at a distinct integer
in $[2^{b(j+1)},2^{b(j+2)})$ for a sufficiently large fixed $b$.
Both the injection and the inverse on its image satisfy polynomial
bounds. The retraction matrix is zero outside the image.
These retractions still work with constant Taylor coefficient.
In particular the inclusion of the full one-object
subcategory at $\N$ induces an equivalence on modules on
either side. Indeed a module must take $X$ to the image of
the corresponding idempotent on its value at $\N$, and this
formula with the two retract maps extends any module back.
It applies to bimodules as well, preserving the diagonal
bimodule and projectives. Ordinary balanced tensors agree
under restriction, by inserting the two retract maps on
any summand indexed by $X$. Derived balanced tensors
therefore agree by projective resolutions. We may use
$D=\mathscr D_A(\N,\N)$ and $N=\mathscr N_A(\N,\N)$.
Write $L=L_\R$ and $L^+=\Q\oplus L$.

We have directed unions over the same positive diagonals
\[
 L=\bigcup_u u L^+=\bigcup_u L^+u=\bigcup_u Du,\qquad
                         N=\bigcup_u uD .
\]
Indeed a jointly decreasing matrix is divisible on either
side with jointly decreasing quotient, and $Du\subset L$
by the estimates just given. The principal modules in the
first two unions are free, by injectivity of the diagonals.
This gives flatness over $L^+$ on both sides, and the
division with quotient in $L$ gives $L^2=L$ and H-unitality
by the insertion argument of Proposition~\ref{prop:flat}.
The same argument applies over $\C$.

The same unions, after scalar extension, show that multiplication gives
$D\otL_{L^+}L\simeq L$ and $L\otL_{L^+}D\simeq N$.
In particular $N\simeq D\otL_{L^+}L\otL_{L^+}D$ as a $D$-bimodule.
Put $W=D\otL_{L^+}L$, a $(D,L^+)$-bimodule. Regard $D$ also as
an $(L^+,D)$-bimodule. Cyclicity of the derived trace gives
\[
 \HH(D;W\otL_{L^+}D)\simeq
 \HH(L^+;D\otL_D W)\simeq\HH(L^+;L).
\]
For the first equivalence resolve both tensor products by bars and
take the two realizations in the opposite order. For the second use
multiplication on $W$. The normalized chains on the right are
$L\otimes_\Q L^{\otimes_\Q n}$ in degree $n$. The $A$-action on the
left $D$-factor of $W$ commutes with both actions and passes through
multiplication to the $L$ coefficient. This gives the asserted
linearity, without needing scalars in the rational unitization.
\end{proof}

First restrict the two actions on $\mathscr N_A$ to constant matrices.
We will prove the following statements.
\begin{enumerate}
\item The functor $\mathscr P\to\mathscr D$ is a homological
epimorphism, meaning
$\mathscr D\otL_{\mathscr P}\mathscr D\simeq\mathscr D$
by composition.
\item $\HH(\mathscr G;\mathscr N_A)\simeq A[0]$ as an $A$-module.
\end{enumerate}
For a homological epimorphism $U\to V$ and a $V$-bimodule $W$,
extension of scalars on the diagonal gives
$\HH(U;W)\simeq\HH(V;W)$ since $V\otL_U U\otL_U V\simeq V$.
Consequently the composite
\begin{equation}\label{eq:retract}
 \HH(\mathscr P;\mathscr N_A)\longrightarrow
 \HH(\mathscr G;\mathscr N_A)\longrightarrow
 \HH(\mathscr D;\mathscr N_A)
\end{equation}
is invertible, and its last term is a retract of its middle term.
These are $A$-linear maps through the coefficient slot.

To specify the change of categories, take derived extension
of a diagonal bimodule along the functor on both sides.
It is $V\otL_U V$. Under the identification of Hochschild
chains with derived tensor over the enveloping category,
the map in question is induced by multiplication from
that extended bimodule to the diagonal of $V$. This can
also be checked by extending the outer two factors of a
bar resolution of $U$. Hence the retract is for the
\emph{induced maps} in \eqref{eq:retract}. It commutes
with changing the coefficient bimodule.
\section{The first bar of a free abelian group}\label{sec:control}
A single bar suffices to pass from maps to matrices. The
reason is that doubling detects its degree-one summand, even
after the required derived tensor product. For an abelian
group $M$ write $BM$ for the usual simplicial bar, weighted
in degree $j$ by the sum of the weights of its $j$ entries,
increased to at least one. Use normalized chains.
\subsection{Polynomial families of integral chains}
For $X,Y\in P$ and a simplicial weighted set $W$, let
$C^{\rm pol}_*(X;W)$ consist in each degree of families of integral
chains $c_x$ satisfying both of the following bounds.
\begin{itemize}
\item The sum of absolute values of the coefficients of $c_x$ is at most
a polynomial in $w_X(x)$.
\item Every simplex occurring in $c_x$ has weight at most a polynomial
in $w_X(x)$.
\end{itemize}
Rationalize the resulting group, so that one common denominator is allowed
for a whole family. In this definition and below, normalization can be
done before or after forming families. The usual normalization operators
are finite signed sums of simplicial operations in any fixed degree.

\begin{lemma}\label{lem:controlled}
Evaluation at $x\in X$ identifies
$H_j C^{\rm pol}_*(X;B\Z[Y])$ with the polynomial
families of exterior monomials of degree $j$ in $\Z[Y]$
with integral coefficients, rationalized with a common
denominator. A monomial has the sum weight of its labels,
increased to at least one. Doubling on $\Z[Y]$ acts on this
homology as $2^j$.
\end{lemma}

\begin{proof}
Here is a chain-level justification of uniformity in the number of
generators and their weights. Call a rational linear operator on free
chain groups controlled if, in every fixed degree, on a basis element of
weight $r$ the total absolute coefficient sum and each output weight are
bounded by polynomials in $r$, and the denominators divide one fixed integer.
Such operators act on polynomial families. Finite sums, compositions,
and tensor products in fixed total degree preserve this property.
Write $M=\Z[Y]$.

Send each $y\in Y$ to the one-simplex
$[y]$. Before taking coinvariants the exterior-to-bar map is the
usual antisymmetrization from the cubical resolution
$\Z[M]\otimes\bigwedge^*\Z[Y]$ to the normalized bar resolution
of $\Z$ over $\Z[M]$. On an oriented coordinate cube it sums the
oriented paths through its coordinates. The boundary formula follows by
cancellation of interior faces. After coinvariants this is exactly the
shuffle map.

Both augmented resolutions have controlled contractions as complexes
of abelian groups. In the homogeneous bar resolution insert the origin
as initial vertex. In the cubical grid fix an ordering of $Y$. In one
coordinate contract a vertex $n$ to $0$ by the signed path along the
$|n|$ unit edges and send edges to zero under the homotopy. Tensor these
contractions in order, using projection to the origin on the preceding
factors and the identity on the following factors. This is well defined
on the union of finite coordinate grids. On an input cube of weight $r$
there are at most $r$ active coordinates, paths have length at most $r$,
and all vertices and directions used have weight $O(1+r)$. The weight
of a cube counts both its translated initial vertex and its directions.

For clarity, construct an equivariant inverse recursively on free
$\Z[M]$-basis elements. In degree zero match the origins. In positive
degree take the already defined inverse on the boundary and apply the
cubical contraction, extending the answer by translation. For a homotopy
between either composite and the identity apply the target contraction
on a basis element to the difference of the two maps less the homotopy
already defined on its boundary. The input to each contraction is a
cycle with zero augmentation. Use translates with initial vertex zero as free representatives.
Subtracting the initial vertex in the homogeneous bar multiplies
the sum weight by at most a degree-dependent constant. Translating
back adds at most the weight of the translating vertex to each
output vertex. These finite recursions
give polynomial bounds in each fixed degree and use integers only.
Passing to coinvariants gives the claimed comparison on
families with the exterior complex with zero differential.
Evaluation is therefore injective on homology. On each
individual bar doubling acts by $2$ on degree-one generators
and preserves the Pontryagin product, so acts by $2^j$ in
degree $j$. This proves the assertion for families as well.
\end{proof}

\section{Two homological epimorphisms}\label{sec:lin}
\subsection{Representing weighted maps}
For an arbitrary weighted set $T$, call a subset $S\subset T$
equipped with a weight $v\ge w_T|_S$ admissible if it has
polynomial growth in $v$. Order by inclusion and weakening
of the weight on the smaller set. This is filtered by using
the union with minimum weight on overlaps.
For a weighted set $T$ write $F_T(X)=\Q[\mathrm{Map}_{\rm pol}(X,T)]$
for the contravariant $\mathscr P$-module freely spanned by such maps.
No growth restriction on the balls of $T$ is necessary.
We have
\begin{equation}\label{eq:flat}
 F_T=\colim_{S}\mathscr P(-,S).
\end{equation}
Indeed, for a map from $X\in P$ use its image and give each image point
the maximum of its original weight and the least input weight above it.
The result is admissible, the map to the image is polynomially bounded,
and the transition maps on the free modules are injective. Thus $F_T$
is flat. For pointed sets we also use the reduced summand, obtained
by killing the zero map. It is a direct summand, by the retraction to
the basepoint.

For $X\in P$ the tensor
$F_T\otimes_{\mathscr P}\mathscr A(X,-)$ consists of the polynomial
families of finite integral chains on $T$, rationalized with a common
denominator. Indeed the tensor is the union of $\mathscr A(X,S)$.
For an integral family $c$ let $S$ be the union of its finite
supports. Use exactly
\begin{equation}\label{eq:inputweight}
 w_S(t)=\max\left\{w_T(t),\ \min_{x:\,c_x(t)\ne0}w_X(x)\right\}.
\end{equation}
The minimum exists by finiteness of input balls. A ball in $S$ lies
in the union of the supports over the corresponding input ball.
The integral mass bounds each support size, so this union has
polynomial growth. For each occurrence of $t$ in $c_x$ the second
weight in the maximum is at most $w_X(x)$, hence the new column
bound is still polynomial. The converse follows from the weighted
column bound after clearing the common denominator. These descriptions commute with taking
reduced summands and simplicial normalizations. To see
the reduction explicitly, the constant map to a basepoint
acts as an idempotent on $F_T$. After tensoring, its image
is the whole space of families supported at that basepoint,
with the same uniform denominator convention. Normalization
is likewise a split projection in each degree. For a map
$T\to T'$ all the identifications are natural by pushforward
on columns or families.

\subsection{From sets to integer matrices}
\begin{lemma}\label{lem:epi1}
The functor $\mathscr P\to\mathscr A$ is a homological epimorphism.
\end{lemma}
\begin{proof}
Fix $X,Y$ and put $F(U)=\mathrm{Map}_{\rm pol}(U,\Z[Y])$,
as an abelian group. Consider the complex of right
$\mathscr P$-modules
\[
 C(U)=\widetilde C_*(BF(U);\Q)[-1],
\]
with degree one moved to zero. It is connective and termwise
flat by \eqref{eq:flat}, applied to finite powers of $\Z[Y]$
and the split normalization and reduction. The augmentation
$C\to F\otimes\Q=\mathscr A(-,Y)$ is Hurewicz in degree zero.

Let $T$ be doubling on the labels. On $H_j C$ it acts by
$2^{j+1}$, since $F(U)$ is a filtered union of finitely
generated free abelian groups. Take the telescope of copies of $C$ with transition from
stage $m$ to $m+1$ given by
\[
             P_m(T)=\prod_{k=2}^{m+1}\frac{T-2^k}{2-2^k},
                                  \qquad m\ge1 .
\]
These maps commute with the augmentation. They are the
identity in homology degree zero. For every fixed $j>0$,
\emph{all} transitions with $m\ge j$ are zero on $H_j$.
Exactness of filtered colimits identifies the telescope
with $\mathscr A(-,Y)$ via its augmentation.

Derived tensor with $\mathscr A(X,-)$ commutes with this
telescope. Each stage becomes
$\widetilde C_*^{\rm pol}(X;B\Z[Y])[-1]$ by the preceding
description of the coend. Lemma~\ref{lem:controlled} gives
exactly the same eigenvalues, so the resulting telescope has
only degree zero, equal to $\mathscr A(X,Y)$. On this group
the composition map sends the class of $a\otimes b$ to the
matrix with $x$th column $\sum_u b_{ux}a(u)$, precisely the
pointwise Hurewicz formula. This identifies the equivalence
with composition.
\end{proof}

\subsection{Binary expansions of the matrix entries}
\begin{lemma}\label{lem:epi2}
The functor $\mathscr A\to\mathscr D$ is a homological epimorphism.
\end{lemma}
\begin{proof}
Fix $X\in P$. We construct a flat resolution of the left module
$\mathscr D(X,-)$ restricted to $\mathscr A$. It encodes the binary
expansion of each column and the relations between expansions.
For $J$ put $u_x=\log(2+w_X(x))$. On
$X\times\N_0$ consider weights of the form
\[
 \rho(x,n)=\exp\bigl(u_x h(n/u_x)\bigr).
\]
Here $h$ is nondecreasing, concave, $h(t)/t\to0$ as $t\to\infty$,
and $h(t)\ge 2+\log(1+t)$. These weights are directed by
increasing $h$, using sums for upper bounds.
For $G$ use just the single weight $\rho(x,n)=w_X(x)+n$.
In both cases the weights dominate $w_X(x)$ and $n+1$, so
give objects $X_\rho\in P$. For fixed $a\ge0$ they satisfy
\begin{align}
 \rho(x,n)^a &\le C w_X(x)^b 2^{n/2},\label{eq:rho1}\\
 \sum_{r\ge1}2^{-r}\rho(x,n+r)^a &\le C'\rho(x,n)^{b'} .\label{eq:rho2}
\end{align}
For $G$ these are ordinary geometric bounds. For $J$ the
first follows from $h(t)\le A_\epsilon+\epsilon t$ for
every $\epsilon>0$. For the second use
$\rho(x,n+r)\le\rho(x,n)\rho(x,r)$ by concavity and $h(0)\ge0$,
then apply the first estimate to $\rho(x,r)$.

In the $J$ case we need the following domination property.
If $t(x,n)\ge1$ satisfies
$t(x,n)\le C_\epsilon w_X(x)^{b_\epsilon} e^{\epsilon n}$
for every $\epsilon>0$, then some $\rho$ dominates $t$.
Indeed $\log t(x,n)/u_x\le A_\epsilon+\epsilon n/u_x$
with $A_\epsilon\ge0$. The infimum of the affine functions
$A_\epsilon+\epsilon t$ is a nonnegative, nondecreasing,
concave, sublinear function of $t$. Add $2+\log(1+t)$ to it.

Let $S$ be the backward shift on each string $(x,n)$, with the zeroth
basis vector sent to zero. This belongs to $\mathscr A(X_\rho,X_\rho)$.
Write $T=1-2S$, and define
\[
 g_\rho(e_x)=\sum_{n\ge0}2^{-n} e_{(x,n)} .
\]
By \eqref{eq:rho1} this is a morphism in $\mathscr D$ and $Tg_\rho=0$. For $G$
we also use that $2^{-n}\ge 2^{-j}$ implies $n\le j$, giving
\eqref{eq:reach} for the single weight.
We claim exactness of the sequence of left $\mathscr A$-modules
\begin{equation}\label{eq:binary}
 0\longrightarrow\colim_\rho\mathscr A(X_\rho,-)
   \xrightarrow{\circ T}\colim_\rho\mathscr A(X_\rho,-)
   \xrightarrow{\circ g_\rho}\mathscr D(X,-)\longrightarrow0 .
\end{equation}
Increasing $\rho$ acts on the representables by precomposition with the
identity from the larger weighted set to the smaller.
The shift and the geometric columns are compatible with
these transitions. Both colimits are flat as left
$\mathscr A$-modules. The choices of binary digits below
prove pointwise surjectivity only. The maps in
\eqref{eq:binary} themselves are linear and natural.

For surjectivity take the signed binary expansion of each real entry
$a_{yx}$ of a matrix in $\mathscr D$, with the integral part at $n=0$.
At digit $n$ a nonzero coefficient requires $|a_{yx}|\ge2^{-n}$.
Thus each digit column has finite support, and for $k\ge1$
the weight of every $y$ in it satisfies
$w_Y(y)\le (C_k w_X(x)^{m_k}2^n)^{1/k}$.
Take the maximum over this digit column, using one for an empty
column. Given $\epsilon>0$, choose $k$ with $(\log 2)/k<\epsilon$.
For $J$ the domination property gives a single $\rho$ for
all columns and digits. For $G$ use \eqref{eq:reach} to bound
the same maxima by a polynomial in $w_X(x)+n$. The polynomial ball bound for $Y$
bounds the number of entries of each digit column by a polynomial in
$\rho$. Their sizes are bounded by one except for the integral part,
which is polynomially bounded in $w_X(x)$. These columns therefore give
a matrix in $\mathscr A(X_\rho,Y)$ mapping to $a$.

For the kernel, suppress $x$ and write $c_n$ for the columns of an
element with $\sum_n2^{-n}c_n=0$. The unique solution of
$b_n-2b_{n-1}=c_n$, $b_{-1}=0$, is
\begin{equation}\label{eq:carry}
 b_n=\sum_{j=0}^n 2^{n-j}c_j
     =-\sum_{r\ge1}2^{-r}c_{n+r}.
\end{equation}
The finite prefix preserves the common denominator and finite support.
The tail and \eqref{eq:rho2} bound the weighted column norm by a
polynomial in $\rho(x,n)$. This proves exactness and injectivity on
the left.

After derived extension of scalars, the flat resolution becomes the
same two-term complex with $\mathscr D(X_\rho,-)$ in place of
$\mathscr A(X_\rho,-)$. Its augmentation to $\mathscr D(X,-)$ is
surjective by the same digits. Formula \eqref{eq:carry} and
\eqref{eq:rho2} work in every column seminorm.
For $G$ the tail expression in \eqref{eq:carry} satisfies
\eqref{eq:reach} as well. In fact at output weight $R$
larger than a sufficiently high polynomial in $w_X(x)+n$,
use the uniform output tail for $r\le R^\eta$ with $\eta>0$
sufficiently small. For larger $r$ the factor $2^{-r}$
absorbs the polynomial column mass, giving quasi-exponential
decay in $R$ again. This proves exactness after extension.
The augmentation is composition. This proves the lemma.
\end{proof}

Derived tensor associativity and the two lemmas show that
$\mathscr P\to\mathscr D$ is a homological epimorphism. This proves the
first assertion following Proposition~\ref{prop:reduceL}.
Explicitly, in $\mathscr D\otL_{\mathscr P}\mathscr D$
insert $\mathscr A$ next to each outer factor by the
unit isomorphisms over $\mathscr A$. First contract
$\mathscr A\otL_{\mathscr P}\mathscr A$ and then
$\mathscr D\otL_{\mathscr A}\mathscr D$. Both contractions
are induced by composition.
\section{Hochschild homology with Taylor coefficients}\label{sec:graphs}
We now restore $M=\N_0^d$ and $A=s_1(\R)=s(M)$. Throughout this
section $s_M(X)=s(X\times M)$ as a covariant module on $\mathscr P$.
A series in $A$ acts by convolution in the second variable.

\begin{lemma}\label{lem:moments}
For $q\ge0$ put $D^{\otimes q}(X)=D_X^{\otimes_\Q q}$, a contravariant
module over $\mathscr P$. Use the constant module $\Q$ when $q=0$.
There is an $A$-linear equivalence
\begin{equation}\label{eq:moments}
 D^{\otimes q}\otL_{\mathscr P}s_M \xrightarrow{\ \sim\ } A[0].
\end{equation}
In degree zero it is the moment map
\[
 (a_1\otimes\cdots\otimes a_q)\otimes v
 \longmapsto \left(\sum_{x\in X}v_{x,\nu}a_1(x)\cdots a_q(x)
                                                   \right)_{\nu\in M}.
\]
\end{lemma}
\begin{proof}
For $q=0$ use the representable at a point. For $q>0$ write
$\mathscr P_q=\mathscr P^{\otimes q}=\Q[P^q]$ and
$\mathscr D_q=\mathscr D^{\otimes q}$, with tensor over $\Q$.
Let $\Delta:\mathscr P\to\mathscr P_q$ be the linearization
of the diagonal of the ordinary category $P$. In particular
$\sum c_f[f]$ maps to $\sum c_f[f]^{\otimes q}$. Put
$\mathbf p=(*,\ldots,*)$. We have
\[
 D^{\otimes q}=\Delta^*\big(\mathscr D_q(-,\mathbf p)|_{\mathscr P_q}\big)
\]
since $D_X=\mathscr D(X,*)$. The derived left Kan extension
of $s_M$ along $\Delta$ has a simple formula. For
$\mathbf Y=(Y_1,\ldots,Y_q)$ it is
\begin{align*}
 \mathscr P_q(\Delta-,\mathbf Y)\otL_{\mathscr P}s_M
 &\simeq \mathscr P(-,\textstyle\prod_iY_i)\otL_{\mathscr P}s_M\\
 &\simeq s_M(\textstyle\prod_iY_i)=:H(\mathbf Y).
\end{align*}
The first equality uses the product of weighted sets in $P$
and the free vector space on a product of sets. The second
is derived Yoneda.

The left module $H$ extends to $\mathscr D_q$. Indeed
$s_M(Z)=\mathscr D(*,Z\times M)$, and the action on an
elementary tensor is by the external product of the matrices
and the identity of $M$. For \eqref{eq:tame} bound the $k$th
power of a sum of positive weights by a constant times the
product of their $k$th powers and use the separate bounds.
For \eqref{eq:reach}, if the absolute product is at least
$2^{-n}$, each factor is at least $2^{-n}$ divided by a
polynomial in the total input weight, by the other factors'
mass bounds. This gives the requisite polynomial bound on
each output weight. Absolute convergence gives functoriality.
The action commutes with the $A$-action on the passive variable.

Write $R_q=\mathscr D_q(-,\mathbf p)$. Changing variables
in the derived coend now gives
\[
 D^{\otimes q}\otL_{\mathscr P}s_M
 \simeq R_q\otL_{\mathscr P_q}H
 \simeq R_q\otL_{\mathscr D_q}H
 \simeq H(\mathbf p)=A .
\]
The middle equivalence uses the homological epimorphism of
Section~\ref{sec:lin} in each variable. More explicitly, the
comparison inserts $\mathscr D_q\otL_{\mathscr P_q}\mathscr D_q$
and contracts it by composition. This contraction is the
external tensor product of $q$ equivalences by the two-sided
bar and the diagonal property of realization over a field.
The last equivalence is Yoneda again. The unit of Kan
extension sends a family to its pushforward along the diagonal
$X\to X^q$. Contracting with the $q$ rows $a_i$ gives precisely
the displayed moment, including its normalization.
\end{proof}

\begin{proposition}\label{prop:graph}
The Hochschild homology $\HH(\mathscr G;\mathscr N_A)$ is concentrated
in degree zero and is a free $A$-module of rank one there.
\end{proposition}
\begin{proof}
For a string of maps in $P$
\[
 \gamma=(X_0\xrightarrow{f_1}X_1\longrightarrow\cdots
                   \xrightarrow{f_p} X_p),\qquad f=f_p\cdots f_1 ,
\]
write $f=\id$ when $p=0$. There is a first-quadrant bicomplex computing
the indicated Hochschild homology. Here we use the unnormalized bar. Its term in bidegree $(p,q)$ is
\begin{equation}\label{eq:graphdouble}
 \bigoplus_\gamma \mathscr N_A(X_p,X_0)\otimes_\Q D_{X_p}^{\otimes_\Q q}.
\end{equation}
Its vertical differential on a summand is Hochschild for $D_{X_p}$
with the ordinary right action on the input of the matrix and the left
action through $f^*$ on its output. Horizontally one composes adjacent
arrows. The initial face postcomposes the coefficient by $[f_1]$, and
the final face precomposes it by $[f_p]$ and pulls the diagonal functions
back by $f_p$.

Here are details of the resolution. For each string take the free
$\mathscr G$-bimodules, evaluated at $(U,V)$,
\[
 \mathscr G(X_p,V)\otimes_\Q D_{X_p}^{\otimes q}
                         \otimes_\Q \mathscr G(U,X_0).
\]
Use the two-sided vertical bar differential over $D_{X_p}$, acting on
the last factor by $f^*$. For the first horizontal face multiply the
last factor on the left by $[f_1]$. For the last face multiply the
first factor on the right by $[f_p]$ and pull back the $q$ functions.
For the initial face use $f^*=f_1^*(f_p\cdots f_2)^*$ to
move a function through $[f_1]$. For the final face use
$a[f_p]=[f_p]f_p^*a$ on the first factor and the equality of the
composite pullbacks on the other end. Thus the horizontal faces
commute with both outer vertical faces and with all the inner ones.
Use the horizontal differential plus $(-1)^p$ times the vertical
one on the total complex. Vertical homology before taking the trace is concentrated
in degree zero since $\mathscr G(X_p,V)$ is free as a right $D_{X_p}$-module.
Writing $\Delta=\coprod_X D_X$, the remaining augmented row is the
relative bar resolution
$\mathscr G\otimes_\Delta\mathscr G^{\otimes_\Delta p}\otimes_\Delta
\mathscr G\to\mathscr G$. Indeed each inner string is free of rank one
over $D_{X_0}$ on the right with left action through $f^*$. Inserting
an identity contracts the augmented row. The total complex is therefore
a projective bimodule resolution, and tracing with $\mathscr N_A$ gives
\eqref{eq:graphdouble}.

\emph{Restriction to the graph.}
In each summand send a matrix $m$ to
\[
 r_\gamma(m)_{x,\nu}=m_{x,\nu;f(x)}
                                   \quad (x\in X_0,\ \nu\in M).
\]
To see the estimate, write $m=u b$ using \eqref{eq:uniform}.
For $J$ any Taylor moment in the column $f(x)$ of $b$ has
a polynomial bound in $w_{X_0}(x)$ by \eqref{eq:tame}.
Multiplication by $u_x$ absorbs every such bound, leaving
joint rapid decay. For $G$ the same argument with the mass
bound gives quasi-exponential decay in $w_{X_0}(x)$.
When $w_\nu$ is at most a fixed polynomial in this weight
we also have that decay in $w_\nu$ with a smaller exponent.
Above a sufficiently high polynomial bound use the uniform
output tail of $b$. Thus in both cases the result belongs
to $s(X_0\times M)$.
Filling the graph with such a family and setting all other
entries to zero gives a vertical section. Indeed divide the
family on the left by a positive diagonal retaining joint
decay. The resulting columns are bounded by the same
jointly decreasing family, which suffices for membership
in $\mathscr D_A$.

On the kernel choose an injective polynomially bounded label
$\ell:X_p\to\N$, possible by the ball bound. Use the vertical
Hochschild differential $b$ with the first face acting on the right.
Let $H_q$ insert $\ell$ after $j$ diagonal functions, summed over
$0\le j\le q$ with signs $(-1)^j$. Adjacent internal faces cancel
because $\ell$ is central, and the two end terms give
\[
 (bH+Hb)(m)_{x,\nu;y}=\big(\ell(y)-\ell(f(x))\big)m_{x,\nu;y},
\]
with the diagonal tensor slots unchanged. Off the graph the multiplier
is a nonzero integer. Entrywise division has absolute multiplier at
most one, preserves $\mathscr N_A$ and commutes with both diagonal
actions. Composing this division with $H$ therefore contracts the
vertical kernel. Here the kernel after tensoring really is the
off-graph coefficient space tensored with the remaining
diagonal functions, since all tensors are over a field.
We divide a matrix in the \emph{coefficient} slot and
do not form an infinite sum in an algebraic tensor product.
The label can be chosen separately for each summand.

The restrictions themselves commute with the horizontal faces. For
example the initial face adds $m_{x,\nu;f(x)}$ over each fiber of $f_1$,
which is absolutely convergent. The last face substitutes $f_p$ in the
input. Thus the graph projection is a map of bicomplexes and a
quasi-isomorphism on totals by the vertical-first spectral
sequence. The contracting operators themselves need not be
horizontal maps. The new $(p,q)$-term is
\[
 \bigoplus_{\gamma} s(X_0\times M)\otimes_\Q D_{X_p}^{\otimes_\Q q}.
\]
For fixed $q$ the horizontal differential is precisely the two-sided
bar differential for \eqref{eq:moments}. Hence horizontal homology is
one copy of $A$ in degree zero and zero elsewhere.
On this column every vertical Hochschild face acts as the identity,
by the moment formula, including the two endpoint faces.
The differential in degree $q>0$ is therefore $\sum_{i=0}^q(-1)^i$,
giving the asserted result.
\end{proof}

\begin{corollary}\label{cor:constant}
The trace gives an equivalence
$\HH(\mathscr D;\mathscr N_A)\simeq A[0]$.
\end{corollary}
\begin{proof}
By \eqref{eq:retract} this is an $A$-linear retract of $A[0]$.
The trace $\big(\sum_x m_{x,\nu;x}\big)_\nu$ is
defined by the preceding graph estimate for the identity.
It is cyclic against a constant matrix $b\in\mathscr D$.
In fact the product of the entrywise absolute values of
the two matrices again belongs to the coefficient ideal
by the ideal property and \eqref{eq:uniform}. Its identity
graph estimate proves absolute convergence of the diagonal
sum, so the double sum may be interchanged. The trace is split by the one-point
object with coefficient in $A$. Thus the composite of the
retraction with trace is a split surjection $A\to A$, hence
invertible. Both maps are therefore isomorphisms.
\end{proof}

\section{The diagonal and the trace on forms}\label{sec:diagonal}

Set $\mathscr E=\mathscr D_A$ and $P_2=\mathscr E\otL_{\mathscr D}
\mathscr E$. There is a concrete model
\begin{equation}\label{eq:twoM}
 P_2(X,Y)=\mathscr D(X,Y\times M\times M).
\end{equation}
Indeed $\mathscr E(-,Y)$ restricted to $\mathscr D$ is representable
at $Y\times M$. Derived Yoneda gives
$\mathscr E(X,Y\times M)$, which is the displayed expression.
In this description the left and right actions use their respective
Taylor variables, denoted $s_1,\ldots,s_d$ and $t_1,\ldots,t_d$.
For example an elementary composite with middle object $U$
sends a pair $a\in\mathscr E(U,Y)$, $b\in\mathscr E(X,U)$
to the matrix with entries
\[
           \sum_{v\in U}a_{y,\alpha;v}\,b_{v,\beta;x}
\]
in the slots $s^\alpha t^\beta$. This is precisely composition
in $\mathscr D$ with the second Taylor index held fixed.
Conversely take $U=Y\times M$ and for $a$ take the identity
matrix on $Y\times M$ considered as such a Taylor arrow.
Every matrix in \eqref{eq:twoM} is obtained this way. Thus
composition to $\mathscr E$ sets $s=t$. In particular this is an
ordinary bimodule in degree zero. Formula \eqref{eq:twoM} is a
consequence of representability for discrete modules.

\begin{lemma}\label{lem:koszul}
The Koszul complex on $s_i-t_i$, $1\le i\le d$, with terms copies of
$P_2$, augmented by composition, resolves the diagonal
$\mathscr E$ as an $\mathscr E$-bimodule.
\end{lemma}
\begin{proof}
For one pair of variables split evaluation at $s=t$ by using
the $t$ variable only, and use the operator
\[
 \frac{s^a t^b-t^{a+b}}{s-t}=
                         \sum_{j=0}^{a-1}s^{a-1-j}t^{b+j}.
\]
It has at most $a$ summands of no greater total weight. Applied
columnwise in \eqref{eq:twoM}, it loses at most one additional
power of the total output weight. This preserves the defining
estimates. Indeed the difference quotient itself is the
matrix of a polynomially bounded number of unit coefficients
at polynomially bounded outputs, with finite integral columns.
Hence it acts by composition for both types, as do the
evaluation and splitting matrices.
The difference quotient $Q$ satisfies $(s-t)Q=1-\iota\,{\rm ev}$
and $Q(s-t)=1$ by the monomial identities, extended by absolute
convergence. Thus multiplication is injective and has the specified
cokernel. The operators commute with the other pairs of variables.
Iterating proves exactness objectwise. Evaluation is the bimodule
augmentation, and the differentials are bimodule maps by centrality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace}]
Replace each term $P_2$ by the two-sided bar
$\operatorname{Bar}(\mathscr E,\mathscr D,\mathscr E)$.
This is a complex of free bimodules, with the usual object indices
and rational vector spaces of middle arrows. It resolves $P_2$
by \eqref{eq:twoM}. The differences in the Koszul differential lift
to strictly commuting differences on the two outer factors, compatible
with augmentation. The resulting first-quadrant total complex is a
projective bimodule resolution by Lemma~\ref{lem:koszul}.

After taking the trace with $\mathscr N_A$, the outer bar factors
are absorbed into the two actions on the coefficient. The differences
act by zero already on chains, since multiplication by $z_i$ on either
side of a coefficient shifts the same Taylor index. The bar direction
is the Hochschild complex of $\mathscr D$ with coefficients in
$\mathscr N_A$. Consequently
\[
 \HH_q(\mathscr E;\mathscr N_A)
 \cong\!\!\bigoplus_{a+b=q}
 \HH_b(\mathscr D;\mathscr N_A)\otimes_\Q\bigwedge\nolimits^a\Q^d
 \cong A^{\binom{d}{q}}
\]
by Corollary~\ref{cor:constant}. These identifications are $A$-linear
through the coefficient, so Proposition~\ref{prop:reduceL} gives
the same conclusion for $L_\R$.

It remains to identify the actual comparison. In the corner of a
fixed matrix unit $e=e_{11}$, the alternating sum
\[
 \sum_{\sigma\in S_q}\operatorname{sgn}(\sigma)
 (e f,e z_{i_{\sigma(1)}},\ldots,e z_{i_{\sigma(q)}})
 \qquad(f\in A,\quad i_1<\cdots<i_q)
\]
is a Hochschild cycle by commutativity in the corner. Its image
under \eqref{eq:hkr} is $f\,dz_{i_1}\wedge\cdots\wedge dz_{i_q}$.
This includes $q=0$. The chain map is $A$-linear for
the action on the first tensor slot, since that slot is
undifferentiated. Hence the map on homology is a surjection
of finite free $A$-modules of equal rank. Its determinant is a unit
since the map splits. This proves the real calculation
\eqref{eq:Ltrace}, and the one-basis reduction proves the assertion
over $\C$. A quasi-isomorphism on underlying chains detects an
equivalence of mixed complexes.
\end{proof}

In particular the Hochschild calculation also holds on taking the
filtered colimits in \eqref{eq:germcolim}. Such colimits commute
with the Hochschild construction. The passage to homotopy fixed
points in Section~\ref{sec:betti} was made after sheafification.

\subsection{The scalar corner and its normalization}
For the sheaf assertion, the relative formula for open sets
is natural by the chain rule. It gives the stated equivalence
of circle spectra by the germ calculation. Precomposing with
the scalar rank-one functor gives the ordinary normalized map
on scalar tensors. Here the corner is nonunital as a map
to the ambient operator ring, so we give the comparison.
For a germ or a product of Section~\ref{sec:input} put
$C_0=\osh(S)$ and let $e$ be the constant rank-one projection.
Use the unital map of pairs
\[
   (\Q\times C_0,\,0\times C_0)\longrightarrow (B(S),I(S)),
       \qquad(t,f)\longmapsto t(1-e)+fe .
\]
The second summand maps on module categories by sending
the free generator to $eB(S)$. Its extension to the quotient
is zero with the canonical trivialization. Hence the induced
map to the relative invariant is precisely the one from
the free line of Proposition~\ref{prop:germcat}, by the split
product on the source and the kernel inclusion on the target.
For underlying Hochschild homology the inclusion of
nonunital chains in this second summand realizes the
identification with the source relative theory. One may
use Section~\ref{sec:excision-map}, or project to the second
factor, where that inclusion becomes the identity. The
resulting map on tensors inserts $e$ in each slot. Its
differential is zero and its trace is one.
The homology of the scalar corner surjects on each stalk by
the alternating cycles. The shuffle product on these cycles
is exterior product after the normalization. More generally,
on products of chains of degrees $p,q$ the signed shuffles
give $\binom{p+q}{p}$ equal exterior terms before division by
$(p+q)!$. The corner is monoidal by extension to the free
line, so this calculates the product on $\pi_*\tsh$.

We use the convention in which inner faces of group chains
multiply $g_j g_{j+1}$. A scalar loop $f$ maps on underlying
Hochschild chains to $f^{-1}\otimes f$, giving $d\log f$.
Here are details for this convention.
On ordinary groupoids $\mathcal G$ use the nerve of strings
$x_0\xleftarrow{g_1}x_1\leftarrow\cdots
\xleftarrow{g_n}x_n$, so the edge labeled by the matrix $g$
gives $[g]$ in the group bar convention. The opposite nerve
represents the same groupoid, using inversion. Concretely
the arrow in the forward nerve of the representable family
is then the isomorphism induced by $g^{-1}$. We use this
convention also in Section~\ref{sec:det}, taking the
determinant of the matrix labeling the group bar edge.
Reversing all loop parametrizations would change both
the identification of $K_1$ and the boundary sign.

Take the free spectral category $\mathbb S[\mathcal G]$ and
its perfect right modules. The representable family defines
a natural map from the suspension spectrum of the groupoid,
with a disjoint basepoint, into that $K$-theory. Its
composite with underlying trace is computed by closing the
string with the inverse of its composite, giving
\[
            ((g_1\cdots g_n)^{-1},g_1,\ldots,g_n)
\]
in the cyclic nerve. To check this, the displayed prescription
commutes with faces and degeneracies, hence gives a natural
map to the underlying cyclic realization, identified with
$\TT$ by Morita invariance \cite[\S10.1]{BGT}. Both constructions
are natural on groupoids with equivalences inverted. The
source functor to spaces before suspension is represented
by the one-point groupoid. By Yoneda and the suspension
adjunction, comparison up to homotopy therefore reduces to
the value at the point. Both give the unit there, also after
rationalizing the target. Taking a one-object groupoid and
applying extension to a scalar line with its action proves
the asserted loop formula. This completes the proof of
\ref{it:hkr} and hence of Proposition~\ref{prop:inputs}.
\section{The trace relative to analytic coefficients}
\label{sec:rel}

There are two natural targets for the continuous trace. We compare
them to specify the map even if one starts with the relative
categorical formulation. Write $\mathbf1=P_\C$ and
$\Gamma_{\dcat}=\mathrm{Map}_{\dcat}(\mathbf1,-)$, using mapping spectra.
In this section $S$ is a germ or a closed polydisc as in
Proposition~\ref{prop:germcat}, $R=\mathcal O(S)$ and
$\mathcal C_S=\operatorname{Mod}_R(\dcat)$.

\begin{theorem}\label{thm:relative}
The base-change map of circle spectra
\begin{equation}\label{eq:relative}
 \mathrm{THH}^{\rm cont}(\mathcal C_S)
   \longrightarrow
 \Gamma_{\dcat}\,\HH(\mathcal C_S/\dcat)
\end{equation}
is an equivalence. Here on the right one takes the categorical
trace of the identity relative to $\dcat$. The same result holds
for the sheaves obtained from these local theories. Thus using
the trace relative to $\dcat$ in the square of
Theorem~\ref{thm:kill} gives a cartesian square as well.
\end{theorem}

\subsection{The circle action on the internal bar}\label{sec:internalcircle}
There is a distinction between knowing the underlying trace
of a module category and identifying its action by the circle.
We give the comparison we need, including the case of
coefficients that are not compactly generated.

\begin{lemma}\label{lem:internalcircle}
Let $\mathcal V$ be a presentable stable $\Q$-linear symmetric
monoidal category with tensor preserving colimits in each
variable. For a commutative algebra $A$ in $\mathcal V$ there
is a natural equivalence of commutative algebras with circle
action
\[
    F_{\mathcal V}(A)=S^1\odot A \ \xrightarrow{\ \sim\ }\
    \Phi_{\mathcal V}(A)=
       \HH(\operatorname{Mod}_A(\mathcal V)/\mathcal V).
\]
On the left $\odot$ denotes copower by a space in commutative
algebras. On the right use the categorical trace. The map
from $A$ at the identity of the circle corresponds to the
trace of the action of $A$ on the free line. The equivalence
is compatible with symmetric monoidal colimit-preserving
change of coefficients.
\end{lemma}
\begin{proof}
The source is the free circle object on $A$ in commutative
algebras, with translation action. It is also the internal
cyclic bar. The cyclic representable at $[0]$ has $q+1$
elements in degree $q$ and realizes to the circle with
translation. Copowering $A$ by this cyclic set gives
$q+1$ coproduct factors, faces by multiplication,
degeneracies by units and the cyclic permutation.
Coproducts of commutative algebras are tensor products,
and forgetting to $\mathcal V$ preserves realization.

\emph{The comparison.}
Write $\mathcal M_A=\operatorname{Mod}_A(\mathcal V)$ and
$P_A\dashv U_A$ for free module and forgetful functors.
These and extension-restriction for algebra maps are
adjunctions of continuous $\mathcal V$-linear functors.
Duality of $\mathcal M_A$ relative to $\mathcal V$ uses
left modules as dual, with regular bimodule and balanced
tensor for coevaluation and evaluation. The triangle
identities reduce to the two unit identities for balanced
tensor. The module formula
\[
  \mathcal M_A\otimes_{\mathcal V}\mathcal M_B
       \simeq\mathcal M_{A\otimes B}
\]
and its version with changed coefficients follow by the
free module bar. Indeed a continuous linear functor out
of modules is determined by the image of the free line
with its algebra action. The inverse uses balanced tensor.
In two variables the data are two commuting actions.

Use the following morphism of endomorphisms in
\cite[Definition 2.9]{HSS}.
\[
       (\mathcal V,A\otimes-)
       \xrightarrow{\ (P_A,\,\mathrm{mult})\ }
       (\mathcal M_A,\id).
\]
Its comparison $P_A(A\otimes-)\to P_A(-)$ multiplies the
two algebra factors. This is a monoidal natural family.
For an algebra map use the map of coefficient endofunctors
on the left and extension of scalars on the right. The
commutation is the multiplication identity of the algebra
map. For any finite tensor product the module formula above
takes the tensor of free functors and their comparison
cells to the free functor and multiplication for the
product algebra. The compatibilities are those of the
same tensor, unit and multiplication maps in every arity.
The symmetric monoidal trace therefore gives a natural
map of underlying commutative algebras $A\to\Phi_{\mathcal V}(A)$.
The target algebra here uses the multiplication of module
categories given by tensor over $A$. On the bar the map is
the zero-simplex, by inserting the free-forgetful unit and
then multiplying. Equivalently it takes $a$ to the class
of multiplication by $a$ on the free line. The free circle
adjunction gives the displayed comparison. All steps commute
with change of coefficients. Indeed extension on category
modules preserves the indicated free objects and adjunctions,
and the circle trace is natural in the monoidal two-category
by \cite[Theorem 2.14]{HSS}.

\emph{Realizations.}
Both functors preserve sifted colimits in $A$. We detail
this for the target to specify the functoriality needed.
For a fixed category its underlying trace with coefficients
in a variable endofunctor preserves colimits by the formula
using evaluation and coevaluation. Resolve $\id_{\mathcal M_A}$
by the augmented free module bar with term $(P_A U_A)^{q+1}$.
After $U_A$ it has an extra degeneracy. By cyclicity,
tracing the term gives
\[
  \operatorname{Tr}_{\mathcal M_A}((P_A U_A)^{q+1})
      \simeq \operatorname{Tr}_{\mathcal V}((U_A P_A)^{q+1})
      \simeq A^{\otimes(q+1)},
\]
with traces relative to $\mathcal V$. For extension $L$ along
$\alpha:A\to B$, use $LP_A=P_B$ and $U_A\to U_B L$ from
the adjunction unit. They give a map of the resolved
endomorphisms over $L$. Faces and degeneracies commute by
compatibility with the counit and unit. On rotation this
map uses $\alpha$ on every factor. Explicitly, write a term
as $P_A(A^{\otimes q}\otimes-)U_A$. On the middle $q$
factors the comparison is $\alpha^{\otimes q}$. On closing
the two outside functors it is
$U_A P_A\to U_B L P_A=U_B P_B$, since the inserted
extension-restriction unit and counit cancel by the triangle
identity. One can make this rotation as a square in the endomorphism
category. Put $H_A=(A^{\otimes q}\otimes-)U_A$. The morphism
\[
    (\mathcal V,H_A P_A)\xrightarrow{(P_A,\id)}
                    (\mathcal M_A,P_A H_A)
\]
induces the cyclicity equivalence on traces by the two
triangle identities for $P_A\dashv U_A$. It commutes with
the change to $B$ by $LP_A=P_B$ and $H_A\to H_B L$
as above. The units for successive extensions compose,
so these are natural identifications. Thus the underlying
functor is the realization of the usual bar, with each
term preserving sifted colimits. Equivalences in the target
are detected on underlying objects.

\emph{Reduction to one polynomial variable.}
First use $\mathcal V=D(\Q)$ and $A=\Q[t]$. On the left
the free commutative algebra formula gives
$\mathrm{Sym}_{\Q}(C_*(S^1;\Q))$. Its homology is
$\Q[t]\otimes\bigwedge(\epsilon t)$ with $\epsilon$ the
fundamental class operator. On the right, for these
compactly generated module categories, the categorical
circle is the usual one by
\cite[Proposition 4.24 and Remark 6.12]{HSS}, with
$\operatorname{Perf}(\Q)$ as small rigid coefficients.
Here inclusion of the free generator in perfect modules
induces the usual cyclic bar equivalence. It is a cyclic
map and is an equivalence on underlying bars by Morita
invariance. Concretely the evaluation from the tensor of
the represented module and its dual over $A$ to the
perfect-category diagonal is an equivalence on the generator,
hence on its thick closure by exactness in both variables.
Rotating these bimodules proves the claim on bars.
The homology is $A,A\,dt$ in degrees zero and one by the
single diagonal relation, and the fundamental class acts
by differentiation up to orientation by \cite[Theorem 2.3]{Hoy}.
On both sides this operation from degree zero is onto degree
one with kernel the constants. The comparison is the identity
in degree zero by the free line calculation. Equivariance
now proves equivalence. Tensoring gives the assertion on
free algebras on every finite-dimensional rational vector
space in degree zero. Indeed both functors take the
coproduct of algebras to the tensor product, with comparison
given by the coproduct of the individual maps.

For clarity the remaining reduction can be made inside
symmetric sequences. Take
$\mathcal W=\prod_{n\ge0} D(\Q[\Sigma_n])$ with the tensor
given by summing induction from $\Sigma_i\times\Sigma_j$
in weight $i+j$, with its permutation symmetry. Let $x$
be $\Q$ in weight one. For each $V\in\mathcal V$ there is a
colimit-preserving symmetric monoidal evaluation carrying
$x$ to $V$, given by
\[
       (M_n)\longmapsto
          \bigoplus_{n\ge0}M_n\otimes^{\mathbf L}_{\Q[\Sigma_n]}
                                         V^{\otimes n}.
\]
This is monoidal by the induction formula for balanced
tensor, compatibly with block permutations and iterated
induction. The evaluations into $D(\Q)$ at $V=\Q^m$, $m\ge1$,
are jointly conservative. In weight $n$, use $m\ge n$.
The words permuting $n$ distinct basis vectors span a
regular summand of $(\Q^m)^{\otimes n}$, with complementary
span of all other words. Thus the vanishing of every
evaluation forces each $M_n$ to vanish, also for $n=0$.

Apply this to the cofiber of the comparison on the free
algebra on $x$ in $\mathcal W$. Change of coefficients
commutes with free algebras and the comparison, so the
polynomial case kills the cofiber. Evaluating in arbitrary
$\mathcal V$ proves the assertion on the free algebra on
every $V$. Finally every commutative algebra is the
realization of its simplicial free algebra resolution.
The underlying augmented simplicial object is split,
and the realization calculation finishes the proof.
\end{proof}

\subsection{Circle actions on diagrams of rings}\label{sec:circlecheck}
We record a separate check of naturality for the ring
diagrams. Use the categorical trace on small categories as in
\cite[Corollary 6.11 and Remark 6.12]{HSS}. The latter
remark identifies the circle on Hochschild homology with
the usual cyclic action, referring to
\cite[Proposition 4.2.1 and Example 4.2.2]{LurCob}. Here
is a way for the rational ring calculation to use that
identification of actions just on $\Q[t]$. It also explains
why the underlying simplicial bar suffices for several
naturality checks below.

On unital rational associative algebras the \emph{underlying}
categorical trace agrees naturally with the cyclic bar
with action forgotten. One can apply
\cite[Proposition 4.24]{HSS} using rational coefficients,
or use regular bimodule coevaluation and balanced tensor
evaluation for modules. The map on bars for extension of
scalars applies the algebra map to each factor. For a
direct verification, the free module resolution and the
rotation of its terms in the proof of
Lemma~\ref{lem:internalcircle} use only associativity for
this underlying statement. Computing absolutely gives the
same bars, since tensors of rational spectra over the
sphere are tensors over $H\Q$.

Restrict this underlying functor $F$ first to free
associative algebras $A=\Q\langle V\rangle$ on sets,
allowing \emph{all} unital algebra homomorphisms between
them. There $F$ has homology only in degrees zero and one.
In fact the diagonal has the free bimodule resolution
\[
 A\otimes_\Q\Q[V]\otimes_\Q A
       \longrightarrow A\otimes_\Q A\longrightarrow A,
 \qquad b\otimes v\otimes c\longmapsto bv\otimes c-b\otimes vc .
\]
For each word the first differential is the boundary
on the interval of cuts of the word. In the functor
category, with its objectwise $t$-structure, the space
$\operatorname{Aut}(F)$ is therefore $1$-truncated, and
\[
       \pi_1(\operatorname{Aut}(F),\id)=
                \operatorname{Nat}(\pi_0 F,\pi_1 F).
\]
Indeed maps from $\Sigma F$ to $F$ up to homotopy use just
the bottom group of the source and top group of the target,
and the higher shifts are orthogonal. Thus two circle
actions on this fixed functor agree up to equivalence
over the underlying functor if their fundamental class
operators agree naturally. To see this, classify actions
by pointed maps $BS^1\to B\operatorname{Aut}(F)$. These
factor through the simply connected cover, which is
$K(\pi_1\operatorname{Aut}(F),2)$. Since $BS^1=K(\Z,2)$,
the pointed homotopy class is detected on $\pi_2$.
This is precisely the operation of the fundamental class.

Each element of $\HH_0(A/\Q)$ is represented by an
$a\in A$, so is the image of $t$ under a homomorphism
$\Q[t]\to A$. It suffices to compare the operators on
$t$. Here the cited circle identification for $\Q[t]$
gives the same operator, taking $t$ to $dt$ in the
orientation of \cite[Theorem 2.3]{Hoy}. Hence the two
actions agree on the free diagram. Resolve any discrete
algebra by the functorial simplicial free algebra resolution
for the adjunction between sets and unital rational
algebras. Its underlying augmented
simplicial set is split. Both underlying Hochschild functors
commute with this realization by the bar and the sifted
diagonal. Thus the equivariant equivalence extends to
all these algebras and their maps. Applying the same
argument to a simplicial algebra gives the comparison
on its realization and its cocone maps. Here the assertion
about preserving these realizations of the underlying
bars follows also for the categorical trace from the
same free module resolution of the identity functor.
This argument concerns naturality of the circle spectra.
The commutative algebra comparison with differential
forms is proved separately in Section~\ref{sec:wedge}.

\subsection{Construction and computation}
\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Use the functorial circle-equivariant trace for dualizable objects
and maps with right adjoints \cite[Theorem 2.14 and Remark 2.17]{HSS}.
For the absolute trace this agrees on the categories used here
with continuous $\mathrm{THH}$. Indeed on module categories of
discrete rings the trace is the Hochschild bar with its cyclic
action \cite[Proposition 4.24 and Remark 6.12]{HSS}.
For the kernel presentation of Proposition~\ref{prop:germcat}
the localization theorem for traces \cite[Theorem 3.4]{HSS}
then identifies the two traces by taking the same fiber.
Its hypotheses hold in presentable stable categories with
colimit-preserving functors. The adjoints for the inclusion and
quotient are continuous, the unit and counit of full faithfulness
are invertible, and the triangle of endofunctors is tensoring
with $I(S)\to B(S)\to B(S)/I(S)$.

Here and in the compact argument below there is a point
about the nullhomotopy in this use of localization.
Write $X\xrightarrow{i}Y\xrightarrow{p}Z$ for the categories.
For identity endofunctors the circle-equivariant square
uses the zero category as its fourth vertex. After forgetting
the circle it gives the nullhomotopy of \cite[(3.3)]{HSS},
which goes instead through $(Y,0)$ in the category of
endomorphisms. To see this, factor the path through $(Y,0)$ as
\[
 (X,\id)\longrightarrow(X,0)\xrightarrow{i}(Y,0)
                                  \xrightarrow{p}(Z,\id).
\]
All comparison cells here are zero. The trace of $(X,0)$
as well as that of $(Y,0)$ is zero, so inserting the first
zero endomorphism gives the same nullhomotopy. From $(X,0)$
to $(Z,\id)$ the composite has underlying functor $pi=0$
and factors through the zero category. Substituting this
factorization leaves the traced homotopy unchanged, since
the space of factorizations of the zero morphism in question
through the zero category, including the comparison to the
composite, is contractible. This gives the asserted square.
Consequently the equivariant square is cartesian, as this
can be tested on underlying spectra. The verification applies
also in the relative linear category.

Now $\mathcal C_S$ is dualizable over $\dcat$, and the action
$\dcat\otimes\mathcal C_S\to\mathcal C_S$ has a continuous
$\dcat$-linear right adjoint, by rigidity and
\cite[Proposition 1.12]{EL}. Base change for traces followed by
this action gives
\[
 \mathbf1\otimes\mathrm{THH}^{\rm cont}(\mathcal C_S)
 \simeq\HH(\dcat\otimes\mathcal C_S/\dcat)
 \longrightarrow\HH(\mathcal C_S/\dcat).
\]
The tensor on categories here is over spectra. This is the
base-change construction for traces, with the action in place
of multiplication. Taking its
adjoint gives \eqref{eq:relative}, naturally in all the restriction
functors. Only its underlying map needs to be tested for equivalence.

The relative trace is computed internally by
\begin{equation}\label{eq:internal}
 R\otL_{R\otimes_{\rm H} R}R .
\end{equation}
Indeed the dual of right modules is left modules, the coevaluation
is the regular bimodule and evaluation is balanced tensor. The bar computes the underlying trace naturally, as in
Lemma~\ref{lem:internalcircle}. That lemma also identifies
the circle action via the free circle object. For the next
calculation we use only the underlying Hochschild bar
$R^{\otimes_{\rm H}(q+1)}$ and its functoriality.
The functor $\Gamma_{\dcat}$ preserves colimits by compactness of
$\mathbf1$. In each bar degree its value is the ordinary algebra of
scalar germs on $S^{q+1}$, by the tensor product of the Hilbert
series spaces and cofinality of equal radii. These terms are in
degree zero. Multiplication corresponds to setting two variables
equal.

We give two descriptions of the resulting homology. First, resolve
the diagonal over $R\otimes_{\rm H}R$ by the Koszul complex on the
differences of corresponding coordinates. The free resolution is
exact after augmentation in $\dcat$. One may check this by the
inclusion in $D(B)$, on the underlying $H^\vee$-valued germ
series. The difference quotient of Lemma~\ref{lem:koszul} works
unchanged after shrinking the radius. Equivalently it is ordinary
holomorphic division with remainder along each coordinate diagonal.
After tensoring over the two copies the Koszul differential is zero.
Hence the homology after applying $\Gamma_{\dcat}$ is free over
$R_0=\mathcal O^{\rm sc}(S)$ of rank $\binom dq$ in degree $q$.
Second, on the resulting bar of scalar functions on $S^{q+1}$,
differentiate once in each of the last $q$ variables, restrict
to the diagonal, wedge in order and divide by $q!$. This gives
the analytic Hochschild map to $\Omega^q_{\rm hol}(S)$.
The Hochschild boundary cancels by the product rule. One may
check on polynomials and extend by convergent series on smaller
polydiscs. Alternating coordinate tensors as in
Section~\ref{sec:diagonal} show surjectivity. The free rank
calculation makes this map an isomorphism on homology.

To identify the comparison on these groups, precompose
\eqref{eq:relative} with $\mathrm{THH}(R_0)$ via the rank-one
module. Under the adjunction this is the trace of
\[
 \dcat\otimes D(R_0)\longrightarrow\mathcal C_S .
\]
The latter is extension along the algebra map
$\mathbf1\otimes H R_0\to R$ adjoint to the scalar sections,
where $H R_0$ is the Eilenberg--Mac Lane ring spectrum.
Indeed the free generator goes to the free $R$-module with the
specified $R_0$-action. Thus on the bar description the composite
takes $f_0\otimes\cdots\otimes f_q$ to the function
$\prod_{j=0}^q f_j(z^{(j)})$ in independent variables. To see
naturality directly, extension is represented by the target algebra
as a bimodule, with unit the algebra map and counit multiplication.
Inserting these in the two-sided bar trace applies the algebra map
to each factor, by the bar balancing relations. The analytic
Hochschild map above therefore gives exactly
$f_0\,df_1\wedge\cdots\wedge df_q/q!$.

On the absolute side the same composite to forms by
\eqref{eq:hkr} gives this formula, since the matrix projection is
constant of trace one. The map from $\HH_q(R_0/\Q)$ onto these
forms is surjective by the alternating tensors. Its factorization
through the absolute trace already gives an isomorphism from that
trace to forms, by Theorem~\ref{thm:trace} and filtered colimits.
It follows that \eqref{eq:relative} is itself an isomorphism in
all degrees. This proves the circle-equivariant equivalence. The
assertion about sheaves follows on germs. Taking the trace through
the relative target and then homotopifying now gives the same
comparison square up to equivalence.
\end{proof}

The comparison in \eqref{eq:relative} is constructed with the
circle action before testing it on homology. Thus the argument
does not infer an equivariant homotopy between arbitrary maps
from agreement of their graded groups.
\subsection{The relative trace on compact sets}\label{sec:relglue}
We give the promised gluing detail for
Theorem~\ref{thm:relative}. In particular this identifies the
categorical trace on a compact manifold, including the map to it.

\begin{corollary}\label{cor:relcompact}
For every compact subset $L\subset X$, the base-change map
\[
 \mathrm{THH}^{\rm cont}(\rcat(L))
      \longrightarrow\Gamma_{\dcat}\HH(\rcat(L)/\dcat)
\]
is an equivalence of circle spectra, natural in compact
restrictions. Both sides compute the sections of the circle sheaf
of Proposition~\ref{prop:inputs}\ref{it:hkr} along $L$.
\end{corollary}
\begin{proof}
Use the same action construction as in \eqref{eq:relative}.
We justify the absolute trace comparison also for these large
categories. Apply the categorical localization theorem
\cite[Theorem 3.4]{HSS} to the functorial Calkin sequence
in the proof of \cite[Theorem 8.10]{E}. The middle and last
categories are compactly generated, where the absolute trace
is ordinary $\mathrm{THH}$ by \cite[\S4.5 and Remark 6.12]{HSS}.
The right adjoints in this sequence are continuous, and the
endomorphism triangle is the localization triangle. Taking the
fiber identifies the categorical absolute trace naturally with
continuous $\mathrm{THH}$.

Both sides of the displayed map satisfy finite closed excision
on compact subsets. For the left this is Lemma~\ref{lem:compact}.
For the right take the localization at a closed subset $L_1\subset L$.
The quotient is restriction, with fully faithful right adjoint
direct image. Its kernel is the module category on the open
complement extended by zero, with right adjoint to the inclusion
given by open restriction. These statements follow from the usual
open-closed triangle of sheaves, with the structure algebra restricted
by inverse image. The adjoints preserve colimits, as one checks on
stalks. The kernel is dualizable by retraction. All functors are
$\dcat$-linear with continuous $\dcat$-linear right adjoints by
\cite[Proposition 1.12]{EL}. Thus relative trace takes this
localization to a fiber sequence by \cite[Theorem 3.4]{HSS}.
If $L=L_1\cup L_2$, restriction identifies the open complements
in $L$ and $L_2$ of $L_1$ and $L_1\cap L_2$, respectively.
Comparison of fibers proves closed excision.

Work first in a coordinate chart. By \eqref{eq:affine} the
right side is computed by the internal Hochschild bar of $R_L$,
followed by $\Gamma_{\dcat}$. It commutes with shrinking compact
neighborhoods. Indeed $R_L$ has this continuity by the compact
description of sheaves, and tensor powers with a fixed finite
number of factors, realization and $\Gamma_{\dcat}$ all commute
with filtered colimits. This assertion only needs to be checked
after forgetting the circle action. It follows that the two
sides define sheaves on the chart via compact subsets. At a
stalk the comparison is \eqref{eq:relative} by cofinality of
polydiscs, so it is an equivalence on the chart and on all
its compact subsets. A finite cover of any $L$ by compact
pieces in coordinate charts and finite closed excision give
the general assertion.

The compatibility with holomorphic pullback on the manifold
site was checked on the absolute side in
Section~\ref{sec:compact}. The relative construction uses the
same extension of scalars and is natural for it by the
action description.
\end{proof}

\begin{corollary}\label{cor:noncompact}
The comparison of absolute with relative trace holds for
$\rcat(X)$ also when $X$ is noncompact. If $X$ has bounded
complex dimension, its continuous trace into circle homotopy
fixed points is the top map of
the square obtained by applying $R\Gamma_c(X;-)$ to
the square defining \eqref{eq:reg}, and the right arrow
there is the map to the circle Tate construction on
$\mathrm{THH}^{\rm cont}(\rcat(X))$.
\end{corollary}
\begin{proof}
For a relatively compact open $U$, apply open-closed localization
on the compact set $\overline U$ to the closed subset
$\overline U\setminus U$. Taking fibers in
Corollary~\ref{cor:relcompact} proves the comparison on $U$,
and extension by zero is the inclusion of this fiber.

Exhaust $X$ by increasing relatively compact opens $U_n$.
Write $j_n$ for the inclusions and $E_n=j_{n!}j_n^*$ for the
endofunctors on $\rcat(X)$. These are $\dcat$-linear. Their
counits exhibit $\id$ as their filtered colimit, as is seen on
stalks. For both absolute and relative categorical traces the
underlying trace with coefficients commutes with colimits of
endomorphisms of a fixed dualizable category. Indeed it is
evaluation composed with the endomorphism tensored with the
identity and with coevaluation, all using colimit-preserving
functors. Cyclicity gives
\[
 \mathrm{Tr}_{\rcat(X)}(E_n)
   \simeq \mathrm{Tr}_{\rcat(U_n)}(j_n^*j_{n!})
   \simeq \mathrm{Tr}_{\rcat(U_n)}(\id).
\]
These identifications take the transition maps to trace maps
of extension by zero. For $U_n\subset U_m$ write
$j_{n!}=j_{m!}k_!$. The transition contracts $k_!k^*$ by its
counit. After rotation the unit $\id\to k^*k_!$ is invertible,
so this is precisely the unit-counit formula for the trace map
\cite[\S2.1 and Definition 2.9]{HSS}. These identifications also
give the cone to the trace on $X$. Since $\Gamma_{\dcat}$ preserves
colimits, the comparison on $X$ follows by exhaustion. The
comparison itself is circle-equivariant.

Finally let $\dim_\C X\le d$. Compactly supported sections
preserve upper homological bounds. Use extension by zero to
the one-point compactification and sections, which preserve
coconnectivity. The tails of the negative cyclic complex of
$\tsh$ starting at $u^a$ have upper bound $d-2a$, by
Proposition~\ref{prop:inputs}\ref{it:hkr}. Thus the map from supported sections of
homotopy fixed points to homotopy fixed points of supported
sections is an equivalence. Indeed each finite approximation
using the finite free circle cells of $S^{2a-1}$ commutes with
the exact functor of supported sections, and the errors on
both sides have upper bound tending to $-\infty$. For the target
side one uses the same cell bound for any circle spectrum
bounded above by $d$. Homotopy orbits commute with supported
sections by colimit preservation. To check the actual norm arrow, on a compact $K$ use the
colimit of the sectionwise norm triangles over neighborhoods
of $K$. The orbit comparison is invertible by colimits
and the fixed point comparison by the same upper bounds.
For supports on a relatively compact open take the fiber
between its closure and boundary. This commutes with each
of the three exact functors in the norm triangle of spectra.
Now take the exhaustion colimit. Naturality of the norm
and the above fixed point and orbit comparisons identify
the third arrow with the map to Tate on supported sections. Naturality of
Theorem~\ref{thm:support} for the circle-equivariant trace
identifies the map as stated.
\end{proof}

\section{The product on the complexes of forms}
\label{sec:wedge}

We refine the multiplicative description in Theorem~\ref{main:comparison}.
In \eqref{eq:reg} the cyclic terms have intrinsic commutative
algebra structures. We now realize them by the usual wedge
product, with its higher coherences. The underlying calculation
in Section~\ref{sec:diagonal} alone would not justify this
refinement. We use the relative comparison of Section~\ref{sec:rel}.

\begin{theorem}\label{thm:wedge}
There is an equivalence of sheaves of commutative ring
spectra with circle action
\[
     \tsh\simeq(\Omega^\bullet_{\rm hol},0,d_{\rm hol},\wedge).
\]
It induces \eqref{eq:inputtrace} on homotopy sheaves.
In particular the main comparison can be taken with the
ordinary products on the two complexes in \eqref{eq:np}.
The weight filtration in Section~\ref{sec:kill} is
multiplicative and its rational splitting can be made
multiplicative.
\end{theorem}

\subsection{The Hopf algebra for the circle}
We detail the monoidal convention. In a presentable stable
$\Q$-linear category an action of the circle is a module
over $C_*(S^1;\Q)$ with Pontryagin multiplication. Indeed
the free action is tensoring by these chains, and the
augmented free action bar realizes to the object, as seen
after forgetting the action where it is split. When the
category is symmetric monoidal and tensor is bilinear and
preserves colimits in each variable, the tensor of actions
uses the diagonal on the group. We use the primitive exterior
Hopf algebra
\[
       \Lambda=\bigwedge\nolimits_\Q(\epsilon),\qquad
       |\epsilon|=1,\qquad
       \Delta\epsilon=\epsilon\otimes1+1\otimes\epsilon .
\]

Here is a way to check the identification including
coherences. Model the circle as $B\Z$ with addition.
For finite free abelian groups $L$ take normalized rational
chains on $BL$. There is a natural map
\[
   C_*(BL;\Q)\longrightarrow
                      \bigwedge\nolimits^\bullet_\Q(L\otimes\Q),
   \qquad [l_1|\cdots|l_n]\longmapsto
                    \frac{l_1\wedge\cdots\wedge l_n}{n!}.
\]
The target has zero differential. The bar faces cancel
by linearity, and degeneracies map to zero. The exterior
comparison in the first bar calculation of
Lemma~\ref{lem:controlled} shows that it is a
quasi-isomorphism. It respects external products for
$L\oplus L'$ by the shuffle formula. Each shuffle sign is
canceled by the wedge sign and the binomial count gives
the two factorials. These are the symmetric monoidal
comparison maps, since the normalized external shuffle is
associative, unital, symmetric and a quasi-isomorphism.
Consequently this is a monoidal natural equivalence after
passing to the derived category. Apply it to the addition,
diagonal, unit and inverse of $\Z$ in finite free abelian
groups under direct sum. This gives the Hopf identification
and all its compatibilities. Orient the generator so that
the induced mixed operator on cyclic chains is Connes'
operator, using \cite[Theorem 2.3]{Hoy}.

In particular a graded commutative algebra with zero
ordinary differential and a square-zero odd derivation of
degree one gives an algebra with circle action, the
derivation acting by $\epsilon$. We use this also internally
in $\dcat$ in the following specific situation. The terms
before shifting are finite sums of the flat $B$-modules
represented by Hilbert telescopes of Section~\ref{sec:model}.
Their ordinary Hilbert tensor computes the derived tensor
and is flat, by taking filtered colimits of tensor products
of projectives. Thus we can use graded objects with this
tensor, mapping them to the direct sums of their shifts
in $D(B)$. This is symmetric monoidal with the Koszul
symmetry. In detail the objects before shifting and their
tensor products have discrete mapping spaces between them,
so their tensor identities are those of modules. Tensor
with the graded shifts of the unit and distribute over
the sums. The shift signs are the usual chain complex
symmetry over $\Q$. This constructs the indicated algebras
and $\Lambda$-actions in $D(B)$ and hence in the full tensor
subcategory $\dcat$ when their terms belong to it.

\subsection{A free algebra with circle action}
For a closed coordinate polydisc $S$ of dimension $d$ or a
pointed germ put $R=\mathcal O(S)$ and $R_0=\osh(S)$ as
in Section~\ref{sec:rel}. Write $\Gamma=\Gamma_{\dcat}$.
There is an internal algebra of forms
\[
         \Omega_R=\bigoplus_{q=0}^d
                 (R\otimes_\C\bigwedge\nolimits^q\C^d)[q],
                   \qquad \epsilon=d_{\rm hol}.
\]
Here the basis is $dz_i$. Derivatives are maps of Hilbert
telescopes by the power series estimates after shrinking.
For instance in one coordinate the coefficient multiplier
$n$ is absorbed by the exponential restriction ratio.
The identities for products, pullbacks and the square of
the differential hold on all the tensor products by the
series formulas. Equivalently, check the bounded maps on
monomials on each larger polydisc and use density before
restriction. Thus this is a functorial algebra with circle
action by the preceding construction. The lax monoidal
functor $\Gamma$ gives the ordinary scalar forms with the
same product and derivation. Indeed before shifting,
evaluation on the unit takes the rank-one component, and
on scalar series the multiplication is the Cauchy product.
This also describes the coherences since the unshifted
terms and the tensor powers in the coefficient calculation
are flat modules in degree zero.

Use $F(R)=F_{\dcat}(R)$ and $\Phi(R)=\Phi_{\dcat}(R)$ of
Lemma~\ref{lem:internalcircle}. We have circle-equivariant
maps of commutative algebras
\begin{equation}\label{eq:freecircle}
 \Gamma\Phi(R)\ \longleftarrow\ \Gamma F(R)\
                        \longrightarrow\ \Gamma\Omega_R .
\end{equation}
The left map is an equivalence by that lemma. For the
right map extend the inclusion $R\to\Omega_R$ in degree
zero by the free circle adjunction.

The source of the right arrow has homotopy groups free
of rank $\binom dq$ in degree $q$ over $R_0$. Indeed on
forgetting the action, $F(R)$ is the pushout
$R\otL_{R\otimes_{\rm H}R}R$ by writing the circle as
two intervals glued at their endpoints. Take the identity
in the first interval, so the action of $R$ is through
the first copy in the pushout. Its underlying module is
computed by the same bar since realization is sifted.
Now apply the internal Koszul calculation of
Section~\ref{sec:rel}. The target has the same ranks.
The map is $R_0$-linear, contains the functions in its
image on homotopy, and contains $dz_i$ by equivariance
applied to $z_i$. Thus it is surjective and hence
invertible in each degree by equal finite ranks.

The comparison \eqref{eq:relative} to the left side of
\eqref{eq:freecircle} is itself a map of circle algebras.
Here are the product compatibilities. The absolute
categorical trace and continuous $\TT$ agree monoidally.
They agree on compactly generated categories, and their
underlying functors agree by the Calkin sequence as in
Corollary~\ref{cor:relcompact}. The uniqueness of the
extension of operations from Section~\ref{sec:input}
therefore applies. For the action construction in
Section~\ref{sec:rel}, the tensor of the two action
functors followed by relative multiplication agrees
with the action after absolute multiplication. Both
send external inputs $(V,M),(W,N)$ to
\[
          (V\otimes_{\rm H}W)\otimes_{\rm H}(M\otimes_R N).
\]
The comparison is the module balancing isomorphism, with
the same formula for any number of factors. In particular
it respects the unit and all permutations. The functors
to the relative tensor product used here are strongly
continuous by \cite[Remark 1.18(v)]{EL}. The symmetric
monoidal trace, then the lax monoidal adjunction to
$\Gamma$, give the asserted compatibility.

Use the maps on all closed polydiscs. They commute with
substitution, so taking limits on nested exhaustions of
open polydiscs and then sheaves gives the stated circle
algebra equivalence. For this passage, the underlying
spectra are the compact values of the corresponding
sheaves by Sections~\ref{sec:compact} and~\ref{sec:rel}
and by the holomorphic form calculation. Thus descent
also holds for the middle of \eqref{eq:freecircle},
by either arrow. On homotopy sheaves this equivalence
has the normalization of \eqref{eq:inputtrace} by the
same scalar tests and surjectivity. It is not necessary
to assert uniqueness of an equivariant lift of a map on
graded groups.

\subsection{Fixed points and the filtered product}
\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:wedge}]
We verify the product under the fixed point calculation.
The trivial $\Lambda$-module has the free resolution with
basis $e_n$ for $n\ge0$ and
\[
 |e_n|=2n,\quad de_n=-\epsilon e_{n-1},\quad e_{-1}=0,
 \qquad \Delta e_n=\sum_{a+b=n} e_a\otimes e_b.
\]
The augmentation takes $e_0$ to $1$. This is a counital
cocommutative coalgebra resolution, using diagonal action
on the tensor product. Indeed the two terms of the
primitive coproduct of $\epsilon$ differentiate the two
factors of the sum. Coassociativity follows by summing
over triples. Exactness is immediate by pairing $e_{n+1}$
with $\epsilon e_n$. The increasing free filtration computes
derived Hom by taking the limit over its finite stages.

Thus applying Hom into the mixed algebra gives columns
indexed by $u^n$ with differential $u d_{\rm hol}$ and
Cauchy product using exterior multiplication. More explicitly,
for a homogeneous map $f$ of degree $j$, the differential on
$e_n$ contributes
$(-1)^jf(\epsilon e_{n-1})=\epsilon f(e_{n-1})$ for $n>0$.
Each $e_a$ is even, so the diagonal contributes the ordinary
Cauchy signs in the product. This computes
the fixed point algebra. The diagonal used in this calculation
represents the diagonal of the trivial module via the
coalgebra augmentation, so the convolution gives the lax
monoidal structure on derived Hom from that module. In
sheaves one can first use finite stages, whose diagonals
land in the tensor square of the stage, then take the
limit with the bounds of Section~\ref{sec:betti}.

The Tate map is localization at $u$. Indeed $u$ acts
invertibly on the point Tate ring. In the resolution above,
the shift $e_n\mapsto e_{n-1}$ represents the cohomology
class of degree two of $BS^1$ dual to the suspension of
$\epsilon$. Indeed in the reduced bar of $\Lambda$ the
length-one generator is $[\epsilon]$. Orienting $\epsilon$
integrally gives the usual generator up to sign.
At a stalk the norm term is bounded below, being a
suspension of circle orbits of a connective spectrum.
Therefore it vanishes on inverting the degree $-2$ class.
For this argument give the norm term its module structure
as the fiber of the map of algebras. The lower bound alone
suffices to kill that fiber on localization. Localization of this
triangle gives the assertion. The localization of the
column model is the union of the shifted copies with
finitely many negative exponents allowed. This gives
the two rings of \eqref{eq:np}. The period can also
be read directly in this description. In degree one
on the annulus projection to underlying forms is
injective, and the scalar unit $w$ gives $dw/w$.
The argument of Lemma~\ref{lem:period} gives exactly
the same lattice.

Finally weights $p=q-j$ add under this product.
For the periodic forms the inclusion of the constants
in each weight is multiplicative and is a quasi-isomorphism
by the Poincar\'e lemma. Hence the filtration of this
term by weights at least $p$ agrees multiplicatively with
its $2p$-connective tower. For the Betti term use the
$2p$-connective tower of $\KU$ with its canonical products.
These products factor uniquely up to contractible choice
by connectivity of the tensor of the covers and the
universal property of connective truncation. This also
makes the character filtered. Taking the pullback at
each level gives the multiplicative filtration. In its
graded pieces the multiplication is induced by the period
lattices and the filtered wedge product on the two de Rham
terms, by exactness of successive cofibers on pullbacks.

Over $\Q$ choose the free Laurent algebra model of rational
$\KU$ used in Lemma~\ref{lem:period}. In the constant model
for periodic forms the map is represented by sending its
degree-two generator to $\lambda u^{-1}$, by freeness. This
identifies the towers multiplicatively with the sums in
weights at least $p$. The negative term already has this
grading. A direct sum of the weight pullbacks therefore
maps by a multiplicative equivalence to the rational
pullback, with the same statement at every filtration
level. Direct sums here commute with finite limits by
stability, and the degree bounds in Section~\ref{sec:kill}
justify the sum description on each chart. This proves
the last assertion.
\end{proof}

\section{The comparison for complex manifolds}\label{sec:conclusion}
We now return to $\Dan$ and take $I=J$. We spell out how the
operator calculation produces the analytic Chern character and
where supports enter the argument.

\begin{proof}[Proof of Theorem~\ref{main:comparison}]
First compute on the site of compact germs. For a closed
coordinate polydisc $D$ the identifications are
\[
\begin{aligned}
 \Kc\bigl(\QCoh_X(D)\bigr)
 &\simeq\Kc\bigl(\Mod_{\Odag(D)}(\Dan)\bigr)\\
 &\simeq\Kc\bigl(\mathcal R_J(D)\bigr)
 \simeq K(B(D),J(D)).
\end{aligned}
\]
The first two use Proposition~\ref{prop:qcohmodel}, including
the monoidal coefficient input. The last is
Proposition~\ref{prop:germcat}. The same identifications hold
for continuous $\TT$ with its circle action. They arise by
applying the invariants to a common diagram. Thus
Corollary~\ref{cor:anoper} transports the analytic trace to
the operator trace, and Theorem~\ref{thm:relative} identifies
the result with the trace relative to the analytic coefficients.

By Theorem~\ref{thm:kill} the square
\[
\begin{tikzcd}[column sep=4em,row sep=2.3em]
 \Kansh\ar[r]\ar[d] & \tsh^{hS^1}\ar[d]\\
 \underline{\KU}\ar[r,"\chi"'] & \tsh^{tS^1}
\end{tikzcd}
\]
is cartesian. Here the left map is the unit of homotopification
and the bottom map is the homotopification of the upper one.
In particular, the homotopy in the square is fixed by naturality.
Lemma~\ref{lem:period} identifies $\chi$ with the normalized
periodic character, up to the joint orientation convention for
Bott and $u$. By Theorem~\ref{thm:wedge}, the right side is the
map of commutative algebras of forms in \eqref{eq:introdel}.
This proves \eqref{eq:introlocal}, including its multiplicative
assertion.

For \textup{(ii)}, Proposition~\ref{prop:qcohmodel} and
Theorem~\ref{thm:support} prove dualizability and give both the
first equivalence of \eqref{eq:introglobal} and the circle-equivariant
equivalence $T_X\simeq R\Gamma_c(X;\tsh)$. Applying the exact functor
$R\Gamma_c(X;-)$ to the cartesian square gives the second equivalence
of \eqref{eq:introglobal}. For compact $X$ this functor is ordinary
derived sections.

For \textup{(iii)}, suppose $\dim_\C X\le d$. The tails starting
at $u^a$ in the negative cyclic complex have upper homological bound
$d-2a$. Using this bound for homotopy fixed points and the norm
triangle for the Tate construction, Corollary~\ref{cor:noncompact}
identifies the right column after taking supports with
$T_X^{hS^1}\to T_X^{tS^1}$ and the upper arrow with the continuous
Dennis trace. Substituting \eqref{eq:np} gives \eqref{eq:introcyclic}
and the stated square.

Finally, the filtration and its rational splitting in
Section~\ref{sec:kill} apply to $\Kansh$, by the multiplicative
comparison. On a finite-dimensional $X$, compactly supported
sections commute with rationalization by the compact exhaustion
and the finite cohomological dimension bound. Applying them to
the weight decomposition gives \eqref{eq:introcoh}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:germ}]
Use Corollary~\ref{cor:anoper} and pass to the stalk at $x$.
For the map to the zero-dimensional point the constant inclusion
splits evaluation. In the reduced square both Betti terms vanish.
The remaining negative cyclic complex has the closed forms in
positive degree as its homology by \eqref{eq:closedforms}.
Projection to the constant column is the underlying trace.
The point groups are \eqref{eq:coeff} for $I=J$.
\end{proof}

\subsection{Two consequences}
For $n\ge2$, let $E/n$ denote the cofiber of multiplication by $n$.
The two complexes of forms in \eqref{eq:introdel} vanish modulo
$n$. Hence
\[
                \Kan(X)/n\simeq R\Gamma_c(X;\underline{\KU/n}).
\]
For $X=\C^d$ the right side is $\Sigma^{-2d}\KU/n$ by one-point
compactification. More generally, for compact $X$ it is ordinary
topological $K$-cohomology with finite coefficients. The passage
to finite coefficients here is a finite cofiber operation, so
it commutes with taking supported sections.

As a second example let $X=\ppl(\C)$ and let
$\eta=[\mathcal O(1)]-1$. The projective-line formula identifies
the underlying $\Kan(*)$-module as
$\Kan(*)\oplus\Kan(*)\,\eta$. The exact sequence
$\mathcal O(-1)\to\mathcal O^{\oplus2}\to\mathcal O(1)$ gives
$[\mathcal O(1)]+[\mathcal O(-1)]=2$. Multiplying by
$[\mathcal O(1)]$ proves $\eta^2=0$. Consequently
\[
             K_*^{\an}(\ppl(\C))
               \cong K_*^{\an}(*)[\eta]/(\eta^2),\qquad |\eta|=0 .
\]
The image of $\eta$ on the Betti side is the reduced line class
used to fix the period. Thus this calculation also records the
normalization of the integral comparison.

\subsection{The map to Hodge classes}\label{sec:hodgeclasses}
Let $X$ be compact K\"ahler and $0\leq j\leq\dim_\C X$. Denote
the weight $j$ summand of $K_0^{\an}(X)\otimes\Q$ in
\eqref{eq:introcoh} by $K_{0,j}^{\an}(X)_\Q$. Write
$H^m_\C=H^m(X;\C)$ and $H^m_\Q(j)=(2\pi i)^jH^m(X;\Q)$.
There is a natural exact sequence
\[
 0\longrightarrow
 \frac{H^{2j-1}_\C}{F^j H^{2j-1}_\C+H^{2j-1}_\Q(j)}
 \longrightarrow K_{0,j}^{\an}(X)_\Q
 \longrightarrow H^{2j}_\Q(j)\cap H^{j,j}(X)
 \longrightarrow 0 .
\]
Indeed, degeneration of the Hodge--de Rham spectral sequence
identifies the hypercohomology of $\Omega^{\geq j}_{\rm hol}$
with the subspace $F^j$ of de Rham cohomology.
The long exact sequence of the Deligne pullback gives the
displayed cokernel in degree $2j-1$ and the intersection with
$F^j$ in degree $2j$, as in \cite[\S1.1]{Cl}. A class in the
twisted rational subspace is fixed by conjugation up to the
sign $(-1)^j$, so membership in $F^j$ implies membership in
$\overline{F^j}$ as well. In degree $2j$ their intersection is
precisely $H^{j,j}(X)$.

Thus every rational Hodge class lifts to analytic $K$-theory.
For smooth projective $X$, the classical Hodge conjecture asks
whether the same classes lie in the image of the rational cycle
class map from codimension $j$ algebraic cycles. The sequence
provides no algebraic representative for a lift.

\clearpage
\appendix
\renewcommand{\thesection}{\Alph{section}}
\renewcommand{\theHsection}{appendix.\Alph{section}}
\section{Derived completion for gaseous vector spaces}\label{sec:gasloc}
The preceding proof of Theorems~\ref{main:comparison}
and~\ref{main:germ} is complete. The four appendices treat
Clausen's formulation with gaseous nuclear coefficients
\cite[Conjecture 4.5]{Cl}. The aim is to identify the coefficient
category, the holomorphic algebras and the relative trace with
the model for $G$. The independent calculation for $G$ uses the
same operator argument as for $J$. We will use the equivalence
$\ksh_G\to\ksh_J$ of Section~\ref{sec:kill} only at the level of
the resulting invariants. The two coefficient presentations play
different roles.

The construction has four steps. First we describe a reflection
implementing the summation of null sequences. We then check its
derived exactness on the free modules needed for the tensor
product. Next we locate the nuclear objects in the subcategory
generated by the free null sequence. Finally we compare this
subcategory's nuclear objects with Hilbert telescopes having
quasi-exponential decay. The result for the conjecture is
Corollary~\ref{cor:clausen}.

We start from \cite[Definitions 2.2 and 2.4]{Cl}. We give
arguments for the structural facts about completion and nuclear
generation that we need, since even an equivalence of abelian
categories would not suffice for the trace calculation.

Write $\mathcal A$ for modules over the sheaf
$T\mapsto C^0(T,\C)$ on metrizable profinite spaces with finite
jointly surjective covers. Put $\mathcal M=D(\mathcal A)$ and
write $E_T=\C[T]$ for the free light condensed module on $T$.
Set
\[
     S=\N_0\cup\{\infty\},\qquad
     P_\ell=E_S/[\infty],\qquad
     N X=\underline{\Hom}(P_\ell,X).
\]
Here $S$ is the one-point compactification. The functor $N$
on modules takes the kernel of restriction from $T\times S$
to $T\times\{\infty\}$, with variable $T$. Write $L$ for left
shift, $R$ for right shift inserting zero,
$\iota$ for insertion in slot zero and $e$ for evaluation there.
Thus
\[
                  LR=1,\qquad RL=1-\iota e .
\]
We use identities of sections, including at the compactification.
For example the second identity is checked on the clopen pieces
$\{0\}$ and its complement. A module is gaseous if
$1-\tfrac12 L$ on $N X$ is invertible as a morphism
of sheaves. This is the internal Hom condition of
\cite[Definition 2.4]{Cl} by extension of scalars from
the free abelian group. Denote this full
subcategory by $\mathcal A_g$.

\subsection{Exactness of internal null sequences}
Each $E_T$ is flat, by sheafifying the objectwise free tensor
formula and using exactness of sheafification. The reduced
object $P_\ell$ is a summand. The right adjoint $N$ to tensor
by $P_\ell$ is also exact, as in
\cite[Proposition 3.15]{CS}. We give the lifting argument
with parameters.

For an epimorphism and a null section of its target over
$T\times S$, take a surjective light profinite cover
$D\to T\times S$ carrying a lift $a$. Write $D_j$ for the
part above $T\times\{j\}$. In a compatible metric on $D$ the
supremal distance of a point of $D_n$ to $D_\infty$ tends to
zero by compactness. Pass to a single cover $U\to T$ on
which there are maps $t_n:U\to D_n$ over $T$ and
$s_n:U\to D_\infty$ with distances tending uniformly to zero.
Indeed take the countable fiber product over $T$ of the closed
spaces of pairs satisfying those distance bounds. The second
member of a pair need not project to the same point of $T$.

On the closure of the graph of $(t_n,s_n)$ in
$U\times S\times D^2$ the two projections to $D$ agree at
infinity. The difference of their pullbacks of $a$ descends
to $U\times S$, since the fiber square is covered by its
diagonal and its closed part over infinity. It vanishes
there and lifts the required section. Indeed on the whole
graph closure the first projection lies over the original
parameter and index, and the second lies over the infinity
slice. For $T=*$ one can choose actual pairs without changing
the base. Thus $P_\ell$ is also externally projective, as
is the unit by point evaluation. Both are compact, and $N$
commutes with filtered colimits, by finiteness of covers.
The exact adjunction with $P_\ell\otimes -$ therefore computes
the derived internal Hom on unbounded complexes. Both functors
preserve colimits there.

\subsection{A two-term construction}
Call a complex local if $1-\tfrac12 L$ on $N X$ is an
equivalence. Equivalently its homology lies in $\mathcal A_g$.
This defines a stable subcategory closed under limits and
colimits. It is closed under internal Hom from arbitrary
objects by the tensor-Hom identity. In the heart the kernel,
cokernel and extension assertions follow from exactness of $N$.
Banach spaces are local by uniform convergence of geometric
sums on test families.

For $0<\lambda<1$ put
\begin{equation}\label{eq:ksum}
 K_\lambda X=\cofib\bigl(N X\xrightarrow{R-\lambda}N X\bigr),
       \qquad j_\lambda:X\xrightarrow{\iota}N X
                               \xrightarrow{q} K_\lambda X.
\end{equation}
Only in the completion argument $K_\lambda$ denotes this
two-term functor. There is a map
$\Delta:N X\to N N X$ by addition of indices, with infinity
absorbing. Shifting either index after $\Delta$ equals shifting
the input before $\Delta$.

\begin{lemma}\label{lem:localnull}
For local $Z$, $1-\lambda L$ on $N Z$ is invertible for every
$0<\lambda<1$. The map $j_\lambda$ is a local equivalence,
meaning it induces an equivalence on mapping spectra into
local objects. For $\lambda=\tfrac12$, or any fixed
$0<\lambda<1$, the sequential colimit of its iterations
is the reflection $L_g X$ to local objects.
\end{lemma}
\begin{proof}
Suppose first that $1-\lambda L$ is invertible on $N Z$.
Write $s_\lambda=e(1-\lambda L)^{-1}$. To solve for a smaller
parameter $\mu$, apply $\Delta$, multiply the inner index
$k$ by $(\mu/\lambda)^k$ and apply $s_\lambda$ in that
index. The result commutes with the outer shift and is an
inverse to $1-\mu L$. Indeed the multiplier intertwines
$1-\mu L$ and $1-\lambda L$ and is one in slot zero.
For arbitrary $0<\mu<1$ choose $a$ with $\mu^a<\lambda$.
Splitting null sequences into the $a$ residue classes gives
invertibility of $1-\mu^a L^a$, and geometric factorization
gives invertibility of $1-\mu L$. The splitting follows
from the finite closed cover by the compactified residue
classes meeting only at infinity, or by the resulting wedge
decomposition of the reduced free module. These arguments
work on complexes.

On $\mathrm{Map}_{\mathcal M}(N X,Z)$ precomposition by
$1-\lambda L$ is now invertible. Its inverse sends $f$ to
$s_\lambda (N f)\Delta$, by the two shift identities.
Use
\[
                      R-\lambda=(1-\lambda L)R.
\]
The map $R$ is a split injection with complement $\iota$,
and $1-\lambda L$ fixes $\iota$. Applying maps into $Z$
proves the local equivalence. If $X$ itself is local then
$j_\lambda$ is already an equivalence by the same factorization.

For general $X$ the transition $N j_\lambda$ satisfies
\[
 N j_\lambda=(1-\lambda L)(N q)\Delta
                         =(N q)\Delta(1-\lambda L).
\]
Indeed $qR=\lambda q$ up to the specified homotopy, so
$q(1-\lambda L)=q\iota e$. Apply this to the inner variable.
On homology the transition therefore kills both kernel and
cokernel of $1-\lambda L$. Since $N$ commutes with the
colimit, the resulting object is local. All the transitions
are local equivalences, giving the reflection.
\end{proof}

The reflection is a symmetric monoidal localization since
the local objects are closed under internal Hom from arbitrary
objects. Denote its target by $\mathcal C$, with unit
$\mathbf1=\C$, the ordinary topological scalar object.
Its induced $t$-structure has heart $\mathcal A_g$.
The reflection preserves connectivity by \eqref{eq:ksum}.
We next check that this model computes the derived category
of the gaseous heart.

For use below, if $\lambda<\mu<1$ there is a map
$K_\lambda X\to K_\mu X$ over $X$. In degree zero multiply
slot $n$ by $r^n$, in degree one by $r^{n+1}$, with
$r=\lambda/\mu$. This is a chain map by $r\mu=\lambda$.
It is a local equivalence since it preserves the two unit
maps. Iteration in $b$ variables gives a map between the
corresponding Koszul complexes. We call this change of
parameters reweighting. All multipliers for a strict change
extend by zero on the relevant faces at infinity.
\section{Acyclicity on free modules}\label{sec:gasdisc}

We use two elementary facts about $E_T$. First, every section
is locally a finite list of continuous coefficients times
continuous labels in $T$, by sheafification. Sections are
detected by their point values. In fact for a list giving
zero at each point, cover the parameter space by the finitely
many closed conditions indexed by partitions of the list.
Within each block require equality of the labels and vanishing
of the sum of the coefficients. On each such locus the
section is zero. At a point the free module is indeed the
ordinary vector space on the labels since covers split.

Second, write $|n|=\sum n_i$ on $\N_0^b$. Suppose over a
parameter space $U$ we have at each finite $n$ a list of
bounded length with continuous entries depending on $u\in U$.
If the coefficients tend uniformly to zero as $|n|\to\infty$,
the lists give a section of $E_T$ on $U\times S^b$, zero at
the boundary. Pad by zero terms for nonempty $T$ and take
the closure of the graph of the labels in the product with a
finite power of $T$. Extend the coefficients by zero on the
boundary. The resulting section descends by the diagonal
and boundary cover of the fiber square. This argument works
with several groups of indices together. The case $T=\varnothing$
is trivial.

\begin{theorem}\label{thm:gasfreeheart}
For every light profinite $T$ the object $L_g E_T$ is in
the heart. The inclusion induces an equivalence
\[
                         D(\mathcal A_g)\simeq\mathcal C .
\]
\end{theorem}
\begin{proof}
It suffices first to kill positive homology of the finite
stages $K_\lambda^b E_T$ after further local equivalences.
To be precise, a homology section of the sequential colimit
is locally represented at a finite stage by a cycle. Indeed filtered colimits are exact and computed on sections
of a finite-cover site, and an epimorphism of sheaves lifts
sections locally. Write $A_b=K_\lambda^b E_T$. The composite
$E_T\to A_b\to K_\nu^d K_\mu^b E_T$ of unit maps, reweighting
and further unit maps is a local equivalence. So is $E_T\to A_b$.
Mapping into $L_g E_T$ identifies the two spaces of extensions
of the original unit with contractible spaces. In particular
both maps \emph{from $A_b$} to $L_g E_T$, directly or through
the changed stage, agree up to homotopy. It is enough to make
the cycle bound locally at such a changed stage.

\emph{The finite lists.}
In homological degree $k$ the complex $K_\lambda^b E_T$
has one copy of $N^b E_T$ for each $k$-element subset of
the $b$ axes. The differential uses $R_i-\lambda$ with
Koszul signs. Consider a cycle in positive degree over $U$.
Present the sections on a cover of $U\times S^b$ by finite
lists, simultaneously for its finitely many components.
For every finite grid point pull back the cover, and take
the countable product of these covers over $U$. Replacing
$U$ by this cover gives lists on $U$ at every finite $n$,
with a uniform length bound and a uniform coefficient
bound by compactness of the original cover. Reweight to
$\mu>\lambda$. The resulting cycle $z$ has coefficients
bounded by
\begin{equation}\label{eq:gdecay}
                             C e^{-c|n|},\qquad c>0 .
\end{equation}

Index its countable list of occurrences by $i$ in a set
$D$, keeping the grid position $n_i$, component and slot.
There are uniformly finitely many $i$ over each $n$.
Let $t_i:U\to T$ be their labels. On one further cover we
can choose an equivalence relation on $D$, varying continuously
as a point of $\{0,1\}^{D\times D}$, such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item equivalent occurrences have the same label,
\item in every coefficient of the equation $\partial z=0$
at a finite index, the scalar terms cancel separately in
each equivalence class.
\end{enumerate}
Indeed use the closed subspace of the product with $U$
defined by these conditions and the equivalence axioms.
Each equation uses only finitely many occurrences, so the
conditions are closed. Equality of actual labels gives a
choice at every point, proving surjectivity. Enumerate $D$
in order of nondecreasing $|n_i|$ and use the first occurrence
in a class as its representative. For each fixed occurrence
its representative is locally constant, by the finite
number of predecessors.

\emph{Separating labels in a second grid.}
Choose $e^{-c}<\nu<1$ and add $b$ axes with indices $m$.
Move a term $a_i[t_i]$ at $n=n_i$ with representative $j$
to the slot $(n,m)$ with $m=n_j$, replacing it by
$\nu^{-|m|}a_i[t_j]$. Call the resulting array $w$, in
degree zero for the new axes. Since $|m|\le |n|$, its
coefficients are $O(e^{-\delta(|n|+|m|)})$ for some
$\delta>0$. At any fixed $m$ only the boundedly many
labels $t_j$ with $n_j=m$ occur. For each such $j$ the
coefficients are continuous in the parameter, by local
constancy of the representative choice. They form a scalar
cycle in the original variables by (2). These arrays are
sections by the graph argument above.

For one axis with parameter $0<\theta<1$, the operator
\[
  (H_\theta x)_l=\sum_{k>l}\theta^{k-l-1}x_k
\]
satisfies $H_\theta(R-\theta)=1$ and
$(R-\theta)H_\theta x=x-\iota\sum_k\theta^kx_k$ on scalar
exponentially decreasing arrays. Both the homotopy and the
projection preserve a common exponential bound by geometric
summation, with uniform convergence over the parameters.
Apply this contraction with $\theta=\mu$ successively in
the original variables, at fixed $m$ and fixed representative
$j$. Tensoring the contractions uses the projection on earlier
axes and identity on later axes, with the Koszul signs.
Since the original degree is positive, the final projection
vanishes. This makes $w$ a boundary. The primitive is a genuine
section by the same exponential estimate and the uniform
bound on the number of labels at each $m$. These infinite sums
only involve scalar coefficients of fixed labels.

\emph{Contracting the additional axes.}
For each fixed original $n$ and parameter, the terms of $w$
have finite support in $m$, of total list length bounded by
the original list length. Each has $|m|\le |n|$ and scalar
coefficient $a_i\nu^{-|m|}$ before collecting terms. The
support choices at fixed $n$ are locally constant if zero
coefficients are allowed. In one new axis use the identity
for a finite list of vectors $v$,
\begin{equation}\label{eq:finitecontraction}
 v-\iota\sum_{j\ge0}\nu^jv_j=(R-\nu)b,\qquad
                  b_l=\sum_{j>l}\nu^{j-l-1}v_j .
\end{equation}
This contracts a degree-zero row to its weighted sum in
slot zero. The sums and the homotopy commute with the unsigned
operators in the original differential by linearity. At each
fixed $n$ these operations and each neighboring value needed
for the differential involve only finite sums. They are genuine
sections on the compactified grids. At each slot they
use at most the uniform number of original terms, with
coefficients bounded by a constant times
$e^{-c|n|}\nu^{-|n|}$. They extend by zero by the graph
argument, since $|m|\le|n|$ still holds for their support.
The identities are then identities of sections by point
detection. These estimates also hold after any subset of
the additional axes has been contracted.

Apply \eqref{eq:finitecontraction} successively to $w$,
with the total complex sign on each homotopy. All the
rows being contracted are cycles for the original differential.
The result in the zero slots is exactly $z$, by (1) and
the cancellation of $\nu^{-|m|}$ against the weights.
In particular the image of $z$ under the $b$ new unit
maps is a boundary. The order of the two sets of variables
can be exchanged by the symmetry of products of $S$ and
the usual signs of the Koszul complex. This proves the
desired acyclicity in positive degrees. Connectivity is
already known.

\emph{The derived category.}
The heart $\mathcal A_g$ is Grothendieck. Its inclusion is
exact and preserves filtered colimits, and the $L_g E_T$
form a set of generators by adjunction. For gaseous heart
objects $X,Y$ the groups
$\mathrm{Ext}^j_{\mathcal A}(X,Y)$, $j>0$, are effaceable in
$X$ by epimorphisms in $\mathcal A_g$. In fact any particular
class is killed by some epimorphism in $\mathcal A$, by
Yoneda extensions. Refine that epimorphism by a sum of
$E_T$'s, and apply $L_g$. This gives an epimorphism onto
$X$ in the gaseous heart by the first part and connectivity
of the reflection. The class stays zero after this pullback
since $X,Y$ are local. The universal property of effaceable
cohomological functors now identifies all Ext groups with
those in $\mathcal A_g$.

Countable products are exact on the light site, since
countably many covers admit a simultaneous refinement by
their fiber product. The same holds in $\mathcal A_g$ by
closure under limits. Thus in both derived categories an
object is the limit of its upper homological truncations
and the colimit of its lower truncations, as is seen by
taking homology of the countable limit and filtered colimit
formulas. The inclusion preserves both constructions.
The Ext comparison gives full faithfulness on bounded
objects. For arbitrary objects take the indicated colimit
in the source and limit in the target of a mapping spectrum.
For a source bounded below and a target bounded above,
each fixed homotopy group can be computed using bounded
truncations by $t$-structure orthogonality. This proves full
faithfulness, and the same two truncation constructions give
essential surjectivity onto complexes with gaseous homology.
\end{proof}

\subsection{Compatibility with the derived tensor}\label{sec:gasderivedtensor}
Use the tensor in the localization, so that for local complexes
the tensor is $L_g$ of their ambient derived tensor. Here we
verify explicitly its agreement with deriving the gaseous
tensor on the heart. For connective inputs, degree zero is
the reflected tensor on modules. This follows from connectivity
of tensor and $L_g$, since $H_0 L_g$ on modules is the left
adjoint to the inclusion of hearts. The ordinary adjunction
also identifies this tensor by the universal property for
bilinear maps to a gaseous target. In detail, internal Hom
into a gaseous module is gaseous, by the tensor-Hom identity
for the null sequence. Thus one can reflect each variable of
a bilinear map to that target.

Put $F_T=L_g E_T$ and let $\mathcal F$ consist of sums of the
$F_T$. For every finite list, the derived tensor is
\[
               F_{T_1}\otimes\cdots\otimes F_{T_j}
                  \simeq F_{T_1\times\cdots\times T_j}.
\]
Indeed the localization is monoidal and the ambient free
objects are flat. This lies in the heart by
Theorem~\ref{thm:gasfreeheart}. Hence on tuples in $\mathcal F$
the derived operation is the ordinary one, functorially, with
all associativity and permutation maps. Diagrams of such heart
objects have discrete mapping spaces between any two of their
entries.

We verify the comparison on unbounded complexes. Use
$\boxtimes$ in this subsection for ordinary total tensor
over the gaseous heart, with direct sums along diagonals.
Write $i:\mathcal A_g\to\mathcal A$ for inclusion.
A complex in the gaseous heart will be called cellular here
if it has an exhaustive increasing filtration from zero,
indexed by the nonnegative integers, split in each chain degree,
with successive quotients direct sums of shifts of $F_T$.
Use the same convention for ambient complexes with $E_T$.
In both settings the unit is cellular and ordinary tensor
preserves cellular complexes. Indeed filter by the sum
of the filtration indices. The graded splittings show that
the successive quotients are sums of the tensors on generators
computed above, with shifts.

Every complex $X$ has a functorial quasi-isomorphism $D\to X$
with $D$ cellular. Start with $D^0=0$. For each integer $n$,
use the evaluation epimorphism from the sum of generators
over all their maps to
\[
         X_n\times_{X_{n-1}} Z_{n-1}D^r .
\]
Here $Z$ denotes cycles. Adjoin these sums in degree $n$,
in all degrees simultaneously, to form $D^{r+1}$. Use the
projections as the map to $X_n$ and the differential into
$D^r$. At the colimit, a cycle of $X$ lifts locally by pairing
it with zero. A cycle in $D$ mapping to a boundary is locally
at a finite stage and is killed at the next one by pairing a
bounding chain with it. This proves the assertion by exactness
of filtered colimits. In particular no induction starting in
a lowest chain degree is needed.

Ambient cellular complexes are K-flat. Tensoring an acyclic
complex with the filtration quotients preserves acyclicity
by flatness of $E_T$, and the assertion passes through
degreewise split extensions and filtered colimits.
Consequently, for gaseous complexes $D_j$ we have natural
maps in $\mathcal C$
\[
 L_g\!\left(iD_1\otL_{\mathcal A}\cdots\otL_{\mathcal A}iD_j\right)
       \longrightarrow i(D_1\boxtimes\cdots\boxtimes D_j).
\]
Use the ambient derived-to-ordinary tensor comparison,
followed by the termwise bilinear maps into the included
gaseous tensor, then reflect. These maps are equivalences
on generators by the degree-zero computation. They are
therefore equivalences on all cellular inputs by the same
filtration argument, one variable at a time. Both functors
preserve sums and filtered colimits and take degreewise
split short exact sequences to triangles in each variable. Thus the
ordinary tensor on these resolutions preserves
quasi-isomorphisms between them and computes the localized
tensor.

For clarity, this calculation also identifies the derived
operation with its coherences. In either category let $Q$
denote the functorial resolution with map $q:Q\to\id$ just
constructed. Localization of cellular complexes at
quasi-isomorphisms gives the whole derived category, by $Q$
and $q$. For a functor $G$ inverting quasi-isomorphisms
in its inputs and any other functor $H$ with the same source
and target, restriction of transformations $G\to H$ to
cellular inputs
is an equivalence of spaces. An inverse evaluates a given
transformation on $Q$, precomposes with $(Gq)^{-1}$ and
postcomposes with $Hq$. Naturality for $q$ verifies both
composites. In particular, if $H$ preserves quasi-isomorphisms
between cellular inputs, the functor induced by $HQ$
with the comparison $Hq$ is its total left derived functor.
Indeed the map on spaces of transformations out of $G$
induced by $Hq$ is an equivalence on the cellular subcategory,
hence everywhere.
This restriction argument gives the lax monoidal
comparison from ambient
derived tensor to ordinary tensor used above, with all
compatibilities, by checking them on cellular inputs
closed under tensor. The inclusion $i$ is lax monoidal on
ordinary complexes, and $L_g$ is monoidal. The displayed
maps on gaseous cellular inputs thus identify the symmetric
monoidal structures. We have used no general flatness or
projectivity assertion for $F_T$ in the gaseous heart.
\subsection{The free null sequence after completion}\label{sec:gasfree}
Henceforth use $\mathcal C=D(\C^{\rm gas})$ with the
description just proved. Write $P=L_g P_\ell$ and
$\mathcal U=\Loc_{\mathcal C}(P)$. Both $P$ and the unit
are compact projectives, by adjunction, the exact inclusion
preserving colimits, and Theorem~\ref{thm:gasfreeheart}.
The unit is a summand by any one finite coordinate. Moreover
\[
 P\otimes P\simeq\C^{\rm gas}[S\wedge S]/[\infty],
            \qquad S\wedge S\simeq(\N_0^2)^+ .
\]
The superscript $+$ means one-point compactification. Before
localization the tensor of free modules is free on the product
by flatness. Splitting off the basepoints gives the reduced
free module on the smash, using the quotient cover by $S^2$
and its closed axes. More explicitly, maps from the reduced
free module on $S\wedge S$ to a module $Y$ are sections
of $Y$ over $S^2$ vanishing on both axes at infinity.
For descent, the fiber product of $S^2$ with itself over
the smash is covered by its diagonal and the product of
the collapsed loci. This identifies the reduced free
module with the tensor of the two reduced summands.
Apply the monoidal localization.
In particular $P\otimes P\simeq P$, and $\mathcal U$ is
closed under tensor. We denote the generating null section
by $[i]$, with $[\infty]=0$.

\subsection{Sums with parameters}
For a gaseous vector space $M$ write $\operatorname{Null}(M)$
for the internal null sequences. Over a test space $T$ these
are sections on $T\times S$ restricting to zero at $\infty$.
If $L$ is pullback by $n\mapsto n+1$, fixing $\infty$, put
\[
    S_\lambda=\mathrm{ev}_0(1-\lambda L)^{-1}
         \colon\operatorname{Null}(M)\longrightarrow M
                \qquad(0<\lambda<1).
\]
The inverse exists by Lemma~\ref{lem:localnull}.
Here $\operatorname{Null}=N$ on gaseous objects, and
$S_\lambda$ is the map $s_\lambda$ of that lemma.
This operator sums a finite input with weights $\lambda^n$.
On scalar null sequences it is the ordinary geometric sum.
It respects pullbacks, additional null conditions, and linear
maps with parameters, by uniqueness of the inverse. More precisely,
given a bilinear map of sheaves $M\times M'\to M''$ with
$M,M''$ gaseous and $y\in M'(T)$, pairing with the pullback
of $y$ intertwines $1-\lambda L$ on null sections over $T$.
It therefore intertwines their inverses and, after evaluation,
the summations. This includes multiplication by a scalar
function of the parameters.
When $0<\lambda<\mu<1$ we have
\begin{equation}\label{eq:reweight}
      S_\lambda(a)=S_\mu\bigl((\lambda/\mu)^n a\bigr).
\end{equation}
The multiplier extends by zero at infinity. Multiplication
by it intertwines $1-\lambda L$ with $1-\mu L$ as maps on
null sections, and is one at zero. The same commutation
argument in independent variables permits iterating these
operators in either order.

We detail a consequence for the free object. This also
explains the use of a positive exponent that may depend on
the element.
\begin{lemma}\label{lem:atoms}
Let $J_0$ be a countably infinite set, $J_0^+$ its
one-point compactification, $P_{J_0}$ its reduced free
gaseous module. Every element of $P_{J_0}(*)$ can be
written using finitely many geometric summations in independent
variables on $S^b$. The input is a section vanishing on
the faces at infinity and given on a light profinite cover
by a finite linear combination
\[
                         \sum_{\ell=1}^m c_\ell[\nu_\ell]
\]
with continuous complex coefficients and continuous labels
in $J_0^+$.
\end{lemma}
\begin{proof}
Write $E$ for the reduced free module before localization.
Using a reindexing, $E$ is isomorphic to $P_\ell$. By
Lemma~\ref{lem:localnull} and exactness of evaluation at a
point, each element comes from degree-zero homology of
$K_\lambda^b E$ at a point, for some finite $b$. A degree-zero
representative is precisely a section of $N^b E$ at a point.
It has the stated description by sheafification. Its image
in the local object is given by iterating $S_\lambda$.
Indeed after mapping to the local object the retraction of
\eqref{eq:ksum} in degree zero is $e(1-\lambda L)^{-1}$,
by the splitting used in Lemma~\ref{lem:localnull}.
\end{proof}

\begin{corollary}\label{cor:alphadiv}
For every $\alpha:\mathbf1\to P\otimes P$ there is a
strictly positive sequence $h=(h_i)$ whose decreasing
rearrangement is quasi-exponential, with
\[
                 \alpha=(D_h\otimes1)\alpha',
          \qquad D_h[i]=h_i[i].
\]
The same $h$ can be used for any finite list of $\alpha$.
\end{corollary}
\begin{proof}
Apply the lemma with $J_0=\N_0^2$. In a cover presenting the
input choose one lift of each finite grid point and take their
closure. This still covers the grid, with a single point above
each finite tuple. Reweight each summation to a strictly larger
parameter. At a tuple of total index $k$ every coefficient is
now bounded by $C e^{-ck}$ with $c>0$, and the number of terms
at that level is at most polynomial in $1+k$. For each first
label $i$ choose $h_i$ to be the maximum of $e^{-1-i}$ and
all $e^{-ck/2}$ for levels at which it occurs. The level count
proves the required rearrangement bound. For finitely many
presentations take the maximum of these choices.

Divide each rescaled coefficient at finite tuples by $h_i$
for its first label, putting zero on terms with basepoint
label. The new coefficients extend continuously by zero on the
boundary by their uniform exponential bound. Keep the same
continuous labels on the cover. The resulting section descends,
since it is zero on the boundary and the fibers are singletons
elsewhere. More precisely the fiber product is covered by the
diagonal and the closed part over the boundary. Applying $D_h$ on the first factor recovers the original
rescaled section. To check the assertion for a varying label
in $S\wedge S$ pull back along the quotient cover from $S^2$,
so the first label is defined even above the basepoint.
There the multiplier is $h_i$ extended by zero at $i=\infty$.
For each term use the closed cover by the locus where the
two scalar coefficients after multiplication agree and the
locus where the label is the basepoint. This covers since
the coefficients agree off the basepoint on the finite grid
and are both zero on the boundary. On the basepoint locus
both terms vanish as sections.
Sum with the new parameters. This gives the desired factorization.
\end{proof}

\section{Nuclear generation by null sequences}\label{sec:gasnuc}
We give the reduction from all gaseous objects to $\mathcal U$.
A trace-class map $X\to Y$ is a map represented by a copairing
$\mathbf1\to X^\vee\otimes Y$, with $X^\vee$ the internal dual.
Equivalently one can use a copairing with an auxiliary object
$D$ in place of $X^\vee$ and a pairing $D\otimes X\to\mathbf1$.
We use nuclear objects in the sense of
\cite[Definition 3.14]{Cl}, generated under colimits and
stable operations by telescopes with trace-class transitions.
We use \cite[Definition 1.25 and Propositions 1.27--1.28]{EL}
only in $\mathcal U$ and its module categories. There the unit
is compact and the category compactly generated. Compact objects
are closed under tensor by the smash computation on $P$ and,
for modules, the corresponding computation on $A\otimes P$.
The telescope description agrees there with the compact-stage
one, since intermediate compact stages can be inserted as
explained below.

\begin{lemma}\label{lem:gastensor}
If $Y\in\mathcal C$ and $\mathrm{Map}(P,Y)=0$, then for every
$Z\in\mathcal C$
\[
                    \mathrm{Map}(\mathbf1,Y\otimes Z)=0 .
\]
\end{lemma}
\begin{proof}
The $L_g E_T$ generate under colimits and stable operations
by free resolutions, truncation and localization. It suffices
to use $Z=L_g E_T$ since the unit is compact. By exactness of
evaluation on $S$ every homology module $M$ of $Y$ satisfies
$M(S)=0$, using the unit summand. We may pass first to lower homological
truncations since $Y$ is their filtered colimit. For each fixed output
degree, truncate the bounded below input \emph{above} a
larger degree by the homological $t$-structure. The omitted
fiber is too connective to affect the answer since tensor
by $E_T$ is exact, $L_g$ preserves connectivity and point
evaluation is exact. The bounded truncations
are built by finite extensions from shifts of the indicated
homology modules.

It remains to compute the points of
$L_g(M\otimes_{\mathcal A} E_T)$. For $b>0$ consider a section
of $M\otimes_{\mathcal A} E_T$ over $S^b$. It can be written
on a cover $D\to S^b$ as a finite sum $a_i[t_i]$ with
$a_i\in M(D)$ and labels $t_i:D\to T$. Choose one lift
of each finite grid point and replace $D$ by their closure.
For $0<r<1$ multiply each $a_i$ by $r^{|n|}$, extended by
zero at the boundary. The result descends to $S^b$, by the
diagonal and boundary cover of the fiber square. But
$M(S^b)=0$. Indeed $E_{S^b}=(\mathbf1\oplus P_\ell)^{\otimes b}$
in $\mathcal M$ and each positive tensor power of $P_\ell$
is isomorphic to $P_\ell$ by the smash calculation before
localization. Thus every rescaled section vanishes. For
$b=0$ point evaluation already vanishes by $M(*)=0$.

In particular the change from $\lambda$ to $\mu>\lambda$
on $K_\lambda^b(M\otimes E_T)$ is zero on the entire
complex of points, since on each component it multiplies
by a constant times $(\lambda/\mu)^{|n|}$. It preserves
the map from the input $M\otimes E_T$. The same argument by
the universal property as in Theorem~\ref{thm:gasfreeheart}
identifies the direct and the reweighted maps to its reflection. Every
class on points of the reflection comes from a finite
stage, so this kills every such class.
\end{proof}

\begin{proposition}\label{prop:gasinput}
We have
\begin{equation}\label{eq:gasinput}
           \operatorname{Nuc}(\mathcal C)
                      =\operatorname{Nuc}(\mathcal U).
\end{equation}
For a commutative algebra $A$ in these nuclear objects,
\begin{equation}\label{eq:gasmodules}
  \operatorname{Nuc}(\operatorname{Mod}_A(\mathcal C))
       =\operatorname{Mod}_A(\operatorname{Nuc}(\mathcal C)).
\end{equation}
\end{proposition}
\begin{proof}
Let $r$ denote the right adjoint of
$\mathcal U\hookrightarrow\mathcal C$, viewed also as an
endofunctor. It preserves colimits, by testing with the
compact generator $P$, which stays compact in $\mathcal C$.
The cofiber of $rY\to Y$ is right orthogonal to $P$.
Lemma~\ref{lem:gastensor} implies that
\[
 \mathrm{Map}(\mathbf1,rD\otimes rY)
               \xrightarrow{\ \sim\ }\mathrm{Map}(\mathbf1,D\otimes Y)
\]
for all $D,Y$. Thus a trace-class map $X\to Y$ factors
through $rY\to Y$. Its image $rX\to rY$ is trace-class
in $\mathcal U$, by the lifted copairing and the original
pairing restricted to $rD\otimes rX$.

Here is a detail about the telescope. The endofunctor
$\cofib(r\to\id)$ sends any map factoring through $\mathcal U$
to zero. Its value on a telescope of trace-class maps is
therefore zero, by the shift formula for the colimit. Hence
that telescope agrees with the telescope after applying $r$.
In $\mathcal U$ any trace-class map factors through a compact
object with first leg still trace-class. Express its target
as a filtered colimit of compacts and factor the copairing
at a finite stage by compactness of the unit. Interleave these
factorizations and keep the compact stages. Their transitions
are trace-class by the ideal property. Conversely such compact
telescopes in $\mathcal U$ remain basic nuclear in $\mathcal C$
by the monoidal inclusion preserving colimits and compact
objects. This gives \eqref{eq:gasinput}.

For $A$ as in the statement, apply the same argument to the
compact generator $A\otimes P$ of $\operatorname{Mod}_A(\mathcal U)$
inside $\operatorname{Mod}_A(\mathcal C)$. The free resolutions
by the bar construction show that this is the localizing
subcategory it generates. The module unit is compact.
The analogue of Lemma~\ref{lem:gastensor} follows by applying
that lemma to the underlying objects term by term in the
two-sided bar for $Y\otimes_A Z$, then using compactness of
$\mathbf1$. Orthogonality to $A\otimes P$ says precisely that
the underlying object is right orthogonal to $P$.

Finally in $\mathcal U$, for each compact $V$ we have
$\underline{\Hom}(V,A)\simeq V^\vee\otimes A$ by nuclearity
of $A$ and \cite[Proposition 1.28(iii)]{EL}. The identification
is $A$-linear by its evaluation formula. It calculates the
module dual of $A\otimes V$. Hence the mapping test for a
nuclear module in \cite[Proposition 1.28(ii)]{EL}, on free
compact generators and their shifts, is exactly the test
for its underlying object in $\mathcal U$. The test extends
to the thick closure by exactness. Nuclear objects in
$\mathcal U$ are closed under tensor by the trace-class
description, so modules with nuclear underlying object
are precisely modules internal to the nuclear coefficients.
This proves \eqref{eq:gasmodules}.
\end{proof}

\section{Gaseous coefficients and the modified Hodge comparison}\label{sec:bridge}
In this section call a scalar sequence small if the decreasing
rearrangement of its absolute values has the bound
$C\exp(-c n^\epsilon)$ for some positive exponents and constants.
Finite unions of level sets, termwise positive powers of absolute
values, and products with bounded sequences preserve this
condition.

\subsection{Factorizations through a Hilbert space}
For $H=\ell^2(\N_0)$ a small sequence $d$ defines a map
$u_d:P\to H$ by $[i]\mapsto d_i e_i$. It also defines a map
$v_d:H\to P$ by a weighted sum.
\begin{equation}\label{eq:gv}
       v_d(x)=\sum_i d_i x_i[i].
\end{equation}
Here and for a weighted diagonal map, the sum means a construction
by finitely many of the operators $S_\lambda$. To define it,
enumerate the nonzero coefficients in nonincreasing modulus and
put them in successive slots of $\N_0^b$, ordered by total
index, for a sufficiently large $b$. Unused slots have value
zero. At total index $k$ the absolute value is bounded by
$C e^{-ck}$ after increasing $b$, by the polynomial count
of slots through level $k$. For example one may take
$b\epsilon\ge1$. Divide the weights by $\lambda^k$ with
$e^{-c}<\lambda<1$. On the compactified grid $S^b$ the
labels tend to the basepoint on the boundary, by injectivity
where used. The scalar coefficients, including $x_i$, extend by
zero there, continuously on each test family of Hilbert vectors
by the uniform norm bound. This gives a section null in all
axes. Apply $S_\lambda$ in each axis. The construction is linear
and natural on test objects. It gives a morphism of heart objects.
A fixed grid is enough for each use of the construction.

For small $d,e$ one has
\begin{equation}\label{eq:ginterleave}
       u_e v_d=\diag(e_i d_i)\text{ on }H,\qquad
       v_d u_e=D_{de}\text{ on }P .
\end{equation}
For the first equality test the Hilbert coordinates, for which
the scalar sums give the answer. For the second equality test the
\emph{section} of generators on $S_n$, with $u_e[n]=e_n e_n^{\rm bas}$
where $e_n^{\rm bas}$ denotes the $n$th basis vector. In the sum
\eqref{eq:gv} the label $[i]$ can be replaced by $[n]$.
Indeed on the product of $S_n$ with the compactified grid
the closed locus of equality of labels and the closed zero
locus of the rescaled scalar coefficient cover the product.
On either locus the two input sections agree. Take $[n]$
outside the summations by linearity over the parameters.
The scalar sum is the continuous function $d_n e_n$ extended
by zero at infinity, proving the asserted equality of maps.
This argument does not deduce equality of general null sections
from their finite entries.

Every $D_h$ for a positive small sequence is trace-class
in $\mathcal U$. To see this, sum the weighted generators
$\sqrt{h_i}[(i,i)]$ to obtain a map
$\alpha:\mathbf1\to P\otimes P$ by the grid construction above.
There is a pairing $b:P\otimes P\to\mathbf1$ taking
$[(i,j)]$ to $\delta_{ij}\sqrt{h_i}$. Its scalar function
is continuous on the smash because $h_i\to0$. The composite
\[
 P\xrightarrow{\alpha\otimes 1}P\otimes P\otimes P
                 \xrightarrow{1\otimes b}P
\]
equals $D_h$ by the same equality-of-labels calculation.
This is a trace-class factorization. In particular every
strictly positive small diagonal factors through $H$ and
is trace-class on $P$.

\subsection{Which objects are nuclear?}
Put $A_0=\operatorname{End}(P)$ in the gaseous heart.
Since $P$ is compact projective, $\mathcal U\simeq D(A_0)$
via $\mathrm{Map}(P,-)$, with $P$ corresponding to the
free right module. In $\mathcal U$ take the internal dual
$P^\vee=\underline{\Hom}(P,\mathbf1)$, and write
\[
       T(Y)=\mathrm{Map}_{\mathcal U}(\mathbf1,P^\vee\otimes Y).
\]
Use mapping spectra throughout. The trace map
$T(Y)\to\mathrm{Map}(P,Y)$ respects the right $A_0$-action.
Both functors preserve colimits by compactness of the unit
and $P$.

\begin{lemma}\label{lem:gasideal}
The nuclear subcategory of $\mathcal U$ is generated under
colimits and stable operations by sequential colimits
\[
                 P\xrightarrow{D_{h^0}}P
                  \xrightarrow{D_{h^1}}P\longrightarrow\cdots
\]
for strictly positive small sequences $h^j$.
\end{lemma}
\begin{proof}
Order strictly positive small sequences $d$ by $d\prec h$
if $d/h$ is small, adjoining equality. There are strict common
upper bounds by taking the square root of a sum of a finite
list. Products of sequences tending to zero cannot be the
constant one, so there are no strict cycles. Define
\[
                Q=\colim_d P,\qquad P_d\to P_h
                           \text{ given by }D_{d/h}\quad(d\prec h).
\]
These are coherent maps of heart objects. The $D_d$ give
a map $Q\to P$. As in Proposition~\ref{prop:model} this
colimit is a filtered colimit over strictly increasing
sequences of their sequential colimits. Indeed the poset
of such sequences is filtered under pointwise comparison
by recursive strict upper bounds. Evaluation on its product
with $\N_0$ has nonempty filtered undercategories.
Each of these telescopes is basic nuclear by the trace-class
calculation above. Thus $Q$ is nuclear by
\cite[Proposition 1.27]{EL}.

For every $Z\in\mathcal U$ the map
\begin{equation}\label{eq:qtest}
         \mathrm{Map}(\mathbf1,Q\otimes Z)\longrightarrow
                               \mathrm{Map}(\mathbf1,P\otimes Z)
\end{equation}
is an equivalence. It suffices to take $Z=P$ since the two
functors preserve colimits. Both sides are then discrete by
projectivity and filtered colimits. Surjectivity is
Corollary~\ref{cor:alphadiv}. For injectivity put
$W=\Hom(\mathbf1,P)$ and consider the finite coordinate
functionals $P\to\mathbf1$. They separate $W$. Indeed any
$w\in W$ can be written $w=D_h w'$ with $h$ strictly positive
and small, by including and projecting a fixed second slot in
the corollary. If every coordinate of $w$ vanishes, so does
every coordinate of $w'$. Then $u_{\sqrt h}w'=0$ since
Hilbert vectors are detected by coordinates, whence $w=0$
by \eqref{eq:ginterleave}. Reindexing proves separation
also for $\Hom(\mathbf1,P\otimes P)$. Thus $D_d\otimes1$
is injective on this group, as required.

Take $Z=P^\vee$ in \eqref{eq:qtest}. We obtain equivalences
of right $A_0$-modules
\[
             T(P)\ \longleftarrow\ T(Q)\
                        \longrightarrow\ \mathrm{Map}(P,Q),
\]
where the right arrow uses nuclearity of $Q$ and
\cite[Proposition 1.28(ii)]{EL}. If $Y$ is nuclear then
$T(Y)\to\mathrm{Map}(P,Y)$ is also an equivalence.
Since $T$ preserves colimits, $T(Y)$ belongs to the localizing
subcategory generated by $T(P)$ in right modules.
The equivalence $\mathcal U\simeq D(A_0)$ therefore places
$Y$ in the localizing subcategory generated by $Q$, proving
the claim in both directions.
\end{proof}

\subsection{The functor on Hilbert modules}
The Hilbert space $H$ is a gaseous vector space and has
its discrete left $B$-action. Write
\[
              F:D(B)\longrightarrow\mathcal C,\qquad
                         M\longmapsto M\otL_B H.
\]
The subscript $B$ denotes the tensor with the discrete ring
action in a presentable stable category.

\begin{theorem}\label{thm:gasid}
The functor $F$ restricts to a symmetric
monoidal equivalence
\[
          \mathcal D_G\xrightarrow{\ \sim\ }
                           \operatorname{Nuc}(\C^{\rm gas}).
\]
It carries the structure algebras of closed polydiscs and
germs to the holomorphic gaseous algebras, compatibly with
holomorphic substitutions.
\end{theorem}
\begin{proof}
Every operator in $G$ factors through $P$ by singular value
decomposition. Use $v_d$ on the input coordinates and $u_d$
on the output coordinates, where $d$ is the sequence of
square roots of the singular values. Use the appropriate
contractions and isometries on the Hilbert sides, allowing
zero padding. The first identity of \eqref{eq:ginterleave}
proves the factorization. Bounded operators are exactly the
maps between the corresponding Hilbert objects in the heart,
since a linear map preserving null sequences between Banach
spaces is continuous.

For clarity we supply the derived full faithfulness argument.
For $X=P,H$ compare
\[
 M\otL_B\Hom_{\rm heart}(X,H)\longrightarrow
                        \mathrm{Map}_{\mathcal C}(X,F(M)).
\]
On the left use the discrete Hom group. The map is induced
by the connective cover of the mapping spectrum
between heart objects and by evaluation. That cover is
discrete. It is functorial in $X$ and in the left $B$-action,
and the comparison uses its $B$-balanced evaluation. For $P$ it is an
equivalence by compact projectivity and the case of the
free module. For $H$ the left side is $M$. Take the cofiber as a contravariant functor on the full
heart subcategory on $H,P$. For each $M$, precomposition by
any transition in $G$ acts on this cofiber through its zero
value at $P$.
Taking maps out of a sequential colimit of Hilbert stages
with such transitions thus gives an equivalence. Indeed the
inverse limit and first derived limit of the homotopy groups
of the error vanish. The generator argument in
Proposition~\ref{prop:model} proves full
faithfulness on $\mathcal D_G$.

A Hilbert telescope with transitions in $G$ has image a
telescope of $P$'s after interleaving the factorizations.
Each resulting $P$-transition is trace-class. For example
the factor $u_d$ can be written as $u_{d'} D_{d''}$ for
a strictly positive small $d''$ and small $d'$, by taking
$d''_i=(|d_i|+e^{-1-i})^{1/2}$. The residual map after
$D_{d''}$ between the $P$'s is in the full subcategory
$\mathcal U$. This proves the nuclear assertion. Conversely
interleave the generators of Lemma~\ref{lem:gasideal}
using \eqref{eq:ginterleave} with square-root weights. The
new Hilbert transitions are diagonal with small entries,
hence belong to $G$. Their free-module telescopes are in
$\mathcal D_G$ by reduction modulo $G$. Full faithfulness
and preservation of colimits now give the equivalence by
\eqref{eq:gasinput}.

\emph{Tensor compatibility.}
The continuous Hilbert tensor maps on vectors give the
coherent comparison
\[
          F(M)\otimes F(N)\longrightarrow
                                      F(M\otimes_{\rm H}N)
\]
by multilinear extension from finite projective $B$-modules.
Indeed, on such modules the comparison is induced by the map
$E\times E'\to E\widehat\otimes_2 E'$ of Hilbert spaces.
This map is continuous and bilinear, and the corresponding maps
for every finite number of variables commute with permutation,
substitution and insertion of the unit. The source tensors are
connective and the Hilbert targets lie in the heart, so the mapping
spaces at this stage are discrete. The identities therefore give
coherent maps on projectives. Totalization on bounded complexes
followed by extension by colimits gives the desired lax symmetric
monoidal structure.
It suffices to check the comparison on pairs of telescopes.
For a pair of transitions, the two first factors into $P$,
tensored together, factor through $H\widehat\otimes_2 H$.
In the corresponding singular coordinates the map out of
this Hilbert tensor is
\[
                    (x_{ij})\longmapsto
                                  \sum_{i,j} d_i e_j x_{ij}[(i,j)]
                     \quad\text{in }P\otimes P ,
\]
with $d,e$ the two weight sequences. Use the two grids
already used for these maps and the product of their
rescaled weights. The coefficient bound by the Hilbert
norm times this product gives continuity and vanishing on
the boundary. A pair of labels defines a continuous map
to the smash. On a pair of test sections of the original
Hilbert spaces the formula agrees with the tensor of the two
maps into $P$, by moving each summation past the bilinear
tensor with the other parameter held fixed. This tests the
derived comparison because $P\otimes P$ is a heart object,
and bilinear maps in the heart are tested on such sections.
After the two second factors the composite on the Hilbert
tensor is the given Hilbert transition, by the ordinary
coordinate sum. In these statements one precomposes and postcomposes by
the bounded Hilbert coordinate maps in the singular value
decompositions. The unit comparison identifies
$F(P_{\C})$ with the scalar line, by the rank-one summand.
Write $A_n$ and $B_n'$ for the gaseous and Hilbert tensors
at stage $n$, $c_n:A_n\to B_n'$ for the comparison and
$t_n:B_n'\to A_{n+1}$ for the resulting factorization.
We have checked in the homotopy category that
\[
            t_n c_n=(A_n\to A_{n+1}),\qquad
            c_{n+1}t_n=(B_n'\to B_{n+1}').
\]
In the first identity the equality into $P\otimes P$
before postcomposition suffices, even if $A_{n+1}$ has
higher homology. To test the map on diagonal colimits apply
$\pi_j\mathrm{Map}(P,-)$ for all $j$. Compactness lets
us pass to the colimits of groups, where the preceding
factorizations give inverse maps. This suffices since both
colimits belong to $\mathcal U$. For the gaseous tensor use
closure of $\mathcal U$ under tensor, and for the Hilbert
one use the decay of the tensor transitions. This proves
the tensor equivalence.

\emph{Holomorphic algebras.}
The Hilbert series telescope of Section~\ref{sec:model} uses
exponential restriction ratios with polynomial multiplicities.
Its image under $F$ is the colimit of the actual Hilbert
spaces in the gaseous category. This agrees with the ordinary
gaseous model of functions holomorphic on a neighborhood
of a closed polydisc. Indeed that model uses the filtered
union of weighted absolutely summable coefficient spaces
\cite[Example 2.7]{Cl}. The maps between these and weighted
square-summable spaces in both directions after shrinking
are bounded, by Cauchy--Schwarz and the convergence of the
geometric series in each coordinate. Their composites are
restriction. Multiplication agrees by the tensor comparison
and the ordinary Cauchy product on a smaller polydisc.
For substitution take a polydisc of definition strictly
larger than the target compact polydisc, shrink the source
so that its image stays in the interior, and apply Cauchy
estimates to pass to a smaller source radius. These give
bounded maps of the stages inducing the same substitution.
The argument passes to germs by colimits and includes changes
of coordinates. Constants identify the units.
\end{proof}

\begin{corollary}[Gaseous comparison]\label{cor:clausen}
With the compact-polydisc convention for the structure
algebras of \cite[Corollary 3.9]{Cl} and the relative trace
followed by homotopification in \cite[\S4]{Cl}, the map
$\mathbf K^{\rm nuc}\to\Kdelsh$ of
\cite[Conjecture 4.5]{Cl} is an equivalence on complex
manifolds, including germs of every finite dimension.
\end{corollary}
\begin{proof}
Use $I=G$. By Theorem~\ref{thm:gasid} the structure algebra
on a closed polydisc belongs to the nuclear coefficients.
By \eqref{eq:gasmodules} its nuclear module category is
the category of modules internal to those coefficients.
Consequently the diagrams of categories on closed polydiscs,
with their extension-of-scalars maps, are identified with
the Hilbert systems of Proposition~\ref{prop:germcat}.
These compute the sheaves by the compact description.
Indeed on an open polydisc take the limit over a nested
exhaustion by closed polydiscs in its interior. This gives
its sections, by interleaving open and closed exhaustions.
One can equivalently take the limit over all closed
polydiscs in the open one by cofinality. For a holomorphic map between open polydiscs, the image of
each source compact polydisc lies in the interior of a
closed polydisc inside the target. The choices form a filtered
poset by enlargement, since one can use a concentric target
exhaustion. The same holds successively for any finite
composable string of maps. The comparison of the compact
diagrams thus induces the comparison of their limits
naturally on the open-polydisc basis. Descent extends it
to the manifold site.

The categorical trace relative to the coefficients is
preserved by the symmetric monoidal equivalence. The
internal algebra bar computing the target also agrees in
the ambient gaseous category because the full nuclear
inclusion is monoidal, preserves colimits and has the same
unit. Taking maps from that unit gives the same circle
spectrum. This section functor commutes with fixed points
by preservation of limits, with orbits by compactness of
the unit, and with the norm. For the last assertion write
$D(s)=\lim_{t\in BS^1}\Sigma^\infty_+\operatorname{Map}(s,t)$,
with transport on the source variable by inverse paths.
The norm of a diagram $Z$ is induced by the maps
\[
 D(s)\otimes Z(s)\ \longrightarrow\
   \Sigma^\infty_+\operatorname{Map}(s,t)\otimes Z(s)
                      \ \longrightarrow\ Z(t)
\]
by taking the colimit in $s$ and limit in $t$, as in
\cite[Theorem I.4.1(iv)--(v)]{NS}. This description uses
only tensor by spectra and those two operations, so is
preserved by the section functor. In particular, if one defines the relative terms
directly by the internal cyclic bar of functions, use
Lemma~\ref{lem:internalcircle} before applying the fixed
point or Tate functor. This also applies to the derived
section algebras $R_L$ on arbitrary compact subsets of
a chart by Theorem~\ref{thm:affine}. The trace here is the continuous Dennis trace
followed by relative base change as in
Theorem~\ref{thm:relative}. The homotopification of this
trace is the character of Lemma~\ref{lem:period}. Thus the
square for this map is the square of Theorem~\ref{thm:kill}.

For the global module category, apply the full inclusion of
the nuclear coefficients on compact subsets. Finite excision
and continuity under shrinking are preserved and reflected,
by exactness and preservation of colimits. Hence its image
on sheaves consists of those with nuclear values on every
compact subset. By the compact-section
functoriality of Section~\ref{sec:compact} this is the same
functor as applying the inclusion on open presheaves and
sheafifying. It is symmetric monoidal. Indeed coefficient
change is monoidal on presheaves and carries a sheafification
equivalence to one, by adjunction with the sectionwise right
adjoint, which sends sheaves to sheaves. This proves the
claim for the sheafified tensor. The compact-section comparison
respects algebra structures by the evaluation map from
constant sheaves. In particular the structure sheaf is in
the image. Transport the Hilbert algebra along
Theorem~\ref{thm:gasid}, compare on closed polydiscs, and
then use the same open-polydisc exhaustion as above. This uses
neither an exchange of the nuclear inclusion with infinite
limits nor a stalk test for the ambient gaseous category. Passing
to modules over this structure sheaf gives the category
of module sheaves with nuclear underlying compact values.
The continuous invariant of that category has the support
convention of Theorem~\ref{thm:support}.
\end{proof}

Only the interpretation of the terms of the conjecture uses
the conventions in this corollary. The constructions above
give the completion, nuclear generation and tensor comparison
directly from the null-sequence condition. They also specify
the trace map, since the existence of some map to the Deligne
pullback would not determine a comparison.

\subsection{The comparison on a compact subset of a chart}
\label{sec:chartcompact}
Here is also a direct check at the compact sets in
\cite[Definition 4.2 and Example 4.3]{Cl}. It avoids assuming
descent for the proposed source or target on a basis of
compact Stein sets.

Let $L\subset\C^d$ be compact. Write $A_L$ for the derived
algebra of gaseous holomorphic sections along $L$. Put
\[
 V_L=\mathrm{Map}_{\mathcal C}(\mathbf1,S^1\odot A_L),
 \qquad
 U_L=\colim_{W\supset L}
          \mathrm{Map}(\Sigma^\infty_+W,\KU)
\]
where $W$ ranges over open neighborhoods and the copower
is in commutative gaseous algebras. Thus $V_L$ is the
underlying circle spectrum of internal Hochschild homology.
\begin{corollary}\label{cor:chartcompact}
The natural comparison is an equivalence
\[
 \Kc\bigl(\operatorname{Nuc}(\operatorname{Mod}_{A_L}(\mathcal C))\bigr)
       \xrightarrow{\ \sim\ }
 U_L\times^h_{V_L^{tS^1}} V_L^{hS^1} .
\]
All four entries are the compact values of the sheaves
in \eqref{eq:reg}. This holds for arbitrary such $L$, with
no connectivity hypothesis on $A_L$.
\end{corollary}
\begin{proof}
Use only the identification of the structure sheaf at the
end of the proof of Corollary~\ref{cor:clausen}. By preservation
of compact sections, $A_L$ is the image of $R_L$ of
Section~\ref{sec:compact} for $I=G$. In particular it is
nuclear. By \eqref{eq:gasmodules} and Theorem~\ref{thm:affine}
the category on the left is $\rcat(L)$. Thus its invariant
is $\ksh(L)$ by Lemma~\ref{lem:compact}. All these identifications
use scalar extension for holomorphic maps of compact germs.

The inclusion of nuclear coefficients preserves tensor,
colimits and the unit. By Lemma~\ref{lem:internalcircle}
and Corollary~\ref{cor:relcompact}, $V_L$ identifies with
$\tsh(L)$ by the relative comparison, including the arrow
from the source with trivial action. For fixed points take the
finite free circle approximations in Section~\ref{sec:betti}.
The errors have upper bound $d-2j$ on each $W$, since
sections preserve upper bounds. This estimate persists under
the neighborhood colimit. Also $V_L$ has upper bound $d$,
so its own approximation has error bounded above by $d-2j$. Thus taking fixed points before or after
compact evaluation gives the same answer. Compact sections
preserve colimits, so orbits commute as well. The norm
comparison of Corollary~\ref{cor:noncompact} on compact
sets now identifies the Tate term and its map. Finally
$U_L=\underline{\KU}(L)$ by the neighborhood convention,
with its arrow induced by the character. Apply compact
sections to Theorem~\ref{thm:kill}.
\end{proof}

For example, let $L=\{0\}\cup\{1/n:n\ge1\}\subset\C$.
There are cofinal neighborhoods consisting of a disc
around the tail and finitely many disjoint discs around
the remaining points. Thus $\pi_0 U_L$ consists of integer
values eventually equal to the value at $0$. Using singular
cochains directly on the subspace $L$ would give arbitrary
integer values, since every singular simplex in $L$ is
constant. The neighborhood convention here affects even
the Betti term.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT and Codex were used extensively in the development
and simplification of the arguments, in checking proposed proofs and
references, and in drafting and typesetting the manuscript.

\end{document}